\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,mathtools}
\usepackage[letterpaper,textwidth=5.75in,textheight=8.85in,centering]{geometry}
\usepackage{booktabs,array,tabularx}
\usepackage{enumitem}
\usepackage{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\definecolor{ink}{HTML}{18486C}
\definecolor{pine}{HTML}{185443}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=pine,urlcolor=ink]{hyperref}
\usepackage[capitalise,noabbrev]{cleveref}
\hypersetup{pdftitle={Countable iterates of the Turing jump and the Borel case of Part II of Martin's conjecture},
  pdfauthor={Produced by AI under the direction of Konstantin Slutsky}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\numberwithin{equation}{section}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\id}{id}
\DeclareMathOperator{\val}{val}
\DeclareMathOperator{\Mark}{Mark}
\newcommand{\Cantor}{2^\omega}
\newcommand{\bits}{2^{<\omega}}
\newcommand{\Arr}{\mathbb A}
\newcommand{\Cube}{\mathbb H}
\newcommand{\code}{\mathbf c}
\newcommand{\ML}{\mathrm{MLR}}
\newcommand{\T}{\leq_{\mathrm T}}
\newcommand{\geT}{\geq_{\mathrm T}}
\newcommand{\eqT}{\equiv_{\mathrm T}}
\newcommand{\nT}{\nleq_{\mathrm T}}
\newcommand{\restr}{\upharpoonright}
\newcommand{\E}{\mathbb E}
\newcommand{\Ent}[2]{\mathsf D(#1\,\Vert\,#2)}
\newcommand{\cU}{\mathcal U}
\newcommand{\cF}{\mathcal F}
\newcommand{\doiurl}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}
\newcommand{\preprint}[1]{\href{https://arxiv.org/abs/#1}{\nolinkurl{arXiv:#1}}}
\DeclareRobustCommand{\producedby}{{\normalfont\small\itshape
  Produced by AI under the direction of}\vadjust{\vskip 5pt}}
\title[The Borel case of Part II of Martin's conjecture]{Countable iterates of
the Turing jump and the Borel case of Part~II of Martin's conjecture}
\author[Konstantin Slutsky]{\producedby\\ Konstantin Slutsky}
\address{Department of Mathematics, Iowa State University, 396 Carver Hall,
411 Morrill Road, Ames, IA 50011, USA}
\email{kslutsky@iastate.edu}
\date{}
\begin{document}
\begin{abstract}
We prove Part II of Martin's conjecture for Borel functions, in ZFC.
Every Turing-invariant Borel function that computes its input on a cone
is Turing equivalent on a cone to a countable iterate of the Turing
jump, and the iterate is unique. The classes of these functions are
therefore ordered in type $\omega_1$, with successor given by the jump
of the output. Part I of the conjecture, which concerns the remaining
functions, was recently proved for Borel functions by Keshav Srinivasan.
Together the two results complete the proof of Martin's conjecture for
Borel functions. The main difficulty in Part II is at limit stages, where
computing each earlier jump separately does not give a computation of
their join. We represent an iterated jump by an array of random reals, as
Chaitin's halting probability represents the halting problem. Small random
changes of this array show that, at cofinally many inputs, a single program
recovers all of its rows from the value of the function, using a finite table
of exceptions.
\end{abstract}
\maketitle

\begin{center}
\begingroup
\setlength{\fboxsep}{9pt}
\fbox{\begin{minipage}{0.92\textwidth}
\small
\textbf{Use of AI.}
The statements, proofs and text of this paper were produced by frontier AI
models of OpenAI and Anthropic, accessed through Codex and Claude Code.
Google's Gemini was used for proofreading.
Konstantin Slutsky organized and edited this work and claims no mathematical
contributions.
\end{minipage}}
\endgroup
\end{center}

\tableofcontents

\section{Introduction}\label{sec:intro}

For $x,y\in\Cantor$ write $x\T y$ if $x$ is computable from $y$, and
$x\eqT y$ if each computes the other. A \emph{cone} is a set of the form
$\{x:b\T x\}$, and $b$ is its base. We say that a statement holds for all
\emph{sufficiently high} $x$ if it holds for all $x$ in some cone. A function
$F\colon\Cantor\to\Cantor$ is \emph{Turing invariant} if $x\eqT y$ implies
$F(x)\eqT F(y)$. For any functions $F,G\colon\Cantor\to\Cantor$ put
\[
 F\le_M G\quad\Longleftrightarrow\quad
 F(x)\T G(x)\ \text{ for all sufficiently high }x,
\]
and write $F\equiv_M G$ if $F\le_M G$ and $G\le_M F$. Let $\id$ be the
identity function and let $J(x)=x'$ be the Turing jump.

Martin's conjecture makes precise the idea that, up to $\equiv_M$, the only definable
Turing-invariant functions are the constant functions, the identity and the
transfinite iterates of the Turing jump. It is stated under the axioms of
determinacy and dependent choice, see Problem~5 in~\cite[p.~281]{Cabal},
\cite[Conjecture~1.1]{MSS} and the survey~\cite{Montalban}. Part~I asserts that a
Turing-invariant function $F$ with $\id\not\le_M F$ is constant up to Turing
equivalence on a cone. Part~II asserts that the $\equiv_M$-classes of the
Turing-invariant functions $F$ with $\id\le_M F$ are well-ordered by $\le_M$, and
that the successor of the class of $F$ is the class of $J\circ F$. The version for
Borel functions goes back to Slaman and Steel~\cite{SlamanSteel},
see~\cite[\S1]{Srinivasan}. Here the determinacy that is needed is a theorem of
ZFC~\cite{Martin}. For larger classes this is no longer the case. Chong, Wang and Yu~\cite[Main Theorem~2]{ChongWangYu}
showed that already for uniformly invariant $\mathbf\Pi^1_1$ functions Part~II is
equivalent over ZFC to $\mathbf\Sigma^1_2$ determinacy. We prove
Part~II for Borel functions, in ZFC.

\subsection*{Earlier results}
Under determinacy and dependent choice, both parts are known for \emph{uniformly}
Turing-invariant functions, for which
one rule translates the indices witnessing $x\eqT y$ into indices witnessing
$F(x)\eqT F(y)$, for all pairs $x\eqT y$. In this case Part~I was proved by Slaman
and Steel~\cite{SlamanSteel} and Part~II by Steel~\cite{Steel},
see~\cite[Theorems~1.2 and~1.3]{MSS}. Becker~\cite{Becker} described the uniformly
invariant functions strictly above the identity in terms of pointclasses, see~\cite[Theorem~1.5]{MSS},
and Kihara and Montalb\'an~\cite{KiharaMontalban} classified the uniformly invariant functions
from the Turing degrees to the many-one degrees.
Bard~\cite{Bard} derived the uniform case of Part~I from a local statement.
Steel~\cite{Steel} conjectured that every Turing-invariant function is
$\equiv_M$-equivalent to a uniformly invariant one, see~\cite[Conjecture~1.4]{MSS}.

Without uniformity, Part~I was proved by Slaman and Steel for functions
$F\le_M\id$, see~\cite[Theorem~1.7]{MSS}, and under determinacy by Lutz and
Siskind~\cite{LutzSiskind} for \emph{order-preserving} functions, which means that
$x\T y$ implies $F(x)\T F(y)$, and for \emph{measure-preserving} functions, which means that
for every real $a$ the values of $F$ compute $a$ on a cone. Several results on Borel
functions were obtained recently. Steifer~\cite[Lemma~3.1]{Steifer} proved that the range of every
countable-to-one Turing-invariant Borel function meets every cone. By an argument of Dougherty and
Kechris~\cite[\S2]{DoughertyKechris} this implies that Turing equivalence is not a universal
countable Borel equivalence relation, see also~\cite[Corollary~2.2]{Thomas}
and~\cite[Theorem~2.2]{Steifer}. Building on Steifer's work, Kjos-Hanssen~\cite{KjosHanssen} proved a version of Part~I for Lebesgue measure in
place of cones, see also Liu~\cite[Theorem~1.2]{Liu}. Srinivasan proved Part~I for all
Borel functions~\cite[Theorem~1.1]{Srinivasan}. Part~II was proved by Slaman and Steel
for the Borel functions that are order preserving, see~\cite[Theorem~1.6]{MSS}.
Slaman~\cite{Slaman} obtained an analogous classification of Borel closure
operators, which assign to $x$ a set of reals. Lutz and Siskind showed under
determinacy that $F\le_MG$ if $F$ and $G$ are Turing invariant and above the identity and
$F(x)\eqT F(y)$ implies $G(x)\eqT G(y)$~\cite[Theorem~3.8]{LutzSiskind}.

Analogues for other degree structures have also been studied. The analogue for arithmetic
equivalence is false by a result of Slaman and Steel, see~\cite[\S2]{MSS}. Nakid
Cordero~\cite[Corollary~4.5]{NakidCordero} found an infinite antichain of injective
Borel functions that are uniformly invariant for enumeration equivalence. Under determinacy,
Lutz~\cite{LutzHyp} proved a version of Part~I for regressive functions on the
hyperarithmetic degrees.

\subsection*{The main result}
For a countable ordinal $\alpha$ let $J^\alpha(x)=x^{(\alpha)}$ be the $\alpha$th
iterate of the jump, formed along a fixed presentation of $\alpha$ by taking jumps at
successors and joins at limits. The precise convention is in \cref{sec:hierarchy}. Up
to $\equiv_M$ the function $J^\alpha$ depends only on $\alpha$.

\begin{theorem}\label{thm:main}
Assume $\mathsf{ZFC}$. Let $F\colon\Cantor\to\Cantor$ be a Turing-invariant
Borel function with $\id\le_M F$. Then there is a unique countable ordinal
$\alpha$ such that $F\equiv_M J^\alpha$.
\end{theorem}

Since the functions $J^\alpha$ satisfy the hypotheses of the theorem and are strictly
increasing in $\alpha$, with $J\circ J^\alpha\equiv_M J^{\alpha+1}$, the classes of the
functions $F$ in the theorem form a well-order of type $\omega_1$, and the successor of
the class of $F$ is the class of $J\circ F$. This is Part~II for Borel functions.
Together with Srinivasan's theorem it completes the proof of Martin's conjecture
for Borel functions: up to $\equiv_M$, the Turing-invariant Borel functions are the
constant functions and the iterates $J^\alpha$, $\alpha<\omega_1$. In particular
Steel's conjecture holds for Borel functions, since the constant functions and the
iterates $J^\alpha$ are uniformly invariant. The only hypotheses of this classification
are Borel measurability and Turing invariance. The role of Martin's
conjecture in the theory of countable Borel equivalence relations is discussed
in~\cite{DoughertyKechris,Thomas,MSS}.

At limit ordinals the theorem gives more than the order statement of Part~II. By the
order statement, the first $\omega$ classes above the identity are those of the finite
iterates of the jump. The usual induction does not show that the next class is the class of
$J^\omega$, because the indices of the reductions for the finite iterates may form a sequence
that the values of the function do not compute, see Lutz~\cite[Proposition~1.26 and Question~9.19]{LutzThesis}. This is also
the subject of the correction~\cite{MSSErratum} to~\cite[Theorem~1.8]{MSS}, where Marks
thanks Vittorio Bard for pointing out the difficulty. The correction asks whether a
Turing-invariant Borel function $F$ with $J^n\le_MF$ for all $n<\omega$ satisfies
$J^\omega\le_MF$. By \cref{thm:main} this is the case. We prove the classification by
iterates directly and deduce the order statement from it.

\subsection*{Sacks's question}
One motivation for Martin's conjecture was a question of Sacks about Post's problem,
see~\cite[\S5]{MarksJump}. Let $W_e^x$ be the $e$th set computably enumerable in $x$.
Sacks~\cite{Sacks1966} asked whether there is an index $e$ such that the function
$x\mapsto W_e^x$ is Turing invariant and
\[
 x<_{\mathrm T}W_e^x<_{\mathrm T}x'\qquad\text{for every }x\in\Cantor,
\]
see~\cite[Question~1]{MarksJump}. Lachlan~\cite{Lachlan} proved that no such function is
uniformly invariant. Lewis~\cite{Lewis} constructed a computably
enumerable operator $E$ with $x<_{\mathrm T}E(x)<_{\mathrm T}x'$ for all $x$ such that for every
degree $\mathbf a$ there is a degree $\mathbf b$ with
$\mathbf a\vee\mathbf0'=\mathbf b\vee\mathbf0'$ on which $E$ is invariant. Downey and
Shore~\cite[Theorem~2]{DowneyShore} proved that if an index $e$ is as in Sacks's question, so that
$x\mapsto W_e^x$ is invariant on all degrees, then the double jump of $W_e^x$ has the degree
of $x''$ on a cone or the degree of $x'''$ on a cone. They also noted that Part~II for Borel functions would exclude such a
function.

\Cref{thm:main} therefore gives a negative answer. More generally, if $F$ is Borel and
Turing invariant and $x\T F(x)\T x'$ on a cone, then $F\equiv_M\id$ or $F\equiv_MJ$,
because the iterates $J^\alpha$ are strictly increasing in $\alpha$. This applies to
$x\mapsto W_e^x$, which is a Borel function, since for every $n$ the set of all $x$ with
$n\in W_e^x$ is open.

\subsection*{The lower bound}
Every Borel function is bounded on a cone by some countable iterate of the jump, as
one sees by evaluating its Borel code. Let $\alpha$ be the least ordinal with
$F\le_M J^\alpha$. By Borel determinacy, for every $\beta<\alpha$ we have
$F(x)\nT x^{(\beta)}$ for all sufficiently high $x$. The task is to prove
$J^\alpha\le_M F$. Thus the information that $F(x)$ is \emph{not} computable from the
earlier iterates has to be turned into a computation of $x^{(\alpha)}$ from $F(x)$.

For order-preserving functions Slaman and Steel~\cite{SlamanSteel} achieve this by a join above
the given input, see~\cite[Theorem~1.6]{MSS}. We recall a version of their argument. Let $\alpha>0$. By
an extension of the Posner--Robinson theorem~\cite{PosnerRobinson} to iterates of the jump due to
Shore and Slaman~\cite[Theorem~2.15]{ShoreSlaman}, relativized to a sufficiently high $x$, there
is a real $g\geT x$ such that
$F(x)\oplus g$ computes $g^{(\alpha)}$. If $F$ is order preserving, then $F(g)$
computes both $F(x)$ and $g$, and hence $g^{(\alpha)}$. Such $g$ exist above every
sufficiently high $x$, so determinacy gives $J^\alpha\le_MF$. This argument uses
that $F(x)\T F(g)$, which Turing invariance alone does not give for a real $g\geT x$.

\subsection*{The idea of the proof}
Our substitute for the real $g$ is a random one. Let $\Cantor$ carry the fair measure,
under which the bits are independent and fair. Let $F$ be as in \cref{thm:main}. For all
sufficiently high $x$ we have
\begin{equation}\label{eq:intro-joins}
 F(x\oplus r)\eqT F(x)\oplus r\qquad\text{for almost every }r,
\end{equation}
see \cref{lem:joins}. For the jump this is a result of Stillwell~\cite{Stillwell}, valid for
every~$x$. It also follows from a theorem of Nies and Stephan~\cite[Theorem~3.4]{DHMN},
relativized to $x$, and from van Lambalgen's theorem~\cite{vanLambalgen} for $\Omega^x$ and $r$,
where $\Omega^x$ is the halting probability recalled below. So the degree of $F$ at a random extension
$v=x\oplus r$ is known, and the bits of the \emph{seed} $r$ can be used for random
choices.

We explain these choices in the case $\alpha=1$, with some simplifications. Then
$F(x)$ is computable from $x'$ and not from $x$. Above every sufficiently high $x$ we
look for some $v$ such that $F(v)$ computes $v'$. By determinacy this gives
$J\le_MF$. This case already contains the question of Sacks.

\emph{A random real in place of the jump.} A real is \emph{left-c.e.\ relative to
$v$} if it is the limit of an increasing sequence of rationals that is computable
from $v$. The standard example is the halting probability $\Omega^v$ of a universal
prefix-free machine with oracle $v$, which is also Martin-L\"of random relative to
$v$. If $z$ is any real with these two properties, then $v\oplus z\eqT v'$.
See~\cite{KuceraSlaman} and~\cite[Proposition~3.3 and \S4]{DHMN}. We call such a $z$ a
\emph{mark} at $v$. The value $F(v)$ is computable from $v$ and any mark at $v$, and it
suffices to compute some mark at $v$ from $F(v)$. Unlike the jump, a mark is far from
being determined by the degree of $v$. For example, $v\mapsto\Omega^v$ is not Turing
invariant for any choice of the universal machine~\cite[Theorem~6.7]{DHMN}. We
exploit this difference: a mark can be moved, while the degree of $F(v)$ stays the
same.

\emph{Deadlines.} Let $z$ be a mark at $v$ and fix a program that computes $F(v)$ from
$v\oplus z$. Since $F(v)$ is not computable from $v$, a theorem of
Sacks~\cite{Sacks}, relativized to $v$, says that $v\oplus y$ computes $F(v)$ only for a
null set of reals~$y$. Let $\varepsilon_n>0$ tend to zero sufficiently fast. Then for
every $n$ there is an initial segment $u_n$ of $F(v)$ that the program obtains from
$v\oplus y$ with probability at most $\varepsilon_n$ if $y$ is chosen at random. We want
to find such a word from $F(v)$. This is not immediate, because finite parts of the
computations give only lower bounds for the probability that a word is \emph{ever}
obtained. We therefore choose the program in such a way that $F(v)$ computes, without
access to $z$, bounds for the times at which its initial segments are obtained from
$v\oplus z$. We also let the program give no further output at those $y$ for which it
misses one of these bounds. The probability that a word is ever obtained is then
controlled by the probability that a shorter word is obtained within its bound, and
this number is computable. The time bounds are the subject of
\cref{sec:reports,sec:timing}. For this purpose finite parts of $z$ are made to report
approximate probabilities concerning $F(v)$, by a fixed point construction of
Srinivasan~\cite[\S6]{Srinivasan}, and the reports are averaged over an auxiliary
random seed as in~\cite[\S7]{Srinivasan}.

Let $s_n$ be the time at which $u_n$ has been found from $F(v)$. We let $s_n$ bound also
the part of $r$ that has been read, and the number of bits of $z$ from which the program
obtains $u_n$. The latter bound follows from the time bounds, so it is found without access
to $z$. The number $s_n$ serves as a deadline for the
approximation to $z$ from below. If for all but finitely many $n$ this approximation has
reached the final first $n$ bits at time $s_n$, then $F(v)$ computes $z$, and
hence~$v'$.

\emph{Late changes are improbable.} We choose a mark $m(v)$ for every sufficiently high
$v$ and compare the marks $m(x\oplus r)$ for different seeds $r$. To this end we
describe how a mark at $v$ may be moved. A clock visits
successively greater lengths $n$. When a finite check shows that the approximation agrees with
the first $n$ bits of the mark, the clock \emph{fires}. This means that the remaining bits of the
mark are changed by a small displacement, which is determined by a part of $r$ that has not been
used before. After a firing at time $t$ the clock continues with the length $t+1$, so later
displacements do not change the first $t$ bits. This
rule is not carried out by $F(v)$. It belongs to the analysis and refers to the mark
itself. The displacements preserve the order of the reals and almost preserve the
measure. As in~\cite[Lemmas~3.6 and~4.2]{Srinivasan} one obtains a single real $z_0$ and
a set $G$ of seeds of positive measure such that for every $r\in G$ the mark
$m(x\oplus r)$ results from $z_0$ by the successive displacements for $x\oplus r$. By
\eqref{eq:intro-joins} we may also assume that one program computes $F(x\oplus r)$ from
$F(x)\oplus r$ for all $r\in G$.

Let $r\in G$, and suppose that the clock fires at the length $n$ after the deadline
$s_n$. The word $u_n$ and the real before the displacement are then determined by the
part of $r$ that has been read, since $x$, $F(x)$ and $z_0$ are fixed. The displacement
uses a new part of $r$, and later displacements do not change the first $s_n$ bits.
Since the program obtains $u_n$ from the final mark, the displaced real belongs to a
certain union of dyadic intervals. This union was fixed before the displacement, and its length
is at most $\varepsilon_n$. Outside a small set of exceptional positions, which matter only
finitely often, the possible values of the displaced real are sufficiently separated. The
probability of this event is then at most a constant times $\varepsilon_n$, see
\cref{lem:onerow}. The constant depends on $n$, and $\varepsilon_n$ is chosen accordingly. So at a
sufficiently late firing, fewer than half of the continuations of the part of $r$ that has been
read belong to $G$. At a density point of $G$ this can happen only finitely often. Lengths that the
clock does not visit are not needed for the computation of the mark.

\emph{Limit ordinals.} For general $\alpha$ a mark at $v$ is an array $(z_i)_{i\in I}$
of reals, indexed by a well-order $I$ of type $\alpha$, that is random relative to $v$ and
is the least element of an effectively closed class relative to $v$, see
\cref{def:mark}. Each row $z_i$ is then left-c.e.\ relative to $v$ and the earlier rows. If $v$ is sufficiently high, then the
first $\beta$ rows together with $v$ have the degree of $v^{(\beta)}$. The rows are
recovered from $F(v)$ along the order of $I$, because the approximation to a row uses
the earlier rows. The theorem of Sacks is applied relative to $v$ and the rows before
$i$. At this point we use that $F(v)$ is not computable from $v^{(\beta)}$ for any
$\beta<\alpha$.

If $\alpha$ is a limit, then it is not enough to compute each $v^{(\beta)}$,
$\beta<\alpha$, from $F(v)$, since the sequence of the programs may contain information
that $F(v)$ does not compute. One program has to recover all rows. For each
possible late firing we prepare a finite family of tests. The number of tests may depend on
the firing, but the bound for the relative measure of $G$ is the same for all rows and lengths.
Infinitely many late firings anywhere in the array would contradict density at the same seed.
So there are only finitely many of them in the whole array, and a finite table of the
exceptional words corrects the errors.

These estimates are the main difficulty. A change of row $i$ is followed by changes of
later rows. So a word that is improbable when the rows before $i$ are given has to
remain improbable when all rows before a later row $j$ are given, and there may be
infinitely many rows between $i$ and $j$. The program reads only finitely many of them
before it obtains the word, but their number is not known when the word is chosen. The
random changes constructed in \cref{sec:comparison,sec:entropy,sec:local,sec:requests}
have the required property. Their construction starts from the small biases that
Srinivasan uses at limits~\cite[\S4.4]{Srinivasan}.

\subsection*{Relation to the proof of Part~I}
Our proof is built on the methods of~\cite{Srinivasan}, and we adapt arguments from all
parts of that proof. A list is given in \cref{sec:plan}, and we also refer to the
sources where the arguments appear. Part~I itself is not used. Marks were introduced
in~\cite{Srinivasan}. Let $F$ be a Turing-invariant Borel function with $\id\not\le_MF$. The first step
there is that $F(x\oplus r)\eqT F(x)$ for almost every $r$, for all sufficiently high
$x$~\cite[Theorem~2.1]{Srinivasan}, in contrast to \eqref{eq:intro-joins}. For such a function
there are a fixed well-order of the rows and a sequence of Borel maps $f_j$ such that, on a cone,
every $x$ has a mark $z$ with $f_j(z)\eqT F(x)$ for some $j$~\cite[Theorem~7.1]{Srinivasan}. The
maps $f_j$ have no access to $x$. By a random change of the mark this is impossible if $F$ is
not constant up to Turing equivalence on any cone~\cite[Theorem~4.1]{Srinivasan}.
In Part~II the value $F(x)$ computes $x$, the changes are made repeatedly, at
times that depend on the approximation, and the conclusion is a computation with
deadlines. This requires quantitative estimates for all changes together.

There are two main additions. The first one is a family of finite tests that are
prepared before one knows how many rows a computation inspects, together with an
estimate for the simultaneous effect of overlapping tests. The second one is the proof
of \eqref{eq:intro-joins} by means of Appendix~\ref{sec:transfer}. In the
situation of Part~I the values at almost all random extensions of a sufficiently high $x$ have
the same degree. Here the values also compute the seed. We show that there is a point of the Hilbert cube such
that, for almost every $r$, the degree of $F(x\oplus r)$ is the least one that computes
both $r$ and this point. The proof uses Srinivasan's majority argument for commuting
transformations~\cite[\S2]{Srinivasan}, which is related to an argument of
Steifer~\cite[\S3]{Steifer}, averages over a free group as in Liu~\cite[\S2.4]{Liu} and
the characterization of the continuous degrees by Andrews, Igusa, Miller and
Soskova~\cite{AIMS}.

\Cref{sec:hierarchy,sec:marks} contain the conventions on iterated jumps and the facts
on marks. A detailed plan of the proof is given in \cref{sec:plan}, after these
definitions.

\section{The least jump bound}\label{sec:hierarchy}

This section fixes the conventions for cones and iterated jumps, and then the
function $H$ and the countable order $I$ that are used in the rest of the paper.

\subsection{Cones}
We write $x\restr n$ for the word of the first $n$ bits of $x\in\Cantor$,
$\sigma\preceq\tau$ if the word $\tau$ extends or equals $\sigma$, and
$[\sigma]$ for the set of all sequences that extend $\sigma$. The join
$x\oplus y$ has the bits of $x$ in the even places. Countable joins use a fixed
computable pairing function. A subset of $\Cantor$ is \emph{cofinal} if it
meets every cone. The union of countably many sets that are not cofinal is not
cofinal, since the join of the bases of cones missed by these sets is the base
of a cone missed by the union. Similarly, countably many statements that hold for
all sufficiently high $x$ hold together for all sufficiently high $x$.

The second assertion of the next lemma is Martin's cone theorem~\cite{MartinCone}, and
the first one is contained in the proof of~\cite[Lemma~3.5]{Srinivasan}.

\begin{lemma}\label{lem:cones}
For every cofinal Borel set $B\subseteq\Cantor$ there are $t\in\Cantor$ and a
continuous function $g\colon\Cantor\to B$ such that
\[
 v\T g(v)\T t\oplus v\qquad\text{for all }v\in\Cantor .
\]
If a Borel set is invariant under Turing equivalence, then the set or its
complement contains a cone.
\end{lemma}

\begin{proof}
Two players alternately choose the bits of $u$ and $w$, and the second player
wins if $w\in B$ and $u\T w$. This game is determined~\cite{Martin}. Against a
strategy of the first player the second can play some $w\in B$ that computes the
strategy, and then $w$ computes $u$. Hence the second player has a winning
strategy, coded by $t$ say. Let $g(v)$ be its answer to $u=t\oplus v$. If $B$ is
invariant, then $g(v)\eqT v$ for $v\geT t$ implies that $B$ contains the cone
with base~$t$. The complement of a set that is not cofinal contains a cone.
\end{proof}

\subsection{Cumulative jumps}
Let $(\Phi_e)_{e\in\omega}$ be a standard enumeration of the oracle programs.
We write $\Phi_e(y)=w$ if $\Phi_e$ with oracle $y$ computes every bit of
$w\in\Cantor$. The jump $y'$ is the set of all $e$ such that $\Phi_e$ with
oracle $y$ halts on input~$e$.

Let $I$ be $\omega$ or a finite initial segment of $\omega$, with a well-order
$\prec$. We write $i<j$ for the comparison of $i,j\in I$ as integers and call
$i$ the \emph{numerical label} when we refer to this second order. Let $\top$ be
an additional endpoint with $i\prec\top$ for all $i\in I$. By recursion along
$\prec$ put
\[
 J_{<i}(x)=x\oplus\bigoplus_{j\prec i}J_{<j}(x)'
 \qquad(x\in\Cantor,\ i\in I\cup\{\top\}),
\]
where the columns with indices $j\nprec i$ are zero. If $(I,\prec)$ has order
type $\alpha$ and $t$ is a real coding $\prec$, let
$J^\alpha(x)=J_{<\top}(x\oplus t)$.

\begin{lemma}\label{lem:hierarchy}
The function $J^\alpha$ is Borel and Turing invariant, and its
$\equiv_M$-class depends only on $\alpha$. We have
$J\circ J^\alpha\equiv_M J^{\alpha+1}$. If $\beta<\alpha$, then
$J^\beta\le_M J^\alpha$ and $J^\alpha\not\le_M J^\beta$. Every Borel function
$H\colon\Cantor\to\Cantor$ satisfies $H\le_M J^\alpha$ for some countable
ordinal $\alpha$.
\end{lemma}

\begin{proof}
These facts are well known, and we recall the reasons. Jumps and countable joins
are Borel. Suppose that $x\T y$ and that $x$ computes $\prec$. By the recursion
theorem one program reduces $J_{<i}(x)$ to $J_{<i}(y)$ for all $i$. In a question
about a column $J_{<j}(x)'$ with $j\prec i$, it replaces the oracle by its own
reduction at $j$ and obtains a question about the column $J_{<j}(y)'$. Induction
along $\prec$ proves that it is correct. The same argument applies to two isomorphic orders
above a real that computes an isomorphism and its inverse. The column with
index $i$ is the jump of $J_{<i}(x)$. This gives the formula for $\alpha+1$ and
$J\circ J^\beta\le_M J^\alpha$ for $\beta<\alpha$, which excludes
$J^\alpha\le_M J^\beta$.

For the last assertion, the sets $\{x:H(x)(n)=1\}$ arise from clopen sets by
complements and countable unions. Order the nodes of the resulting countable
well-founded tree in a well-order $\prec$ with children before parents. Fix
$x$ that computes the tree and the order. By the recursion theorem some program,
depending on $x$, decides from $J_{<i}(x)'$ whether $x$ belongs to the set at the
node $i$, for all $i$. At a union it asks the jump whether $x$ belongs to the
set at some child $j$. This is a question about the columns $J_{<j}(x)'$ of
$J_{<i}(x)$. Hence $J_{<\top}(x)$ computes $H(x)$.
\end{proof}

\subsection{The function \texorpdfstring{$H$}{H}, the order
\texorpdfstring{$I$}{I} and the fixed code}
Let $F$ be a function as in \cref{thm:main} and put
\[
 H(x)=x\oplus F(x).
\]
Then $H$ is Borel and Turing invariant, $H(x)$ computes $x$ for every $x$, and
$H\equiv_M F$. Let $\alpha$ be the least countable ordinal with
$H\le_M J^\alpha$. If $\alpha=0$, then $F\equiv_M J^0$ and \cref{thm:main} holds
for~$F$. From now on we assume that $\alpha>0$, and $(I,\prec)$ is a fixed order
of type $\alpha$. For all sufficiently high $x$,
\begin{equation}\label{eq:A-bound}
 H(x)\T J_{<\top}(x),\qquad
 H(x)\nT J_{<i}(x)\quad\text{for all }i\in I .
\end{equation}
The first relation is the choice of $\alpha$. For the second, fix $i\in I$ and
let $t$ code $\prec$. The set of all $x$ with $H(x)\T J_{<i}(x\oplus t)$ is Borel
and Turing invariant. It does not contain a cone, since the order type of
$\{j:j\prec i\}$ is smaller than $\alpha$. By \cref{lem:cones} its complement
contains a cone.

Besides $\prec$, we shall fix finitely many countable objects that do not depend
on the input of $H$, such as codes of closed sets and sequences of finite tables.
We denote by $\code$ a real that computes all of them. The base of every cone is
assumed to compute~$\code$, so $\code$ is available as an oracle at all
sufficiently high inputs. A computation with the oracle $\code$ uses only objects that have
been fixed before it is described, so later additions to $\code$ do not affect it.

\section{Random least arrays}\label{sec:marks}

We encode the hierarchy $(J_{<i}(x))_i$ in a random array of reals that is the
least element of an effectively closed set. The rows of this array before $i$
contain, together with $x$, exactly the information in $J_{<i}(x)$
(\cref{lem:marks}), and one array can serve many inputs $x\oplus r$
(\cref{lem:fixing}). We follow Srinivasan~\cite[\S3]{Srinivasan}. \Cref{def:mark}, \cref{lem:marks}(a) and
\cref{lem:selection,lem:fixing} are taken from Definition~3.4, equation~(3.2) and
Lemmas~3.5 and~3.6 there, and we include the proofs for completeness. The proof of
\cref{lem:marks}(b) adapts the argument
of~\cite[Theorem~5.1, Lemma~5.2 and Remark~5.3]{Srinivasan} and computes the exact
degree at every cut of the order~$\prec$. For a single row this argument is close to
that of Nies and Stephan for~\cite[Theorem~3.4]{DHMN}.

\subsection{Arrays and randomness}
An \emph{array} is an element $m$ of $\Arr=(\Cantor)^I$ with rows
$m_i\in\Cantor$, and $m^{<i}$ is its restriction to the rows $j\prec i$. As an
oracle, $m^{<i}$ has zeros in the other rows. We identify $\Arr$ with $\Cantor$
by a computable bijection between pairs (row, position) and integers such that
the first $s$ bits belong to rows $j<s$ and to positions below $s$. The word
$z\restr k$ and the cylinder $[\sigma]\subseteq\Arr$ for $z\in\Arr$ and
$\sigma\in\bits$ refer to this identification.

We write $\mu$ for the fair measure on $\Cantor$, on $\Arr$ and on products of
these spaces. The conditional measure $\mu(\,\cdot\mid m^{<i})$ on $\Arr$ is, for
every $m$, the law of an array whose rows before $i$ are those of $m$ and whose
other rows are independent and fair.

An open set is \emph{effectively open relative to $x$} if $x$ enumerates
cylinders with this union, and a $\Pi^0_1(x)$ \emph{class} is the complement of
such a set. A \emph{code} of a closed set is a real that enumerates cylinders
whose union is the complement. The projection of a $\Pi^0_1(x)$ class along a
factor $\Cantor$ or $\Arr$ is a $\Pi^0_1(x)$ class. Indeed, by compactness, a
cylinder misses the projection if and only if finitely many of the enumerated
cylinders cover its product with that factor.

Let $\ML_x$ be the set of all sequences or arrays that are Martin-L\"of random
relative to $x$, and let $(U^x_l)_{l\ge1}$ be a universal test. Thus the sets
$U^x_l$ are effectively open relative to $x$, uniformly in $l$ and $x$, we have
$\mu(U^x_l)\le2^{-l}$, and $\ML_x$ is the complement of $\bigcap_lU^x_l$.

\begin{lemma}\label{lem:randomness}
The following holds for every $x\in\Cantor$.
\begin{enumerate}[label=(\alph*)]
\item If the sets $V_n$ are effectively open relative to $x$, uniformly in $n$,
and $\sum_n\mu(V_n)<\infty$, then every $z\in\ML_x$ lies in only finitely many
of them. A $\Pi^0_1(x)$ class that contains an element of $\ML_x$ has positive
measure. If $Z$ is a conull Borel set, then $\ML_y\subseteq Z$ for all
sufficiently high $y$.
\item We have $r\in\ML_x$ and $z\in\ML_{x\oplus r}$ if and only if
$z\in\ML_x$ and $r\in\ML_{x\oplus z}$. If $z\in\ML_x$, then
$z\in\ML_{x\oplus r}$ for almost every $r$.
\item If $P$ is a nonempty $\Pi^0_1(x)$ class and $z\in\ML_x$, then
$z\in\ML_{x\oplus p}$ for some $p\in P$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The first statement is Solovay's form of the definition of randomness,
see~\cite[\S8]{DHMN}. If a $\Pi^0_1(x)$ class is null, then $x$ computes clopen sets
of measure at most $2^{-l}$ that contain it, and they form a test. For the last
statement take a base that computes open covers of the complement of $Z$ of
measure at most $2^{-l}$ for all $l$.

(b) The equivalence is van Lambalgen's theorem~\cite{vanLambalgen},
see also~\cite[\S2]{DHMN}. The second statement follows, since almost every $r$ is
random relative to $x\oplus z$.

(c) This is the basis theorem for randomness, obtained independently by Downey, Hirschfeldt,
Miller and Nies~\cite[Proposition~7.4]{DHMN} and by Reimann and
Slaman~\cite[Lemma~4.5]{ReimannSlaman}. The following argument is that
of~\cite[Lemma~3.2]{Srinivasan}. By
compactness the sets $\{w:w\in U^{x\oplus p}_l\text{ for all }p\in P\}$ are
effectively open relative to $x$, uniformly in $l$. Their measure is at most
$2^{-l}$, so one of them does not contain~$z$.
\end{proof}

\subsection{Marks}
For arrays $z\neq z'$ put $z<z'$ if $z_j$ is lexicographically smaller than
$z'_j$ at the $\prec$-least row $j$ in which they differ. Every nonempty closed
set $P\subseteq\Arr$ has a least element $\min P$. Its rows are found by
recursion along $\prec$, the $j$th being the least $j$th row among the members of
$P$ that have the rows found before. Such members exist by compactness.

\begin{definition}\label{def:mark}
A \emph{mark at $x$} is an array that is random relative to $x$ and is the
least element of a $\Pi^0_1(x)$ class. The set of all marks at $x$ is denoted by
$\Mark(x)$. It depends only on the Turing degree of~$x$.
\end{definition}

\begin{lemma}\label{lem:marks}
Let $x\in\Cantor$.
\begin{enumerate}[label=(\alph*)]
\item The set $\Mark(x)$ is nonempty. If $x\T w$, then
$\Mark(x)\cap\ML_w\subseteq\Mark(w)$.
\item If $x$ computes $\prec$ and $m\in\Mark(x)$, then
\[
 x\oplus m^{<i}\eqT J_{<i}(x)\qquad\text{for all }i\in I\cup\{\top\},
\]
and for each of the two directions there is one program, depending on $x$ and $m$,
that works for all~$i$ when it is given~$i$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The least element of $\Arr\setminus U^x_1$ is a mark at $x$. A
$\Pi^0_1(x)$ class is also a $\Pi^0_1(w)$ class.

(b) Let $m=\min P$ for a $\Pi^0_1(x)$ class $P$, and let
$P_0\supseteq P_1\supseteq\cdots$ be clopen sets with intersection $P$ that are
computable from $x$. For $j\in I$ put $Y_j=x\oplus m^{<j}$. For an array $w$
let $\tau_{j,s}(w)$ be the least word of length $s$ with which the $j$th row of
a member of $P_s$ can begin, if the rows before $j$ of this member are those of
$w$. It depends only on $w^{<j}$, and $x\oplus w^{<j}$ computes it or finds that
there is no such member. For $k\le s$ the words $\tau_{j,s}(m)\restr k$ increase
weakly in the lexicographic order with $s$, because the sets $P_s$ decrease, and by compactness
they are eventually equal to $m_j\restr k$. It follows that $Y_j'$ computes
$m_j$, since it can decide whether $\tau_{j,s}(m)\restr k$ will change after a
given stage~$s$.

Conversely, we claim that one program computes $Y_j'$ from $Y_j\oplus m_j$ for
all $j\in I$. As in the proof of~\cite[Theorem~3.4]{DHMN}, we test whether the approximation to
$m_j$ is correct at the time when a computation halts. For $j\in I$ and $e\in\omega$ let $k=j+e+2$, and let $V_{j,e}$ be
the set of all arrays $w$ with the following property. With oracle
$x\oplus w^{<j}$ the program $\Phi_e$ halts on input $e$ after exactly $s$ steps
for some $s\ge k$, and $\tau_{j,s}(w)\restr k=w_j\restr k$. The sets $V_{j,e}$
are effectively open relative to $x$, uniformly in $j$ and $e$. The rows before
$j$ determine $s$, and the condition then prescribes the first $k$ bits of
$w_j$. Hence $\mu(V_{j,e})\le2^{-j-e-2}$, and the sum over \emph{all} pairs
$(j,e)$ is finite. By \cref{lem:randomness}(a), $m$ belongs to only finitely
many of these sets. The program contains the correct answers for these pairs.
For any other pair it finds a stage $s\ge k$ with
$\tau_{j,s}(m)\restr k=m_j\restr k$. This equality persists at later stages. As
$m\notin V_{j,e}$, the computation does not halt after $s$ or more steps, so
running it for $s$ steps decides whether $e\in Y_j'$.

By the recursion theorem we combine these reductions along $\prec$. To compute
$m_j$ for $j\prec i$ from $J_{<i}(x)$, the program applies its own reduction of
$Y_j$ to $J_{<j}(x)$ in order to compute $Y_j'$ from the column $J_{<j}(x)'$,
and $Y_j'$ computes $m_j$. To compute the column $J_{<j}(x)'$ from
$x\oplus m^{<i}$, the program applies its own reduction of $J_{<j}(x)$ to $Y_j$
and the reduction of $Y_j'$ to $Y_j\oplus m_j$. Induction on $i$ along $\prec$
proves that both programs are correct.
\end{proof}

By \eqref{eq:A-bound} and \cref{lem:marks}, for every sufficiently high $x$ and
every $m\in\Mark(x)$ we have
\begin{equation}\label{eq:cuts}
 H(x)\T x\oplus m,\qquad
 H(x)\nT x\oplus m^{<i}\quad\text{for all }i\in I .
\end{equation}

\subsection{Selection and constancy}
We shall twice need marks with additional properties. The next lemma provides
them as the least elements of the sections of one closed set.

\begin{lemma}\label{lem:selection}
Let $E\subseteq\Cantor\times\Arr$ be a Borel set such that for cofinally many
$w$ there is $z\in\Mark(w)$ with $(w,z)\in E$. Then there are a continuous
function $g\colon\Cantor\to\Cantor$ and a closed set
$K\subseteq\Cantor\times\Arr$ with nonempty sections such that, for every $v$,
\[
 v\T g(v),\qquad \min K_v\in\Mark(g(v)),\qquad (g(v),\min K_v)\in E .
\]
For all sufficiently high $v$ we have $g(v)\eqT v$, and then $\min K_v$ is a
mark at $v$.
\end{lemma}

\begin{proof}
Let $P^e_w$, $e\in\omega$, be the uniform enumeration of the $\Pi^0_1(w)$
classes of arrays. The sets $\{(w,z):z\in P^e_w\}$ are closed. The function
$w\mapsto\min P^e_w$ is Borel on the closed set where $P^e_w\ne\varnothing$.
Indeed, $z\in P^e_w$ is not the least element if and only if there are $j\in I$
and a word $\tau$, lexicographically smaller than $z_j\restr|\tau|$, such that
some $z'\in P^e_w$ agrees with $z$ before the row $j$ and $z'_j$ begins with
$\tau$. For given $j$ and $\tau$ this is a closed condition on $(w,z)$ by
compactness. So the graph of the function is Borel.

Hence the set $B_e$ of all $w$ such that $P^e_w\neq\varnothing$,
$\min P^e_w\in\ML_w$ and $(w,\min P^e_w)\in E$ is Borel. The union of these sets
is cofinal, so one of them is cofinal. \cref{lem:cones} gives a continuous
$g\colon\Cantor\to B_e$ with $v\T g(v)\T t\oplus v$. Put
$K=\{(v,z):z\in P^e_{g(v)}\}$. If $v\geT t$, then $g(v)\eqT v$ and
$\Mark(g(v))=\Mark(v)$.
\end{proof}

In the applications the input is $v=x\oplus r$ with a \emph{seed} $r\in\Cantor$.
The following lemma provides one mark for a set of seeds of positive measure.

\begin{lemma}\label{lem:fixing}
Let $\mathcal L\subseteq\Cantor\times\Cantor\times\Arr$ be closed, let $x$
compute a code of it, and suppose that for every $r$ the section
$\mathcal L_{x,r}$ is nonempty and its least member is random relative to
$x\oplus r$. Then there is $z\in\Mark(x)$ with
\[
 \mu\{r:z=\min\mathcal L_{x,r}\}>0 .
\]
\end{lemma}

\begin{proof}
The set $D=\Cantor\setminus U^x_1$ is a nonempty $\Pi^0_1(x)$ class contained in
$\ML_x$. Let $z$ be the least element of $\bigcup_{r\in D}\mathcal L_{x,r}$,
which is a $\Pi^0_1(x)$ class by projection. If $r\in D$ and
$z\in\mathcal L_{x,r}$, then $z=\min\mathcal L_{x,r}$. Such an $r$ exists, and
for it $r\in\ML_x$ and $z\in\ML_{x\oplus r}$. By \cref{lem:randomness}(b) we have
$z\in\ML_x$, so $z\in\Mark(x)$, and $r\in\ML_{x\oplus z}$. The
$\Pi^0_1(x\oplus z)$ class $\{s\in D:z\in\mathcal L_{x,s}\}$ contains $r$, so it
has positive measure by \cref{lem:randomness}(a), and $z=\min\mathcal L_{x,s}$
for all its elements~$s$.
\end{proof}

\subsection{Plan of the proof}\label{sec:plan}
The elements of $I\cup\{\top\}$ are called \emph{cuts}, and those of $I$ are the
\emph{proper} cuts. The rows before a cut $i$ are the rows $j\prec i$.

By \cref{lem:marks}(b) at the cut $\top$ and \cref{lem:cones} it is enough to compute, for
cofinally many $x$, some mark at $x$ from $H(x)$. The proof has three parts, which meet in \cref{prop:timed} and
\cref{prop:local}.

\emph{Prediction} (\cref{sec:reports,sec:timing}). We select marks
$m(v)$ as the least elements of the sections of one closed set, together with
finite tables that predict longer and longer words from finite parts of an
array. The prediction from $m(v)$ is a real of the same degree as $H(v)$, and it
is made within a time bound that is computable from $v$ and $H(v)$. If the rows
of $m(v)$ before a proper cut are kept and the other rows are chosen at random,
then the probability of predicting a long word correctly tends to zero, because
the kept rows do not compute $H(v)$. By \cref{prop:timed} one can find such words
of small probability from $v$, $H(v)$ and the rows before the cut.

\emph{Perturbation} (\cref{sec:comparison,sec:entropy,sec:local,sec:requests}).
This part concerns arbitrary finite tables. For each finite cutoff we
construct a random change of the rows of an array from $i$ onwards, driven by
finitely many fair bits. For fixed bits it nearly preserves the fair measure.
For a fixed array outside a small exceptional set, a suitably chosen word that is improbable given the rows
before $i$ remains improbable, after the change, given the rows before a
prescribed later cut $j$. This is proved by induction on $j$. A single row is
passed by a small random displacement. At a limit cut infinitely many rows have
to be passed at once. The words must be chosen before the cutoff is known, and the number of
rows that the change moves is not bounded in advance. For this we bias the law of the remaining rows
slightly in the direction of a random sign, and we compare the outcomes of the
two signs from time to time. The outcomes for all limit cuts are treated by a
single experiment. The density of its law is controlled by the variation of
bounded martingales.

\emph{Recovery} (\cref{sec:clocks,sec:fixed,sec:late}). We write $v=x\oplus r$
and use successive blocks of the \emph{seed} $r$ as the random bits of successive
changes. A change of the rows from $i$ onwards is made when an approximation to
the $i$th row of $m(v)$, computed from the earlier rows, is found to be correct to
a certain length. For a set of seeds $r$ of positive measure, all marks $m(v)$
arise by such changes from one source array. If the approximation becomes correct
late, then the block of $r$ used for the change is still unread when all words
needed in the perturbation argument have been found. After the change, the final
array would have to predict one of these words correctly, and this happens for
only a small proportion of the values of the block. At a density point of the
set of seeds there are therefore only finitely many late changes, for all rows
together. A finite table of these exceptions and a recursion along $\prec$ give
one program that computes $m(v)$ from $H(v)$.

The following arguments are adapted from~\cite{Srinivasan}: the use of random least
elements of closed classes, with selection and constancy on sets of positive
measure~\cite[\S3]{Srinivasan}, the comparison of least elements under a change of
variables and the use of small biases at a limit~\cite[\S4]{Srinivasan}, the decision
of one more jump by one more row~\cite[\S5]{Srinivasan}, the construction of reports by
a fixed point~\cite[\S6]{Srinivasan}, the averaging over a seed~\cite[\S7]{Srinivasan}
and the majority argument for commuting transformations~\cite[\S2]{Srinivasan}.
\Cref{tab:roadmap} lists the main ingredients and the places where they are used.

\begin{table}[ht]
\small
\renewcommand{\arraystretch}{1.15}
\begin{tabularx}{\linewidth}{@{}l>{\raggedright\arraybackslash}Xl@{}}
\toprule
Statement & Content & Used in\\
\midrule
\cref{lem:marks} & If $x$ computes $\prec$, then $x\oplus m^{<i}\eqT J_{<i}(x)$ for every
  mark $m$ at $x$, uniformly in $i$. & \cref{sec:reports,sec:timing,sec:late}\\
\cref{prop:transfer} & There is a point $q\in\Cube$ such that, for almost every $r$, $f(r)$
  has the least degree computing $r$ and $q$. & \cref{sec:reports}\\
\cref{prop:A-reports} & Finite parts of a mark at $v$ report on the names of a point $q$,
  which may depend on $v$. & \cref{lem:A-raw}\\
\cref{prop:timed} & Prediction tables, and words of small probability at every
  cut. & \cref{sec:clocks,sec:fixed,sec:late}\\
\cref{prop:pair} & For a given source, past and sign, the two timed outcomes and the
  coin are independent. & \cref{sec:local,sec:requests}\\
\cref{prop:B-cost} & For a fixed driver the absolute logarithm of the density has a uniform
  exponential moment. &
  \cref{sec:local}\\
\cref{prop:local} & For ordinary arrays a small probability is transferred to a later cut. &
  \cref{sec:clocks,sec:late}\\
\cref{prop:C-source} & One source array serves a set of seeds of positive
  measure. & \cref{sec:late}\\
\cref{lem:C-late} & At a density point of $G$ that belongs to $G$ only finitely many labels are late. &
  \cref{prop:recovery}\\
\cref{prop:recovery} & The mark $m(v)$ is computable from $H(v)$ for cofinally
  many $v$. & \cref{thm:main}\\
\bottomrule
\end{tabularx}
\medskip
\caption{The main ingredients of the proof.}
\label{tab:roadmap}
\end{table}

\section{Reporting a point of the Hilbert cube}\label{sec:reports}

By \eqref{eq:cuts} a mark $m$ at a sufficiently high $x$ satisfies
$H(x)\T x\oplus m$. We now arrange that finite parts of the mark carry
approximate information about $H(x)$, and that this information depends
continuously on the input. It concerns a point $q$ of the Hilbert cube $\Cube$
such that $H(x)$ has the least degree computing both $x$ and $q$. The result is
\cref{prop:A-reports}.

\subsection{Names}
Fix a computable partition of $\omega$ into blocks indexed by the pairs
$(j,k)\in\omega^2$, where the block of $(j,k)$ has $k$ elements and is empty for $k=0$. For
$\beta\in\Cantor$ let $\beta(j,k)$ be the midpoint of the dyadic interval of
length $2^{-k}$ in $[0,1]$ that corresponds to the restriction of $\beta$ to this
block. For $q\in\Cube$ put
\[
 V(q)=\{\beta\in\Cantor:|\beta(j,k)-q_j|\le2^{-k}\text{ for all }j,k\in\omega\}.
\]
The elements of $V(q)$ are the \emph{names} of $q$. The set $V(q)$ is nonempty,
a name determines $q$, and the relation $\beta\in V(q)$ is closed in
$(q,\beta)$. An oracle \emph{computes} $q$ if it computes a name of $q$.
Equivalently, given $(j,k)$ it computes a rational number within $2^{-k}$ of
$q_j$, since an approximation of precision $2^{-k-2}$ can be rounded to the
nearest midpoint. Names and the resulting degrees of the points of $\Cube$, the
continuous degrees, were introduced by Miller~\cite{Miller}.

For a clopen set $S$, compactness shows that $V(q)\subseteq S$ if and only if
finitely many of the sets $\{\beta:|\beta(j,k)-q_j|>2^{-k}\}$ cover
$\Cantor\setminus S$. This condition is open in $q$. It can be \emph{confirmed}
by a computation that uses a finite part of any name of~$q$.

The next lemma is a case of a theorem of Miller~\cite[Corollary~4.3]{Miller}, with the
point $(w,q)$ of $\Cantor\times\Cube$ and the point $h$ of $\Cantor$. Miller deduces it
from a theorem of Selman~\cite{Selman} on enumeration reducibility,
see~\cite[Theorem~4.2]{Miller}. We give a direct category argument for the names used here.

\begin{lemma}\label{lem:A-names}
Let $w,h\in\Cantor$ and $q\in\Cube$, and suppose that $w\oplus\beta$ computes
$h$ for every $\beta\in V(q)$. Then there is $e\in\omega$ such that
$\Phi_e(w\oplus\beta)=h$ for every $\beta\in V(q)$.
\end{lemma}

\begin{proof}
Let $V^\circ(q)\subseteq V(q)$ be the set given by the strict inequalities
$|\beta(j,k)-q_j|<2^{-k}$. It is a product of nonempty sets over the blocks, so
it is nonempty and compact. By the Baire category theorem there are $e_0$ and a
word $\tau$ with $[\tau]\cap V^\circ(q)\ne\varnothing$ such that the set of all
$\beta$ with $\Phi_{e_0}(w\oplus\beta)=h$ is dense in $[\tau]\cap V^\circ(q)$.

From any $\beta\in V(q)$ one can enumerate the words $\tau'\succeq\tau$ with
$[\tau']\cap V^\circ(q)\neq\varnothing$, since this is an open condition on $q$
given by strict inequalities for finitely many coordinates. To find the $n$th bit
of $h$, search for such a $\tau'$ for which $\Phi_{e_0}$ computes an $n$th bit from
$w$ and the bits of $\tau'$ alone, and return this bit. By density the search
terminates, and the bit is correct.
\end{proof}

\subsection{Adjoining a random seed}
Let $f$ be a Borel function such that $f(r)$ computes $r$ and the degree of
$f(r)$ does not change under computable permutations of the bits of $r$, for
almost every $r$. By \cref{prop:transfer} there is one point $q\in\Cube$ such
that, for almost every $r$, the degree of $f(r)$ is the least degree computing
both $r$ and $q$. The first application compares $H(x\oplus r)$ with~$H(x)$. The passage
from almost every seed to a cone is that of the proof
of~\cite[Theorem~2.1]{Srinivasan}.

\begin{lemma}\label{lem:joins}
For all sufficiently high $x$,
\begin{equation}\label{eq:joins}
 H(x\oplus r)\eqT H(x)\oplus r\qquad\text{for almost every }r .
\end{equation}
\end{lemma}

\begin{proof}
Let $b\in\Cantor$. The function $f(r)=H(b\oplus r)$ satisfies the hypotheses of
\cref{prop:transfer}, because $H$ computes its input, $H$ is Turing invariant and
$b\oplus(r\circ\pi)\eqT b\oplus r$ for every computable permutation $\pi$. Let $q$ be the resulting point. If $s$ and $t$ are
independent and fair, then $s$ and $s\oplus t$ are both fair. Hence for almost
every pair $(s,t)$ the degree of $H(b\oplus s)$ is the least one computing $s$
and $q$, and the degree of $H(b\oplus(s\oplus t))$ is the least one computing
$s$, $t$ and $q$. It follows that
\[
 H\bigl((b\oplus s)\oplus t\bigr)\eqT H\bigl(b\oplus(s\oplus t)\bigr)
 \eqT H(b\oplus s)\oplus t .
\]
By Fubini's theorem, $x=b\oplus s$ satisfies \eqref{eq:joins} for almost
every~$s$. The set of all $x$ with \eqref{eq:joins} is therefore cofinal. It is
Borel and Turing invariant, so by \cref{lem:cones} it contains a cone.
\end{proof}

\subsection{Continuous reports}
Let $\mathfrak M$ be the compact convex set of all Borel probability measures
on $\Arr\times\Cantor$ whose projection to $\Arr$ is~$\mu$. For
$\gamma\in\mathfrak M$, a word $\sigma$ and a clopen set $S\subseteq\Cantor$
put
\[
 \gamma(S\mid\sigma)=2^{|\sigma|}\,\gamma([\sigma]\times S).
\]
This is the probability of $S$ if the array begins with $\sigma$. The functions
$\gamma\mapsto\gamma(S\mid\sigma)$ generate the topology of $\mathfrak M$. We
think of $\gamma$ as a device that reads an array bit by bit and reports a
probability for each $S$. Throughout the paper $\theta=1/16$.

\begin{proposition}\label{prop:A-reports}
There are a continuous map $v\mapsto\gamma_v$ from $\Cantor$ to $\mathfrak M$
and a closed set $K^1\subseteq\Cantor\times\Arr$ with nonempty sections such
that, for every sufficiently high $v$, the array $z=\min K^1_v$ is a mark at $v$
and there is a point $q\in\Cube$ with the following properties.
\begin{enumerate}[label=(\alph*)]
\item The degree of $H(v)$ is the least degree computing both $v$ and $q$.
\item For every clopen set $S\supseteq V(q)$ there are $j\in\omega$ and a neighborhood $U$
of $v$ such that $\gamma_{v'}(S\mid z\restr k)\ge1-\theta$ for all $k\ge j$ and all
$v'\in U$.
\end{enumerate}
\end{proposition}

The construction adapts~\cite[Lemma~6.1]{Srinivasan} and its proof. There the reports concern the bits of a real whose degree is the value of
the function. Here the value also depends on $v$, and the reports are measures that
describe the set $V(q)$. The signals below
correspond to the coding in~\cite[\S6.1]{Srinivasan}. The change of coordinates to
$(p_k+\val(r))/2$ is that in the proof of~\cite[Lemma~3.2]{AIMS}, where it is used to
show that the continuous degrees are almost total. \Cref{lem:A-fixed} corresponds
to~\cite[Lemma~6.3]{Srinivasan}. Suitable reports satisfy a closed condition,
but in general $v$ does not compute a solution. We therefore look for inputs that
encode a solution for the computations with these very inputs, and we find them
by a fixed point theorem. Fixed points were used earlier by
Miller~\cite[\S6]{Miller} to construct a continuous degree that is not the degree of a real,
and by Levin to construct neutral measures, see~\cite[Theorem~3.2]{DayMiller} for a proof by
Kakutani's theorem and~\cite[Remark~1.2]{AIMS}.

\subsubsection*{Signals}
Let $\val(y)=\sum_ny(n)2^{-n-1}$ for $y\in\Cantor$. For
$w=b\oplus(r\oplus\bigoplus_kt_k)$ put
\[
 b(w)=b,\qquad p(w)=\bigl(2\val(t_k)-\val(r)\bigr)_{k\in\omega}.
\]
If $p(w)\in\Cube$, we call $w$ a \emph{signal} of the pair $(b(w),p(w))$ with
seed~$r$. The pair depends continuously on $w$, and $w$ computes $b(w)$, $r$ and
$p(w)$. Conversely, for $(b,p)\in\Cantor\times\Cube$ and $r\in\Cantor$, binary
expansions of the numbers $(p_k+\val(r))/2$ give a signal $w_r(b,p)$ of $(b,p)$
with seed~$r$. For all but countably many $r$ none of these numbers is a dyadic
rational, and the signal is unique. For the other $r$ we choose the least one.
Hence, for almost every~$r$,
\begin{equation}\label{eq:A-signal}
\begin{gathered}
 \text{the map }(b',p')\mapsto w_r(b',p')\text{ is continuous at }(b,p),\\
 w_r(b,p)\text{ is computable from }b\oplus r\text{ and any name of }p .
\end{gathered}
\end{equation}

\subsubsection*{A fixed point}
Let $\iota=(e,\varrho)$ range over $\omega\times\bits$, and let $\mu_\varrho$ be
the fair measure conditioned on $[\varrho]$. For $w\in\Cantor$ and $z\in\Arr$ let
$o_{e,j}(w,z)$ be the longest word of length at most $j$ whose bits are computed
by $\Phi_e$ with oracle $w\oplus z$ within $j$ steps each, with queries only to
the first $j$ bits of $w$ and of $z$. These words are extended when $j$
increases. Let $\mathcal P$ be the space of all families $p=(p_\iota)_\iota$ of
elements of $\mathfrak M$. The numbers $p_\iota(S\mid\sigma)$, listed in a
computable order, identify $\mathcal P$ with a compact convex subset of $\Cube$.
Let $\mathcal S$ be the set of all $(b,p)\in\Cantor\times\mathcal P$ such that
\begin{equation}\label{eq:A-dominate}
 p_\iota(S\mid z\restr k)\ \ge\
 \mu_\varrho\bigl\{r:[o_{e,j}(w_r(b,p),z)]\subseteq S\bigr\}
\end{equation}
for all $\iota=(e,\varrho)$, all clopen $S\subseteq\Cantor$, all $z\in\Arr$ and
all $j\le k$. On the right is the probability that after $j$ steps $\Phi_e$ has
placed its output in $S$, if its oracle consists of the signal of $(b,p)$ with a
random seed in $[\varrho]$ and of~$z$.

\begin{lemma}\label{lem:A-fixed}
The set $\mathcal S$ is closed, and for every $b\in\Cantor$ there is
$p\in\mathcal P$ with $(b,p)\in\mathcal S$.
\end{lemma}

\begin{proof}
The right side of \eqref{eq:A-dominate} depends only on $j$ bits of $z$. By
\eqref{eq:A-signal} and bounded convergence it is continuous in $(b,p)$. Hence
$\mathcal S$ is closed.

Fix $b$, and for $l\in\omega$ let $\mathcal P_l$ be the set of all $p\in\mathcal P$
that satisfy \eqref{eq:A-dominate} whenever $j\le l$. These sets are compact and
decrease with $l$, and $(b,p)\in\mathcal S$ for every $p$ in their intersection. So it
suffices to show that $\mathcal P_l$ is nonempty. For $p\in\mathcal P$ let
$T_l(p)_\iota$ be the law of the pair
\[
 \bigl(z,\ o_{e,l}(w_r(b,p),z)0^\infty\bigr),
\]
where $z$ and $r$ are independent with laws $\mu$ and $\mu_\varrho$. The map
$T_l\colon\mathcal P\to\mathcal P$ is continuous for the same reason as above, so it
has a fixed point $p$ by the Schauder--Tychonoff theorem. We claim that
$p\in\mathcal P_l$. Let $j\le\min(k,l)$, let $z'$ agree with $z$ on the first $k$
bits and put $w=w_r(b,p)$. If $[o_{e,j}(w,z)]\subseteq S$, then $o_{e,l}(w,z')$
extends $o_{e,j}(w,z)$, so $o_{e,l}(w,z')0^\infty\in S$. Averaging over $r$ and over
$z'\in[z\restr k]$ gives \eqref{eq:A-dominate}.
\end{proof}

\begin{proof}[Proof of \cref{prop:A-reports}]
Let $W$ be the closed set of all $w$ with $p(w)\in\Cube$ and
$(b(w),p(w))\in\mathcal S$. For $\iota\in\omega\times\bits$ and $w\in W$ let
$\gamma^\iota_w=p(w)_\iota\in\mathfrak M$, which is continuous in~$w$. We first
show that for cofinally many $w\in W$ there are $z\in\Mark(w)$, $\iota$ and
$q\in\Cube$ such that
\begin{enumerate}[label=(\roman*)]
\item the degree of $H(w)$ is the least degree computing both $w$ and $q$,
\item for every clopen $S\supseteq V(q)$ there are $j\in\omega$ and a neighborhood $U$ of $w$
such that $\gamma^\iota_{w'}(S\mid z\restr k)\ge1-\theta$ for all $k\ge j$ and all
$w'\in W\cap U$.
\end{enumerate}

Let $b$ be so high that \eqref{eq:cuts} holds at all inputs above $b$ and that
$b$ computes a code of the closed set of all $(b',s)$ with
$(b',(\val(s_k))_k)\in\mathcal S$, where $s_k$ is the $k$th column of
$s\in\Cantor$. Let $z\in\Mark(b)$. By \cref{lem:A-fixed} and
\cref{lem:randomness}(c) there is $s$ with $z\in\ML_{b\oplus s}$ such that
$p=(\val(s_k))_k$ satisfies $(b,p)\in\mathcal S$. Write $w_r=w_r(b,p)$. Then
$w_r\in W$ and $b\T w_r$ for every~$r$. For almost every $r$ the array $z$ is
random relative to $b\oplus s\oplus r$ by \cref{lem:randomness}(b), and this
oracle computes $w_r$ by \eqref{eq:A-signal}. So $z\in\Mark(w_r)$ by
\cref{lem:marks}(a).

The function $f(r)=H(w_r)$ satisfies the hypotheses of \cref{prop:transfer}.
Indeed, $H(w_r)$ computes $w_r$ and hence $r$. If $\pi$ is a computable
permutation of $\omega$, then for almost every $r$ the signals $w_r$ and
$w_{r\circ\pi}$ compute each other by \eqref{eq:A-signal}, since each of them
computes $b$, $p$ and both seeds. We obtain $q\in\Cube$ such that for almost
every $r$ the degree of $H(w_r)$ is the least one computing $r$ and $q$. Since
$r\T w_r\T H(w_r)$, it is also the least one computing $w_r$ and $q$, which is
(i) at $w=w_r$.

By \eqref{eq:cuts}, for almost every $r$ the oracle $w_r\oplus z$ computes
$H(w_r)$ and therefore a name of $q$. Hence there is $e$ such that
$\Phi_e(w_r\oplus z)\in V(q)$ for a set of seeds $r$ of positive measure. By the
density theorem some word $\varrho$ satisfies
\[
 \mu_\varrho\{r:\Phi_e(w_r\oplus z)\in V(q)\}>1-\theta .
\]
Let $\iota=(e,\varrho)$, and let $S\supseteq V(q)$ be clopen. If
$\Phi_e(w_r\oplus z)\in V(q)$, then $[o_{e,j}(w_r,z)]\subseteq S$ for all large
$j$. Hence the right side of \eqref{eq:A-dominate} at $(b,p)$ and $z$ is greater
than $1-\theta$ for some $j$. By continuity the same holds, with this $j$, at all
pairs $(b',p')$ close to $(b,p)$. If $(b',p')\in\mathcal S$, then
\eqref{eq:A-dominate} gives $p'_\iota(S\mid z\restr k)>1-\theta$ for all
$k\ge j$. This proves (ii) at $w=w_r$ for every~$r$. Almost every $r$ has all
these properties, and $b$ was arbitrarily high. So the inputs $w_r$ obtained in
this way are cofinal.

There are countably many $\iota$, so we can fix one that occurs for cofinally
many~$w$. Let $E$ be the set of all $(w,z)\in W\times\Arr$ for which some $q$
satisfies (i) and (ii) with this~$\iota$. We check that $E$ is Borel. In (i) the
point $q$ has a name $\Phi_{e_0}(H(w))$ for some $e_0$, and for fixed $e_0$ it is
a Borel function of $w$ on a Borel set. By \cref{lem:A-names} the rest of (i)
says that for some $e_1$ and all $n$ the first $n$ bits of
$\Phi_{e_1}(w\oplus\beta)$ are those of $H(w)$ for all $\beta\in V(q)$. For fixed
$e_1$ and $n$ this is open in $(w,H(w),q)$ by compactness. In (ii) the condition
$V(q)\subseteq S$ is open in $q$, and we may take $U=[w\restr n]$ for some $n\in\omega$. For
fixed $S$, $n$ and $k$ the condition that $\gamma^\iota_{w'}(S\mid z\restr k)\ge1-\theta$ for
all $w'\in W\cap[w\restr n]$ depends only on $w\restr n$ and $z\restr k$. Thus $E$ is Borel.

\cref{lem:selection} gives a continuous $g$ and a closed $K^1$ such that
$(g(v),\min K^1_v)\in E$ for every $v$. In particular $g(v)\in W$, and we put
$\gamma_v=\gamma^\iota_{g(v)}$. For all sufficiently high $v$ we have
$g(v)\eqT v$. Then $\min K^1_v$ is a mark at $v$ and $H(g(v))\eqT H(v)$, so
(i) at $g(v)$ gives~(a). Since $g$ is continuous, (ii) at $g(v)$ gives~(b).
\end{proof}

\section{Prediction with a time bound}\label{sec:timing}

The reports of \cref{prop:A-reports} are correct for all sufficiently long
prefixes of the mark, but nothing bounds the necessary length. We obtain a bound
by averaging over a random seed. By \cref{lem:A-branches} the inputs can be chosen
so that finite prefixes predict the averages of the limits with a known error. In
\cref{lem:A-raw} this gives finite tables that compute $H(x)$ from a mark, and a
time bound that is computable from $x$ and $H(x)$ alone. Finally, we change the
tables so that a long prediction certifies that the shorter ones were made in
time. This is \cref{prop:timed}, the only result of the section that is used
later. The proof of \cref{lem:A-branches} adapts the averaging of weakly convergent
functions in~\cite[Lemma~7.2]{Srinivasan} and the coding of an input together with a
seed in~\cite[Lemma~7.3]{Srinivasan}. The choice of the mark in the proof of
\cref{lem:A-raw} follows the proof of~\cite[Theorem~7.1]{Srinivasan}.

\subsection{Averaging along branches}
Let $\mathcal A_k$ be the finite algebra of all clopen subsets of $\Cantor$ that
are determined by the first $k$ bits. Expectations are taken over a fair seed~$r$.

\begin{lemma}\label{lem:A-branches}
Let $v\mapsto\gamma_v$ be a continuous map from $\Cantor$ to $\mathfrak M$.
There are integers $0=\kappa_0<\kappa_1<\cdots$ and $0\le h_0<h_1<\cdots$, points
$v_k(x,r)\in\Cantor$ that depend only on $x\restr k$ and $r\restr\kappa_k$, a
continuous map $\chi\colon\Cantor\times\Cantor\to\Cantor$ and a conull Borel set
$Z\subseteq\Arr$ with the following properties.
\begin{enumerate}[label=(\alph*)]
\item We have $v_k(x,r)\to\chi(x,r)$ for all $x$ and $r$, and
$\chi(x,r)\eqT x\oplus r$ for all sufficiently high $x$ and all $r$.
\item Let $x\in\Cantor$ and $z\in Z$, and put
$\varphi_k(S,r)=\gamma_{v_k(x,r)}(S\mid z\restr h_k)$. For almost every $r$ the
limit $\varphi_\infty(S,r)=\lim_k\varphi_k(S,r)$ exists for every clopen $S$.
There is $k_0$, depending only on $z$, such that for all $k\ge k_0$ and all
$S\in\mathcal A_k$,
\[
 \bigl|\E\bigl[\varphi_\infty(S,r)\bigm|r\restr\kappa_k\bigr]
   -\varphi_k(S,r)\bigr|\le\theta2^{-k}
 \qquad\text{for almost every }r .
\]
\end{enumerate}
\end{lemma}

\begin{proof}
Let $Q_S(v,z)=\limsup_k\gamma_v(S\mid z\restr k)$. For fixed $v$ and $S$ the
functions $z\mapsto\gamma_v(S\mid z\restr k)$ form a bounded martingale. They
converge to $Q_S(v,\,\cdot\,)$ almost everywhere, and
$\int_{[\sigma]}Q_S(v,z)\,d\mu(z)=\gamma_v([\sigma]\times S)$ for every
word~$\sigma$. This integral is continuous in $v$. Since $0\le Q_S\le1$ and the
indicators of cylinders span a dense subspace of $L^2(\Arr)$, the map
$v\mapsto Q_S(v,\,\cdot\,)\in L^2(\Arr)$ is weakly continuous.

Put $\varepsilon_k=\theta2^{-k}/6$. We define $\kappa_k$, words $\tau(\xi,\rho)$
for $\xi\in2^k$ and $\rho\in2^{\kappa_k}$, and the points
$v(\xi,\rho)=\tau(\xi,\rho)0^\infty$ by recursion on $k$, beginning with the empty
word. Suppose that this has been done for $k$, and let $\xi\in2^k$,
$\rho\in2^{\kappa_k}$ and $i<2$. If $e\to\infty$ through the integers of the same
parity as $i$, then $\tau(\xi,\rho)0^e10^\infty\to v(\xi,\rho)$, so the functions
$Q_S(\tau(\xi,\rho)0^e10^\infty,\,\cdot\,)$ converge weakly to
$Q_S(v(\xi,\rho),\,\cdot\,)$ for every $S\in\mathcal A_k$. By the Banach--Saks theorem~\cite{BanachSaks} in the Hilbert
space $L^2(\Arr)^{\mathcal A_k}$, the arithmetic means along some subsequence
converge in norm. Hence for every sufficiently large $l$ there are $2^l$
exponents $e$ of the parity of $i$ for which the mean of these functions is as
close to $Q_S(v(\xi,\rho),\,\cdot\,)$ in $L^2(\Arr)$ as we like, for all
$S\in\mathcal A_k$. Choose one $l=l_k\ge1$ for the finitely many triples
$(\xi,\rho,i)$ and put $\kappa_{k+1}=\kappa_k+l_k$. Assign the exponents chosen for
$(\xi,\rho,i)$ bijectively to the words $\rho'\in2^{l_k}$, and let
$\tau(\xi i,\rho\rho')=\tau(\xi,\rho)0^e1$ for the exponent $e$ of $\rho'$. By
Chebyshev's inequality we may thus assume that for $z$ outside a set of measure
at most $2^{-k}$ and for all $\xi$, $\rho$, $i$ and $S\in\mathcal A_k$,
\begin{equation}\label{eq:A-children}
 \Bigl|2^{-l_k}\sum_{\rho'\in2^{l_k}}Q_S(v(\xi i,\rho\rho'),z)
  -Q_S(v(\xi,\rho),z)\Bigr|\le\varepsilon_k .
\end{equation}
Since the martingales converge almost everywhere, there is $h_k$, larger than $h_{k-1}$ if $k\ge1$, such
that for $z$ outside a set of measure at most $2^{-k}$ and for all $\xi\in2^k$,
$\rho\in2^{\kappa_k}$ and $S\in\mathcal A_k$,
\begin{equation}\label{eq:A-limits}
 \bigl|\gamma_{v(\xi,\rho)}(S\mid z\restr h_k)-Q_S(v(\xi,\rho),z)\bigr|
 \le\varepsilon_k .
\end{equation}
Put $v_k(x,r)=v(x\restr k,r\restr\kappa_k)$, and let $\chi(x,r)$ be the common
extension of the words $\tau(x\restr k,r\restr\kappa_k)$. Let $Z$ be the Borel set
of all $z$ for which \eqref{eq:A-children} and \eqref{eq:A-limits} hold for all
sufficiently large $k$. It is conull by the Borel--Cantelli lemma.

(a) The point $v_k(x,r)$ extends the $k$th of these words, so
$v_k(x,r)\to\chi(x,r)$. If $x$ computes the numbers $\kappa_k$ and the
words $\tau(\xi,\rho)$, then $x\oplus r$ computes $\chi(x,r)$. Conversely,
$\chi(x,r)=0^{e_0}10^{e_1}1\cdots$, where $x(k)$ is the parity of $e_k$. So
$\chi(x,r)$ computes $x$ and hence the words $\tau(\xi,\rho)$, and then the
exponents $e_k$ determine~$r$.

(b) Let \eqref{eq:A-children} and \eqref{eq:A-limits} hold for $z$ at all levels
$l\ge k$, and let $S\in\mathcal A_k$. By \eqref{eq:A-limits}, $\varphi_l(S,r)$
and $Q_S(v_l(x,r),z)$ differ by at most $\varepsilon_l$. We average over the bits
of $r$ in $[\kappa_l,\kappa_{l+1})$ and use \eqref{eq:A-children} to obtain
\[
 \bigl|\E[\varphi_{l+1}(S,r)\mid r\restr\kappa_l]-\varphi_l(S,r)\bigr|
 \le\varepsilon_{l+1}+\varepsilon_l+\varepsilon_l\le3\varepsilon_l .
\]
These errors are summable. If we subtract from $\varphi_l(S,r)$ the sum of the
differences $\E[\varphi_{j+1}(S,r)\mid r\restr\kappa_j]-\varphi_j(S,r)$ over
$k\le j<l$, we obtain a bounded martingale. Hence $\varphi_l(S,r)$ converges for
almost every $r$, and the conditional expectation of the limit given
$r\restr\kappa_k$ differs from $\varphi_k(S,r)$ by at most
$\sum_{l\ge k}3\varepsilon_l=\theta2^{-k}$.
\end{proof}

\subsection{Prediction tables}
We present computations with an array as an oracle by finite tables. The
\emph{stage} $s$ bounds the part of the input that is used and the length of the
output.

\begin{definition}\label{def:tables}
A sequence of \emph{prediction tables} consists of functions $d_s$,
$s\in\omega$, on $\Cantor\times\Arr$ whose values are binary words of length at
most $s$. The value $d_s(v,m)$ depends only on $v\restr s$ and on the first $s$
bits of the rows $m_j$ with $j<s$, and $d_{s+1}(v,m)$ extends $d_s(v,m)$. Put
$d_\infty(v,m)=\bigcup_sd_s(v,m)$. For fixed $v$, a word $u$, $s\le\infty$ and
$i\in I\cup\{\top\}$ let
\[
 \cU(u,s)=\{m\in\Arr:d_s(v,m)\succeq u\},\qquad
 p_i(u,s;m)=\mu\bigl(\cU(u,s)\mid m^{<i}\bigr),
\]
where the conditional probability fixes the rows of $m$ before $i$ and
integrates over independent fair rows from $i$ onwards.
\end{definition}

The sets $\cU(u,s)$ increase with $s$. If $s$ is finite, then $\cU(u,s)$ is
clopen, and $p_i(u,s;m)$ is a rational number that can be computed from $\code$,
$v$ and~$m^{<i}$.

\begin{lemma}\label{lem:A-raw}
There are a sequence of prediction tables $d^0_s$ and a program $\Delta$ with
oracle $\code$ such that for cofinally many $x$ there is $z\in\Mark(x)$ with
$d^0_\infty(x,z)=H(x)$ and
\[
 |d^0_s(x,z)|\ge n\quad\text{for }s=\Delta(x,H(x),n),
 \qquad\text{for all }n\in\omega .
\]
\end{lemma}

Thus $\Delta$ bounds the time in which $H(x)$ is predicted from $z$, without
access to~$z$.

\begin{proof}
Take $v\mapsto\gamma_v$ and $K^1$ from \cref{prop:A-reports}, and apply
\cref{lem:A-branches} to this family. Let $x$ be sufficiently high and put
$a=H(x)$.

\smallskip
\noindent\emph{The mark and the seeds.}
The set of all $(x',r,z)$ with $z\in K^1_{\chi(x',r)}$ is closed, and $x$
computes a code of it. For every $r$ we have $\chi(x,r)\eqT x\oplus r$, so
$\min K^1_{\chi(x,r)}$ is random relative to $x\oplus r$. By \cref{lem:fixing}
there is $z\in\Mark(x)$ such that $z=\min K^1_{\chi(x,r)}$ for a set of seeds $r$
of positive measure. By \cref{lem:randomness}(a) we have $z\in Z$. Define
$\varphi_k$ and $\varphi_\infty$ as in \cref{lem:A-branches}(b) for these $x$
and~$z$. For almost every $r$,
\[
 H(\chi(x,r))\eqT H(x\oplus r)\eqT a\oplus r
\]
by \cref{lem:joins}. We apply \cref{prop:A-reports} at $v=\chi(x,r)$ and with
$v'=v_k(x,r)$. For a set of seeds $r$ of positive measure there is $q_r\in\Cube$
such that $a\oplus r$ computes $q_r$, such that $x\oplus r\oplus\beta$ computes
$a$ for every $\beta\in V(q_r)$, and such that $\varphi_\infty(S,r)\ge1-\theta$
for every clopen $S\supseteq V(q_r)$. By \cref{lem:A-names} and countability
there are $e_0,e_1\in\omega$ and a set $\Omega\subseteq\Cantor$ of positive
measure such that for every $r\in\Omega$
\begin{gather}
 \Phi_{e_0}(a\oplus r)\in V(q_r)\quad\text{for some }q_r\in\Cube,
   \notag\\
 \Phi_{e_1}(x\oplus r\oplus\beta)=a\quad\text{for every }\beta\in V(q_r),
   \label{eq:A-seed-read}\\
 \varphi_\infty(S,r)\ge1-\theta\quad
   \text{for every clopen }S\supseteq V(q_r).\label{eq:A-seed-report}
\end{gather}
For given $e_0$ and $e_1$ the set $\Omega$ of all $r$ with these properties is
Borel, as in the proof of \cref{prop:A-reports}. Choose a word $\varrho$ with
$\mu_\varrho(\Omega)>1-\theta$ and an integer $k_*\ge|\varrho|$ that is at least
the number $k_0$ in \cref{lem:A-branches}(b) for this~$z$.

\smallskip
\noindent\emph{Votes.}
For $u\in2^n$ and $k\ge\max(n,k_*)$ let $S_{u,k}(r)$ be the set of all
$\beta\in\Cantor$ for which $\Phi_{e_1}$ with oracle $x\oplus r\oplus\beta$
computes the bits of $u$ within $k$ steps each, with queries only to the first
$k$ bits of $x$, $r$ and $\beta$. This set belongs to $\mathcal A_k$, depends
only on $x\restr k$ and $r\restr k$, and increases with $k$. For $m\in\Arr$ let
\[
 \delta_{u,k}(x,m)
 =\int\gamma_{v_k(x,r)}\bigl(S_{u,k}(r)\bigm|m\restr h_k\bigr)\,d\mu_\varrho(r).
\]
This number depends only on $x\restr k$ and $m\restr h_k$. For fixed $k$ and $r$
the sets $S_{u,k}(r)$ with $u\in2^n$ are pairwise disjoint, so
$\delta_{u,k}(x,m)>1/2$ for at most one $u\in2^n$.

Let $m=z$. Since $\kappa_k\ge k\ge|\varrho|$, the set $S_{u,k}(r)$ is constant on
cylinders of length $\kappa_k$, and these subdivide $[\varrho]$. By
\cref{lem:A-branches}(b),
\begin{equation}\label{eq:A-vote}
 \Bigl|\delta_{u,k}(x,z)
   -\int\varphi_\infty(S_{u,k}(r),r)\,d\mu_\varrho(r)\Bigr|\le\theta .
\end{equation}
If $u\not\preceq a$ and $r\in\Omega$, then $S_{u,k}(r)$ is disjoint from
$V(q_r)$ by \eqref{eq:A-seed-read}, and \eqref{eq:A-seed-report} for its
complement shows that the integrand in \eqref{eq:A-vote} is at most $\theta$.
Hence
\begin{equation}\label{eq:A-wrong}
 \delta_{u,k}(x,z)\le3\theta<1/2\qquad(u\not\preceq a).
\end{equation}
On the other hand, \eqref{eq:A-seed-report} and \eqref{eq:A-vote} give
\begin{equation}\label{eq:A-right}
 \delta_{u,k}(x,z)\ge(1-2\theta)(1-\theta)-\theta>1/2
 \quad\text{if}\quad
 \mu_\varrho\{r\in\Omega:V(q_r)\subseteq S_{u,k}(r)\}>1-2\theta .
\end{equation}

\smallskip
\noindent\emph{The tables.}
For $m\in\Arr$ and $n\ge1$ let $k_n(x,m)$ be the least $k\ge\max(n,k_*)$ such
that $\delta_{u,k}(x,m)>1/2$ for some $u\in2^n$, and let $u_n(x,m)$ be this word
$u$. If there is no such $k$, then $k_n(x,m)=\infty$. Let $d^0_s(x,m)$ be the
longest word $u$ of length at most $s$ such that
\[
 k_n(x,m)<\infty,\quad h_{k_n(x,m)}\le s\quad\text{and}\quad u\restr n=u_n(x,m)
 \qquad\text{for }1\le n\le|u| .
\]
The truth values of the inequalities $\delta_{u,k}(x,m)>1/2$ depend only on $x\restr k$ and
$m\restr h_k$, and the table of these values is part of $\code$.
These words are extended when $s$ increases. If $h_k\le s$, then $k\le s$, so
$d^0_s(x,m)$ depends only on $x\restr s$ and $m\restr s$. Thus $(d^0_s)_s$ is a
sequence of prediction tables. By \eqref{eq:A-wrong}, $u_n(x,z)=a\restr n$ for
all $n$ with $k_n(x,z)<\infty$.

\smallskip
\noindent\emph{The time bound.}
Let $n\ge1$ and $u=a\restr n$. From $x$ and $a$ we search for
$k\ge\max(n,k_*)$ such that
\begin{equation}\label{eq:prefix-search}
 \mu_\varrho\bigl\{r:\Phi_{e_0}(a\oplus r)\text{ confirms the inclusion in }
   S_{u,k}(r)\bigr\}>1-\theta .
\end{equation}
Here the procedure that confirms inclusions from names is run on the output of
$\Phi_{e_0}(a\oplus r)$ for every $r$, also if this output is not a name. The set
of seeds in \eqref{eq:prefix-search} is effectively open relative to
$x\oplus a$, uniformly in $k$, so the search is effective. For $r\in\Omega$ the
clopen sets $S_{u,k}(r)$ increase with $k$ and cover the compact set $V(q_r)$ by
\eqref{eq:A-seed-read}. Hence the inclusion is confirmed for all large $k$, and
the search succeeds because $\mu_\varrho(\Omega)>1-\theta$. For $r\in\Omega$ a
confirmed inclusion is true. So the number $k$ found satisfies the condition in
\eqref{eq:A-right}, and $k_n(x,z)\le k$.

Let $\Delta(x,a,n)$ be the maximum of $n$ and of the numbers $h_k$ for the levels
$k$ found in this way for the lengths $1,\ldots,n$. At the stage
$s=\Delta(x,a,n)$ we have $d^0_s(x,z)\succeq a\restr n$. In particular
$d^0_\infty(x,z)=a$.

The tables $d^0_s$ and the program $\Delta$ depend on $x$ only through the choice
of $e_0$, $e_1$, $\varrho$ and $k_*$. There are countably many choices, so one of
them is correct for cofinally many~$x$.
\end{proof}

\subsection{Chains of predictions}
A time bound for the computation at the mark says nothing about other arrays. We
now change the tables so that a long prediction is made only at arrays at which
the shorter predictions met their deadlines. The following notion records the
relation between successive predictions.

\begin{definition}\label{def:chain}
Fix $v$ and $t\le\infty$. A finite or infinite list $(u_0,s_0),(u_1,s_1),\ldots$
of words and stages is a \emph{chain at $t$} if the words increase by extension,
the stages are finite, nondecreasing and at most $t$, and
\[
 \cU(u_{n+1},t)\subseteq\cU(u_n,s_n)\qquad\text{for all }n .
\]
\end{definition}

Thus every array that predicts $u_{n+1}$ by the stage $t$ has already predicted
$u_n$ by the stage $s_n$. Since $\cU(u,s)$ increases with $s$, sublists of
chains at $t$ are chains at $t$, and a chain at $\infty$ whose stages are at most
$t$ is a chain at~$t$.

\begin{proposition}\label{prop:timed}
There are a closed $K\subseteq\Cantor\times\Arr$ with nonempty sections and a
sequence of prediction tables with the following property. For every
sufficiently high $v$ the array $m(v)=\min K_v$ is a mark at $v$, and
$A(v)=d_\infty(v,m(v))$ satisfies $A(v)\eqT H(v)$. Moreover, one program with
oracles $\code$, $v$, $A(v)$ and $m(v)^{<i}$, for all sufficiently high $v$ and
all $i\in I$, answers successive requests for precisions $L\ge1$ by pairs $(u,s)$
such that
\[
 u\preceq A(v),\qquad m(v)\in\cU(u,s),\qquad p_i(u,\infty;m(v))\le2^{-L},
\]
and the sequence of its answers is a chain at $\infty$. Each request is answered
before the next one is specified.
\end{proposition}

\begin{proof}
\emph{Selection.}
Let $E$ be the set of all pairs $(x,z)$ that satisfy the two conditions of
\cref{lem:A-raw}. It is Borel. Let $g$ and $K$ be given by \cref{lem:selection},
and put $m(v)=\min K_v$ and $A(v)=H(g(v))$. For all sufficiently high $v$ we have
$g(v)\eqT v$, so $m(v)$ is a mark at $v$ and $A(v)\eqT H(v)$.

We replace $g(v)$ by $v$ in the tables. Choose integers
$N_0<N_1<\cdots$ such that $g(v)\restr s$ depends only on
$v\restr N_s$. At the stage $s$ use the word $d^0_{s'}(g(v),m)$ with the
largest $s'$ such that $N_{s'}\le s$, and the empty word if there is no such
$s'$. This defines a sequence of prediction tables, which we denote again by
$d^0_s(v,m)$. We also write $\Delta(v,A,n)$ for the program that computes
$N_{s'}$ from $s'=\Delta(g(v),A,n)$. With this notation, for all $v$
and~$n$,
\begin{equation}\label{eq:A-raw}
 d^0_\infty(v,m(v))=A(v),\qquad
 |d^0_s(v,m(v))|\ge n\quad\text{for }s=\Delta(v,A(v),n).
\end{equation}

\smallskip
\noindent\emph{Deadlines.}
Let $a$ be a word and $n<|a|$. We say that the computation $\Delta(v,a,n)$
\emph{fits} in $a$ if it halts within $|a|$ steps and queries only the first
$|a|$ bits of $v$ and of~$a$. The word $a$ is \emph{timely} at $(v,m)$ if
$|d^0_h(v,m)|\ge n$ for $h=\Delta(v,a,n)$, whenever $n<|a|$ and $\Delta(v,a,n)$
fits in $a$. Let $d_s(v,m)$ be the longest prefix of $d^0_s(v,m)$ all of whose
prefixes are timely at $(v,m)$.

The definition of timely words does not mention $s$, so $d_{s+1}(v,m)$ extends
$d_s(v,m)$. To decide whether a prefix $a$ of $d^0_s(v,m)$ is timely it suffices
to know $v\restr s$ and the words $d^0_h(v,m)$ with $h<s$, because
$|d^0_h(v,m)|\ge|a|>n$ holds automatically for $h\ge s$. Hence $(d_s)_s$ is a
sequence of prediction tables. By \eqref{eq:A-raw} all prefixes of $A(v)$ are
timely at $(v,m(v))$, and therefore
\begin{equation}\label{eq:A-same}
 d_s(v,m(v))=d^0_s(v,m(v))\quad\text{for all }s,\qquad
 d_\infty(v,m(v))=A(v).
\end{equation}

Fix a sufficiently high $v$ and write $A=A(v)$ and $\Delta(n)=\Delta(v,A,n)$. For
every $n$ we can compute from $\code$, $v$ and $A$ an integer $j(n)>n$ such that
$\Delta(v,A,n)$ fits in $A\restr j(n)$. We claim that
\begin{equation}\label{eq:A-deadline}
 \cU(A\restr j(n),\infty)\subseteq\cU(A\restr n,\Delta(n)).
\end{equation}
Let $m$ belong to the left side. Then $A\restr j(n)$ and all its prefixes are
timely at $(v,m)$, so the word $d^0_{\Delta(n)}(v,m)$ has length at least $n$.
Both this word and $A\restr j(n)$ are prefixes of $d^0_\infty(v,m)$. Hence
$d^0_{\Delta(n)}(v,m)$ extends $A\restr n$, and so does $d_{\Delta(n)}(v,m)$,
since all prefixes of $A\restr n$ are timely at $(v,m)$.

\smallskip
\noindent\emph{Requests.}
Let $i\in I$. By \eqref{eq:cuts}, $A\eqT H(v)$ is not computable from
$v\oplus m(v)^{<i}$. By the theorem of Sacks~\cite{Sacks} on the measure of cones,
relativized to this oracle, the set of all $y$ such that
$v\oplus m(v)^{<i}\oplus y$ computes $A$ is null. See
also~\cite{DLMSS} and the short proof in~\cite[\S1.1]{Srinivasan}. If $m^{<i}=m(v)^{<i}$ and $d_\infty(v,m)=A$, then the rows
of $m$ from $i$ onwards form such a $y$, since $v$ computes the tables.
Consequently
$\mu(\{m:d_\infty(v,m)=A\}\mid m(v)^{<i})=0$, and by continuity from above
\begin{equation}\label{eq:A-vanish}
 p_i(A\restr n,\infty;m(v))\to0\qquad(n\to\infty).
\end{equation}

A request of precision $L$ is answered as follows. Let $(u',s')$ be the preceding
answer. Search for an integer $n\ge1$, with $n\ge j(|u'|)$ if there is a
preceding answer, such that
\[
 p_i(A\restr n,\Delta(n);m(v))\le2^{-L}.
\]
This probability is computable from the given oracles, and it is at most
$p_i(A\restr n,\infty;m(v))$. By \eqref{eq:A-vanish} the search terminates. The
answer is the pair
\[
 u=A\restr j(n),\qquad s=\max\bigl(\Delta(j(n)),s'\bigr),
\]
where $s'$ is omitted for the first request. By \eqref{eq:A-raw} and
\eqref{eq:A-same} we have $m(v)\in\cU(u,s)$, and by \eqref{eq:A-deadline},
\[
 p_i(u,\infty;m(v))\le p_i(A\restr n,\Delta(n);m(v))\le2^{-L}.
\]
It remains to compare successive answers. We have $u'=A\restr|u'|$ and
$s'\ge\Delta(|u'|)$, and $u$ extends $A\restr j(|u'|)$ since
$j(n)>n\ge j(|u'|)$. Hence \eqref{eq:A-deadline} gives
\[
 \cU(u,\infty)\subseteq\cU(A\restr j(|u'|),\infty)
 \subseteq\cU(u',\Delta(|u'|))\subseteq\cU(u',s').
\]
Therefore the answers form a chain at~$\infty$.
\end{proof}

\section{Two signs on a finite sequence of rows}\label{sec:comparison}

The next four sections construct the random transformations of arrays described in \cref{prop:local}. A transformation has to satisfy many tests, which concern overlapping intervals of rows. The finite experiment of this section serves all tests with a single probability law on the rows not yet produced. A test changes this law slightly, in a direction given by a random sign. From time to time it also compares its outcome with the outcome obtained from the opposite sign.

Three parameters have to be balanced. Suppose that a test must succeed $k$ times in a row, that the two signs give some event probabilities which differ by at least $\delta$, and that with probability $\pi$ the two outcomes are compared and then have to agree. For a random source, $k$ successes have probability at most $(1-\pi\delta)^k\le e^{-\pi k\delta}$. For a fixed source at which the outcomes are predicted in advance, a comparison does harm only where a prediction can fail. If we stop at the first failure, the harm is at most $2\pi$ in total, independently of $k$. In \cref{sec:entropy} we show that the change of density is governed by $\delta\sqrt k$. We can therefore take $\pi$ small, then $k\delta$ large and $\delta\sqrt k$ small.

\subsection{The experiment}\label{sec:B-experiment}

Let $N\ge0$. The \emph{source} is a point $y=(y_1,\ldots,y_N)$ of $[0,1]^N$ with irrational coordinates, which we call rows. The \emph{output} $z=(z_1,\ldots,z_N)$ is another such point. It is produced one row at a time, and \emph{time} $n$ is the moment when $z_1,\ldots,z_n$ have been produced. Write $\mu$ for Lebesgue measure on $[0,1]^N$ and on the cubes formed by the remaining rows. All tests, decisions, outcomes, indicators and densities in this section are given by
\emph{rational step functions} of rows. They take finitely many values and are constant on the open boxes of a partition given by finitely many rational cuts in each coordinate. The values at the cuts are irrelevant, since we evaluate these functions at irrational points only.

There are finitely many \emph{tasks} $a$, listed in a fixed order. Task $a$ makes at most $k_a\ge1$ attempts. It has a \emph{strength} $\delta_a$ and a \emph{comparison probability} $\pi_a$, which are dyadic rationals in $(0,1]$. We assume that
\begin{equation}\label{eq:B-eta}
 \eta=\sum_a\delta_a\sqrt{k_a}\le\frac1{128}.
\end{equation}
An \emph{attempt} at time $n<N$ consists of three functions of the remaining rows, a finite-valued \emph{outcome} $O$, a \emph{detection time} $T\in\{n+1,\ldots,N\}$ and an indicator $X\in\{0,1\}$. For every $m$ the event $T=m$, and the value of $O$ on this event, are determined by the rows through $m$. The indicator $X$ is a function of $O$. We call $(O,T)$ the \emph{timed outcome} of the attempt.

A \emph{run} of the experiment maintains a probability measure $Q$ on the rows not yet produced. Initially $Q=\mu$. At each time $n=0,\ldots,N$ the run goes through the tasks in their order and does the following for each task $a$.
\begin{enumerate}[label=(\arabic*)]
\item If the latest attempt of $a$ has $T=n$, toss a coin which shows $1$ with probability $\pi_a$. If it shows $1$, a \emph{comparison} is requested. This is a second run with the same source, called the \emph{replay}, in which the sign of this attempt is reversed. It is described in \cref{sec:B-driver}. The replay is followed only until it detects this attempt. We write $(O',T')$ for its timed outcome, which is the value of the functions $(O,T)$ at the output of the replay.
\item Call an attempt \emph{finished} at time $n$ if $T\le n$ and, in the case of a requested comparison, also $T'\le n$. If $n<N$, all previous attempts of $a$ are finished and their number is less than $k_a$, the task may start a new attempt $(O,T,X)$. In this case draw a fair sign $\sigma\in\{-1,1\}$ and replace $Q$ by
\begin{equation}\label{eq:factor}
 Q^\sigma=\bigl(1+\sigma\delta_a(X-QX)\bigr)Q,\qquad QX=\int X\,dQ .
\end{equation}
\end{enumerate}
When all tasks have been treated and $n<N$, the run produces row $n+1$. The value $z_{n+1}$ is the image of $y_{n+1}$ under the increasing homeomorphism of $[0,1]$ which carries Lebesgue measure to the distribution of the first remaining row under $Q$. Then $Q$ is replaced by its conditional law given $z_{n+1}$.

The experiment develops a construction of Srinivasan~\cite[\S4.4]{Srinivasan}. The signed density in \eqref{eq:factor} and the production of the rows by inverse distribution functions correspond to equations~(4.4) and~(4.5) there. The outcomes of two independent choices of the signs for one source are also compared there, and \eqref{eq:B-fair} and \cref{cor:B-two}(ii) correspond to equation~(4.6) and to the estimate that leads to equation~(4.7). Here a run is compared with its replays, and the attempts of different tasks may overlap.

The decision to start an attempt and the functions $O,T,X$ are given by finite tables in terms of the \emph{history}. The history consists of the rows produced, the attempts, signs and coins so far, and the timed outcomes of the replays which have $T'\le n$. In particular an attempt is chosen before its sign is drawn. The tables may also depend on parameters which stay fixed during the experiment.

\subsection{The driver and the replay}\label{sec:B-driver}

We read the random choices from a \emph{driver}. It has \emph{slots} for them. For every time $0\le n\le N$ and every task $a$ there is a \emph{detection slot} $(n,a,0)$, reserved for the coin of $a$ at time $n$, and a \emph{sign slot} $(n,a,1)$, reserved for the sign of an attempt of $a$ started at time $n$. A run uses the slots in the lexicographic order.

A driver $U$ assigns a value $U(e)$ to every slot $e$, which is a coin or a sign, and another driver $U_f$ to every detection slot $f$. Formally, $U$ is a function on the finite sequences $(f_1,\ldots,f_r,e)$ with $r\ge0$, where $f_1,\ldots,f_r$ are detection slots and $e$ is a slot, and $U_f(f_1,\ldots,f_r,e)=U(f,f_1,\ldots,f_r,e)$. Let $\Lambda$ be the product law on drivers under which all signs are fair and all coins of a task $a$ show $1$ with probability $\pi_a$. Under $\Lambda$ the values $U(e)$ and the drivers $U_f$ are independent, and each $U_f$ has the law $\Lambda$ again.

Write $U_{<e}$ for the part of $U$ at the slots before $e$, that is, for the values $U(e')$ with $e'<e$ and the drivers $U_f$ with $f<e$. Define $U_{>e}$ in the same way. If an attempt starts at the sign slot $e$ and is detected at the detection slot $f$, then its replay is the run with the driver
\begin{equation}\label{eq:B-splice}
 U^{e,f}=\bigl(U_{<e},\,-U(e),\,(U_f)_{>e}\bigr).
\end{equation}
See \cref{fig:splice}. The replay is defined by \eqref{eq:B-splice} even if no comparison is requested.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=0.87cm,y=.74cm,>=Stealth,
  every node/.style={font=\small}]
\node[anchor=east] at (-.18,2.2) {Run};
\node[anchor=east] at (-.18,0) {Replay};
\foreach \yy in {0,2.2}{
 \fill[ink!10] (0,\yy-.33) rectangle (3.3,\yy+.33);
 \draw[ink] (0,\yy-.33) rectangle (3.3,\yy+.33);
 \node at (1.65,\yy) {$U_{<e}$};
 \draw[ink] (3.3,\yy-.33) rectangle (4.35,\yy+.33);
}
\draw[black!55] (4.35,1.87) rectangle (10.1,2.53);
\draw[black!55] (7.7,1.87) rectangle (8.55,2.53);
\fill[pine!10] (4.35,-.33) rectangle (10.1,.33);
\draw[pine] (4.35,-.33) rectangle (10.1,.33);
\node at (3.825,2.2) {$\sigma$};
\node at (3.825,0) {$-\sigma$};
\node at (3.825,3.08) {start $e$};
\node at (8.125,3.08) {detection $f$};
\node at (8.125,2.2) {$U_f$};
\node[pine] at (7.225,0) {$(U_f)_{>e}$};
\draw[pine,->,thick] (8.125,1.84) -- (8.125,1.1)
   -- (4.78,1.1) -- (4.78,.4);
\end{tikzpicture}
\caption{The driver of a replay. The slots between the start and the detection also come from $U_f$.}
\label{fig:splice}
\end{figure}

This defines the first $n$ rows of the runs with all drivers simultaneously, by induction on $n$. Indeed the first $n$ rows depend only on what a run does at times $m<n$, and whether $T'\le m$ is decided by the first $m$ rows of the replay. The same induction shows that producing the first $n$ rows uses the values of $U$ only at sequences of length at most $n$. An entire run therefore uses only sequences of length at most $N+1$, and we may replace the driver by a finite string of fair bits.

A replay can request comparisons of its own, for older attempts as well. The following observation shows that it nevertheless repeats the past of the original run exactly.

\begin{lemma}\label{lem:B-causal}
Let $e$ be a slot at time $n$. What a run does before it reads the value $U(e)$, including the choice of an attempt started at $e$, is determined by $y_1,\ldots,y_n$ and $U_{<e}$. In particular, the replay of an attempt started at $e$ coincides with the original run before $e$, and it starts the same attempt at $e$ with the opposite sign.
\end{lemma}

\begin{proof}
We use induction on $e$, for all drivers simultaneously. Before it reads $U(e)$, a run uses the rows $y_1,\ldots,y_n$, the values of $U$ at slots before $e$, and rows of certain replays with drivers $U^{e',f}$, where $e'<f<e$. At time $m\le n$ it uses the first $m$ rows of such a replay, and only after the detection slot of the corresponding task. If $m=0$, there are no such rows. Let $m\ge1$. The first $m$ rows of the replay have been produced at the end of time $m-1$, and the last slot of time $m-1$ precedes $e$. By the induction hypothesis at this slot, the rows are determined by $y_1,\ldots,y_m$ and the values of $U^{e',f}$ at the slots of times before $m$. These slots precede $e$, and the values are taken from $U_{<e'}$, $U(e')$ and $U_f$, which all belong to $U_{<e}$. For the last assertion apply the first one to $U$ and $U^{e,f}$, which agree before $e$.
\end{proof}

The next proposition is the main property of the experiment. We regard the source and the past as given. The coin has to be tossed at the detection and not at the start, since the proof uses that the attached driver $U_f$ is untouched when the outcome of the run is decided.

\begin{proposition}\label{prop:pair}
Let $e$ be a sign slot of a task $a$ at time $n$. Fix $y$ and $U_{<e}$ such that an attempt $(O,T,X)$ starts at $e$, and let $Q$ be the law just before this start. For $\sigma=\pm1$ let $P_\sigma$ be the law of the timed outcome of this attempt in the run with the driver $(U_{<e},\sigma,V_{>e})$, where $V$ has the law $\Lambda$.
\begin{enumerate}[label=(\roman*)]
\item Given $U(e)=\sigma$, the timed outcome $(O,T)$ of the run, the timed outcome $(O',T')$ of the replay and the coin tossed at the detection are independent. Their laws are $P_\sigma$, $P_{-\sigma}$ and the coin law with probability $\pi_a$ of showing $1$.
\item If $y_{n+1},\ldots,y_N$ are independent and uniform, then the average of $P_\sigma$ over these rows is the law of $(O,T)$ under $Q^\sigma$.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) For a driver $V$ let $\Gamma_\pm(V)$ be the timed outcome of the attempt in the run with the driver $(U_{<e},\pm1,V_{>e})$. Put $f_m=(m,a,0)$ for $n<m\le N$, and let $\mathcal A$ and $\mathcal B$ be sets of timed outcomes. The event that $T=m$ and $(O,T)\in\mathcal A$ is determined before the slot $f_m$, by \cref{lem:B-causal}. It is therefore independent of the coin $U(f_m)$ and of the driver $U_{f_m}$. On this event $(O',T')=\Gamma_{-\sigma}(U_{f_m})$, where the function $\Gamma_{-\sigma}$ does not depend on $m$. Hence the probability that $(O,T)\in\mathcal A$, $(O',T')\in\mathcal B$ and the coin shows $1$ equals
\[
 \sum_{m}\Pr\bigl(T=m,\ (O,T)\in\mathcal A\bigr)\,\pi_a\,P_{-\sigma}(\mathcal B)
 =P_\sigma(\mathcal A)\,\pi_a\,P_{-\sigma}(\mathcal B),
\]
and the same holds for the other value of the coin, with $1-\pi_a$ in place of $\pi_a$.

(ii) Let $y$ be uniform and independent of $U$. We claim that for every slot $e$ at a time $n$ and every bounded step function $\psi$ of the output
\begin{equation}\label{eq:B-fair}
 \E\bigl(\psi(z)\mid y_1,\ldots,y_n,U_{<e}\bigr)=\int\psi(z_1,\ldots,z_n,\,\cdot\,)\,dQ ,
\end{equation}
where $Q$ is the law just before $e$. This is clear at time $N$, when all rows have been produced. We go backwards through the slots. A coin does not change $Q$. A start replaces $Q$ by $Q^\sigma$, and the average of $Q^\sigma$ over the fair sign $\sigma$ is $Q$. When row $n+1$ is produced, $y_{n+1}$ is uniform and independent of the past. Hence $z_{n+1}$ is distributed as the first remaining row under $Q$, and averaging the conditional laws given $z_{n+1}$ gives $Q$. This proves \eqref{eq:B-fair}. If $e$ is a sign slot at which an attempt starts, the same argument shows that the conditional expectation given also $U(e)=\sigma$ is the integral with respect to $Q^\sigma$. Taking for $\psi$ the indicator of an event about $(O,T)$ we obtain (ii).
\end{proof}

We use the proposition through two consequences, one for a fixed source and one for a random source.

\begin{corollary}\label{cor:B-two}
In the situation of \cref{prop:pair} the following hold conditionally on $U_{<e}$.
\begin{enumerate}[label=(\roman*)]
\item Fix $y$, and let $\mathcal Z$ be a set of timed outcomes, which may depend on $y$ and $U_{<e}$. The probability that a comparison is requested and at least one of $(O,T)$ and $(O',T')$ is outside $\mathcal Z$ is at most $2\pi_a\Pr((O,T)\notin\mathcal Z)$.
\item Fix $y_1,\ldots,y_n$, and let $y_{n+1},\ldots,y_N$ be independent and uniform. The probability that a comparison is requested and $O\ne O'$ is at least $2\pi_a\delta_a\,QX(1-QX)$.
\end{enumerate}
\end{corollary}

\begin{proof}
(i) Let $q_\sigma=1-P_\sigma(\mathcal Z)$. By \cref{prop:pair}(i) the probability in question is
$\pi_a(q_++q_--q_+q_-)\le\pi_a(q_++q_-)$, and the probability that $(O,T)\notin\mathcal Z$ is $(q_++q_-)/2$.

(ii) The probability that the coin shows $1$ is $\pi_a$ whatever the source, the sign and the two timed outcomes are. It remains to bound the probability of $O\ne O'$ from below. Condition also on the sign $U(e)$. By \cref{prop:pair}(ii) and \eqref{eq:factor}, the event $X=1$ has probability $QX+\delta_aQX(1-QX)$ in one of the run and the replay and probability $QX-\delta_aQX(1-QX)$ in the other. Since $X$ is a function of the outcome, the outcomes differ with probability at least $2\delta_aQX(1-QX)$.
\end{proof}

\section{The cost of a fixed driver}\label{sec:entropy}

In this section the driver is fixed and the source is random. We show that the output has a density whose logarithm is of order $\eta$, with exponential tails which do not depend on the numbers of rows, tasks and attempts. In~\cite[\S4.4]{Srinivasan} the corresponding change of measure is controlled by the sum of the squares of the biases of successive blocks. For overlapping attempts we use a martingale estimate instead. We begin with the bounds valid at a single time.

\begin{lemma}\label{lem:B-fixed}
Fix a driver.
\begin{enumerate}[label=(\roman*)]
\item At every moment of a run the density of $Q$ with respect to $\mu$ takes values in $[e^{-4\eta},e^{4\eta}]$.
\item Row $z_{n+1}$ is the image of $y_{n+1}$ under an increasing piecewise rational affine homeomorphism of $[0,1]$ with slopes in $[e^{-4\eta},e^{4\eta}]$. This homeomorphism is selected by finitely many rational interval tests on the individual rows $y_1,\ldots,y_n$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) A start multiplies the density of $Q$ by the factor in \eqref{eq:factor}. Conditioning on a new row restricts the density and normalizes it. The density is thus proportional to the product of the factors of all attempts so far. The factor of a finished attempt is constant on the possible completions of the output, so only the latest attempt of each task matters. The ratio of two values of the density is therefore at most
\[
 \prod_a\frac{1+\delta_a}{1-\delta_a}\le\exp\Bigl(4\sum_a\delta_a\Bigr)\le e^{4\eta}.
\]
Since the density has mean one, (i) follows.

(ii) The slope is the reciprocal of the density of the first remaining row under $Q$, which is a step function with rational values and rational cuts. The assertion about tests follows by induction on $n$, for all drivers simultaneously. The decisions made before row $n+1$ is produced are rational interval tests on the first $n$ rows of the run and of its replays. By the induction hypothesis each of these rows is a piecewise rational affine function of the corresponding row of $y$, once the preceding tests have been decided.
\end{proof}

In particular $y_1,\ldots,y_n$ can be recovered from $z_1,\ldots,z_n$. For a fixed driver the whole history at time $n$, including $Q$, is thus a function of $z_1,\ldots,z_n$. The slope bounds of \cref{lem:B-fixed} for the single rows multiply to a bound depending on $N$. The variation of one factor over the time of its attempt, however, is the variation of a bounded martingale, and its expected square is bounded independently of the number of rows. This leads to a bound for the expected change of $\log R$ after any given time. The following version of the inequality of John and Nirenberg~\cite{JohnNirenberg} for adapted sequences turns it into an exponential bound. For adapted processes in continuous time see Geiss~\cite[Theorem~1]{Geiss}.

\begin{lemma}\label{lem:B-oscillation}
Let $(\cF_n)_{n\le N}$ be a filtration on a probability space, $Y_0=0$, let $Y_n$ be $\cF_n$-measurable and $\kappa>0$. Suppose that
\[
 |Y_{n+1}-Y_n|\le\kappa\quad(n<N),\qquad
 \E\bigl(|Y_N-Y_n|\mid\cF_n\bigr)\le\kappa\quad(n\le N).
\]
Then $\E\exp\bigl(|Y_N|/(32\kappa)\bigr)\le2$.
\end{lemma}

\begin{proof}
Let $\tau_0=0$, and let $\tau_{r+1}$ be the least $n>\tau_r$ with $|Y_n-Y_{\tau_r}|>8\kappa$, and $\tau_{r+1}=\infty$ if there is none or if $\tau_r=\infty$. Put $\tau=\min\{\tau_{r+1},N\}$. The hypothesis holds at stopping times, so on the event $\tau_r\le N$
\[
 \E\bigl(|Y_\tau-Y_{\tau_r}|\mid\cF_{\tau_r}\bigr)
 \le\E\bigl(|Y_N-Y_{\tau_r}|+|Y_N-Y_\tau|\mid\cF_{\tau_r}\bigr)\le2\kappa .
\]
Hence $\tau_{r+1}\le N$ has conditional probability at most $1/4$ on this event, and $\tau_r\le N$ has probability at most $4^{-r}$. If $\tau_r$ is the last finite time, then $|Y_N|\le9\kappa r+8\kappa\le9\kappa(r+1)$. Therefore
\[
 \E\exp\bigl(|Y_N|/(32\kappa)\bigr)\le\sum_{r\ge0}4^{-r}e^{9(r+1)/32}
 =\frac{e^{9/32}}{1-e^{9/32}/4}<2 .\qedhere
\]
\end{proof}

\begin{proposition}\label{prop:B-cost}
For every fixed driver the image of $\mu$ under $y\mapsto z$ has a positive density $R$ with respect to $\mu$, and
\[
 \int\exp\bigl(|\log R|/\zeta\bigr)\,d\mu\le2\qquad\text{for every }\zeta>0\text{ with }\zeta\ge128\eta .
\]
\end{proposition}

\begin{proof}
We may assume that there is a task, so that $\eta>0$. We work on the output space with the measure $\mu$. Let $\cF_n$ be generated by $z_1,\ldots,z_n$, and write $\E_n$ for the conditional expectation given $\cF_n$, which integrates over the rows after $n$. Let $Q_n$ be the law from which row $n+1$ is produced, and let $\phi_n(z)$ be the density of the first remaining row under $Q_n$, evaluated at $z_{n+1}$. These objects are functions of $z_1,\ldots,z_n$ and of $z_1,\ldots,z_{n+1}$, respectively. If the source is uniform, then $\phi_n$ is the conditional density of $z_{n+1}$ given the preceding rows. Hence $R=\prod_{n<N}\phi_n$, and we have to study
\[
 Y_n=\sum_{m<n}\log\phi_m ,\qquad Y_N=\log R .
\]

\smallskip
\noindent\emph{The variation of the factors.} Let $\gamma_{a,n}=\sigma(X-q)$ for the latest attempt of $a$ which has started at a time at most $n$, where $\sigma$ is its sign and $q$ the value of $QX$ at its start. Put $\gamma_{a,n}=0$ if there is no such attempt. Regard $\gamma_{a,n}$ as a function of the output. For a finite set $B$ of tasks put $\gamma_{B,n}=\prod_{a\in B}\gamma_{a,n}$ and $\delta_B=\prod_{a\in B}\delta_a$. Then $|\gamma_{B,n}|\le1$. The martingale differences
$\Delta_{B,n}=\E_{n+1}\gamma_{B,n}-\E_n\gamma_{B,n}$ satisfy
\[
 \E_n\Delta_{B,n}^2=\E_n(\E_{n+1}\gamma_{B,n})^2-(\E_n\gamma_{B,n})^2 .
\]
If no task in $B$ starts an attempt at time $n+1$, then $\E_{n+1}\gamma_{B,n}=\E_{n+1}\gamma_{B,n+1}$. In the other case both quantities are at most one in absolute value. There are at most $\sum_{a\in B}k_a$ times of the second kind. The sum over the times from $n$ on telescopes, and for $B\ne\varnothing$ we get
\begin{equation}\label{eq:B-variation}
 \E_n\sum_{m=n}^{N-1}\Delta_{B,m}^2\le1+\sum_{a\in B}k_a\le2\sum_{a\in B}k_a .
\end{equation}

\smallskip
\noindent\emph{The variation of the density.} By the proof of \cref{lem:B-fixed}(i) the density of $Q_n$ is proportional to
\[
 w_n=\prod_a(1+\delta_a\gamma_{a,n})=\sum_B\delta_B\gamma_{B,n} .
\]
Hence $\phi_n=\E_{n+1}w_n/\E_nw_n$. Here $\E_nw_n\ge1-\eta\ge1/2$, and therefore
$|\phi_n-1|\le2\sum_{B\ne\varnothing}\delta_B|\Delta_{B,n}|$. By Minkowski's inequality and \eqref{eq:B-variation},
\begin{align*}
 \Bigl(\E_n\sum_{m=n}^{N-1}(\phi_m-1)^2\Bigr)^{1/2}
 &\le2\sqrt2\sum_{B\ne\varnothing}\delta_B\sum_{a\in B}\sqrt{k_a}\\
 &=2\sqrt2\sum_a\delta_a\sqrt{k_a}\prod_{a'\ne a}(1+\delta_{a'})
 \le2\sqrt2\,e^\eta\eta\le3\eta .
\end{align*}

\smallskip
\noindent\emph{Conclusion.} We have $\E_n(\phi_n-1)=0$, so that the sums of the terms $\phi_m-1$ have orthogonal increments. By \cref{lem:B-fixed}(i) also $|\log\phi_n|\le4\eta$, and $|\log\phi_n-(\phi_n-1)|\le(\phi_n-1)^2$. It follows that
\[
 \E_n|Y_N-Y_n|\le3\eta+9\eta^2\le4\eta .
\]
\Cref{lem:B-oscillation} with $\kappa=4\eta$ gives the assertion.
\end{proof}

\section{Changing a suffix at a finite cutoff}\label{sec:local}

We return to arrays, to the prediction tables of \cref{def:tables} and to the chains of \cref{def:chain}. A small probability $p_i(u,t;y)$ says little about the corresponding probability when more rows are fixed. It can become one at the array $y$ itself. In this section we define a random change of the rows from $i$ onwards, after which a suitably chosen later word is unlikely to have a large conditional probability at a prescribed later cut. One change has to serve all such choices, and the words are requested before the cutoff $t$ of the transformation is known. We adapt the displacement of a single row in~\cite[\S4.3]{Srinivasan} and the use of small biases on a limit of rows in~\cite[\S4.4]{Srinivasan}. The construction here allows simultaneous tests on overlapping intervals and uses only a finite string of random bits at each application.

\subsection{The local estimate}

Rows are read in $[0,1]$ through $\val$. A \emph{cut} is an element of $I\cup\{\top\}$, and the rows before a cut $j$ are the $h\in I$ with $h\prec j$. Let $i\in I$, $b\ge i+4$ and $t\ge b$. A row $h$ is \emph{active} if $i\preceq h$ and $h<t$. An active row with $h<b$ is \emph{protected}, and its \emph{protected cell} is the dyadic interval of length $2^{-b}$ containing it. The other active rows are called \emph{free}. Since $i<b\le t$, the row $i$ is protected, and every row $h\succeq i$ with $h<b$ is active.

\begin{definition}\label{def:request}
A \emph{request procedure} is an algorithm with oracle $\code$ that makes finitely many successive requests, and at least one. A request is an integer $L'\ge1$, its \emph{precision}. The response is a nonempty finite list of pairs $(u,s)$, on which later requests may depend. The procedure halts for every sequence of responses and records a number $S$ that bounds all stages and word lengths received. The concatenation of the responses is the \emph{transcript}, and its last pair is the \emph{result}.

For an array $y$ and a cutoff $t$, a transcript is \emph{admissible at $(i,y,t)$} if $S\le t$, the transcript is a chain at $t$, and the last pair $(u,s)$ of the response to each request, of precision $L'$ say, satisfies $p_i(u,t;y)\le2^{-L'}$.
\end{definition}

\begin{proposition}\label{prop:local}
Let $i\in I$, $b\ge i+4$, $t\ge b$ and put $\zeta=\zeta_{i,b}=2^{-b-i-20}$. For each $v$ there is a random transformation $y\mapsto y_{\rm out}$ of $[0,1]^I$, driven by a finite string of fair bits. A bound for the length of the driver and all tables defining the transformation are computable from $\code,i,b,t$ and $v\restr t$. The transformation changes only active rows and preserves the protected cells. For each fixed driver and irrational preceding rows, the map on each row is an increasing piecewise rational affine homeomorphism of $[0,1]$ with slopes at least $e^{-\zeta}$, chosen by finitely many rational interval tests on individual preceding rows. Moreover:
\begin{enumerate}[label=(\alph*)]
\item For a fixed driver, fix irrational rows before $i$ and the protected cells. The image of the fair measure under these prescriptions has a density $R$ relative to it, and
\begin{equation}\label{eq:moment}
 \int\exp\bigl(|\log R|/\zeta\bigr)\,d\mu\le 3 .
\end{equation}
\item Under the same prescriptions, all incoming arrays outside a set of measure at most $\zeta^2$ are \emph{ordinary}. The exceptional set agrees on irrational arrays with a set that is effectively open in $\code\oplus v\restr t$, uniformly in $i,b,t$. For each ordinary $y$ there is an event $E$ of the driver with $\Pr(E)\le\zeta$. It depends on $i,b,t$, $v\restr t$ and $y$, and it is the same for all $j,L,\varepsilon$ and all transcripts in (c).
\item Let $i\prec j\preceq\top$, let $L\ge1$ and let $\varepsilon>0$ be rational. There is a request procedure, computable uniformly in $i,b,j,L,\varepsilon$ and independent of $v,y,t$, such that for every $t\ge b$, every ordinary $y$ and every transcript admissible at $(i,y,t)$, with result $(u_*,s_*)$,
\begin{equation}\label{eq:outgoing}
 \Pr\bigl(E^c\text{ and }p_j(u_*,t;y_{\rm out})>2^{-L}\bigr)\le\varepsilon .
\end{equation}
\end{enumerate}
\end{proposition}

The probabilities $p_j$ always average over unrestricted fair rows. The conditioning on protected cells in (a) and (b) concerns only the analysis of the transformation. For $j=\top$ the inequality $p_j(u_*,t;y_{\rm out})>2^{-L}$ says that $d_t(v,y_{\rm out})$ extends $u_*$.

The usual order on $\omega$ with $j=\top$ shows what is needed for (c). If $p_h(u,t;y_{\rm out})$ is small, a random displacement of row $h$ makes $p_{h+1}(u,t;y_{\rm out})$ small as well, up to a factor depending on $h$ and with a small error probability. By repetition we can pass any number of rows known in advance. A prediction $u$, however, may read as many rows as its stage $s$ allows, and $s$ becomes known only after the precision has been chosen. The sign experiment treats infinitely many rows together. We prepare a pair $(u,s)$ such that $u$ is improbable given the rows before a certain row. If all predictions are correct, this pair forces the outcome of an attempt started at that row, and it forces detection by the time when the rows before $s$ have been produced. The next attempt then starts at some row up to $s$. Since we do not know which one, we prepare a pair for each of these rows, and so on for all $k_a$ attempts. All preparations concern finite numbers of rows which are bounded before $t$ is known. The transformation may nevertheless move many more rows.

We define the transformation and prove (a) and (b) in this section. The proof of (c) occupies \cref{sec:requests}.

\subsection{Channels at a limit cut}

A cut $c\succ i$ is either the immediate successor of a row or a \emph{limit} cut. The real $\code$ decides which cuts are limits and gives the predecessors of the others. For every limit cut $c$ it also contains a strictly increasing sequence of cuts $c'\prec c$ such that every row before $c$ is before one of them. Given $i$ and $b$, omit the finitely many terms $c'$ for which some protected row before $c$ is not before $c'$. Write $c_0\prec c_1\prec\cdots$ for the remaining cuts and
\[
 I_c=\{h\in I:c_0\preceq h\prec c\}.
\]
Then $i\prec c_0$, and all active rows of $I_c$ are free. We call the position between the rows before $c_D$ and the others \emph{boundary} $D$. For a stage $s$ let $\rho_c(s)$ be the least $D$ such that every row $h\in I_c$ with $h<s$ is before $c_D$. This number is computable from $\code,i,b,c,s$ and does not depend on $t$.

At a limit cut we shall have to exclude that $p_c(u,s;m)$ is larger than $2^{-L}$ for a word $u$ of a chain. For given $s$ and $m$ the words $u$ with this property form a tree with fewer than $2^L$ incomparable elements. The next lemma follows the branches of this tree, as $s$ grows, by finitely many increasing words.

\begin{lemma}\label{lem:B-channels}
Let $c$ be a cut, $L\ge1$ and $W=2^L$. There are $W$ sequences of prediction tables $d^1,\ldots,d^W$, computable uniformly from $\code,c,L$ and $v$ and depending only on the rows before $c$, with the following properties for every array $m$.
\begin{enumerate}[label=(\roman*)]
\item Some $d^l_s(v,m)$ extends the word $u$ if and only if $p_c(u,s;m)>2^{-L}$.
\item Let $u_0\preceq u_1\preceq\cdots$ and $s_0\le s_1\le\cdots$ satisfy $p_c(u_n,s_n;m)>2^{-L}$ for all $n$. Then the least $l$ such that $d^l_{s_n}(v,m)$ extends $u_n$ is nondecreasing in $n$.
\end{enumerate}
\end{lemma}

We call $d^1,\ldots,d^W$ the \emph{channels} for $c$ and $L$.

\begin{proof}
Fix $v$ and $m$ and let $\mathcal T_s$ be the set of words $u$ with $p_c(u,s;m)>2^{-L}$. It is finite, closed under prefixes, contains the empty word and increases with $s$. For pairwise incomparable words $u$ the events $\cU(u,s)$ are disjoint. So $\mathcal T_s$ has fewer than $W$ maximal elements.

At each stage the maximal elements of $\mathcal T_s$ will be the entries of an initial segment of the channels, which we call the used channels. The other channels contain the empty word. At stage zero only channel $1$ is used, and it contains the empty word. At stage $s+1$ every used channel passes from its entry to the first maximal element of $\mathcal T_{s+1}$ extending it, in a fixed order of words. The new entries are distinct because the old ones were incomparable. The remaining maximal elements of $\mathcal T_{s+1}$ are put into the unused channels with the least numbers. This gives (i). The entries at stage $s$ depend only on $\mathcal T_0,\ldots,\mathcal T_s$, hence only on $v\restr s$ and the first $s$ bits of the rows $h<s$ before $c$.

For (ii) let $l$ be the least channel extending $u_n$ at stage $s_n$, and let $l'<l$. Then $u_n$ is not empty, so channel $l$ is used and so is $l'$. The entry of $l'$ at stage $s_n$ is a maximal element of $\mathcal T_{s_n}$ which does not extend $u_n\in\mathcal T_{s_n}$. It is therefore incomparable with $u_n$. Its extensions are incomparable with the extensions of $u_n$, and channel $l'$ does not extend $u_{n+1}$ at stage $s_{n+1}$.
\end{proof}

\subsection{The transformation}

Fix $i,b,t$ and $v$, and put $\zeta=\zeta_{i,b}$. The transformation has two steps. The first step moves every active row independently by a small amount. The second step applies the sign experiment to the free rows.

\smallskip
\noindent\emph{Displacement.} For an active row $h$ let $P_h$ be the protected cell of $y_h$ if $h$ is protected, and $[0,1]$ otherwise. Put
\begin{equation}\label{eq:B-displacement}
 \tilde y_h=y_h+\xi_h\,2^{-h-5}\zeta\,\dist(y_h,\partial P_h),
\end{equation}
where the $\xi_h$ are independent and uniform on the $2^t$ points $-1+2^{1-t}q$, $0\le q<2^t$. For fixed $\xi_h$ this is an increasing piecewise rational affine homeomorphism of $[0,1]$ which preserves the dyadic intervals of length $2^{-b}$ if $h$ is protected. The logarithms of its slopes are at most $2^{-h-4}\zeta$ in absolute value. The sum of these bounds over all $h$ is at most $\zeta/8$.

\smallskip
\noindent\emph{Tasks.} The tasks for $(i,b)$ are the quadruples $(c,L,l,\varepsilon)$, where $c\succ i$ is a limit cut, $L\ge1$, $1\le l\le2^L$ is the number of a channel for $c$ and $L$, and $\varepsilon$ is one of the numbers $2^{-q}$, $q\ge1$. Assign distinct natural numbers $a$ to the tasks such that $\code$ computes the assignment and its range, and choose dyadic $\pi_a,\delta_a$ and an integer $k_a$ with
\begin{equation}\label{eq:B-strength}
 \pi_a\le\varepsilon/16,\qquad
 \delta_a\sqrt{k_a}\le2^{-a-8}\zeta,\qquad
 e^{-\pi_a\delta_ak_a/4}\le2^{-a-3}\zeta^3 .
\end{equation}
To do so fix $\pi_a$ first. Then choose an integer value of the product $\delta_ak_a$ for which the last inequality holds, and finally let $\delta_a$ be a sufficiently small power of two. None of these choices depends on $v$ or $t$.

\smallskip
\noindent\emph{The sign experiment.} Let $h_1\prec\cdots\prec h_N$ be the free rows. We apply the experiment of \cref{sec:comparison} to the source $(\tilde y_{h_1},\ldots,\tilde y_{h_N})$ and the tasks with $a\le t$. By \eqref{eq:B-strength} we have $\eta\le\zeta/128$, so that \eqref{eq:B-eta} holds. The array $y_{\rm out}$ has the output of the experiment in the free rows, the values $\tilde y_h$ in the protected rows and the original values in all other rows. While the experiment is running, we write $m$ for the array $y_{\rm out}$ under construction.

It remains to describe the attempts. Consider a task $a=(c,L,l,\varepsilon)$ with its channel $d^l$, and write $\rho=\rho_c$. The task starts attempts at certain boundaries $D<\rho(t)$. This inequality means that there is an active row of $I_c$ which is not before $c_D$. A start at boundary $D$ takes place at the time when all free rows before $c_D$ have been produced. At this moment call a word $w$ \emph{rare} if
\begin{equation}\label{eq:ordinary}
 \mu\bigl\{m':d^l_t(v,m')\succeq w\mid m^{<c_D}\bigr\}\le\tfrac14 .
\end{equation}
Extensions of rare words are rare. The \emph{outcome} $O$ is the shortest rare prefix of $d^l_t(v,m)$, and $O=*$ if no prefix is rare. If $O\ne*$, the attempt is detected at boundary $\rho(s)$, where $s$ is the least stage at which $d^l_s(v,m)$ extends $O$. If $O=*$, it is detected at boundary $\rho(t)$.

Let $D'$ be the boundary of detection. We have $D<D'\le\rho(t)$. Indeed, if $d^l_s(v,m)$ extends $O$ and $\rho(s)\le D$, then the rows before $c_D$ determine $d^l_s(v,m)$, and the probability in \eqref{eq:ordinary} for $w=O$ is one. The rows before $c_{D'}$ determine that detection takes place at $D'$, and they determine the outcome, because they determine $d^l_s(v,m)$ for all $s\le t$ with $\rho(s)\le D'$. Finally, by the definition of $\rho$ there is a free row between $c_{D'-1}$ and $c_{D'}$. If $T$ denotes the number of free rows before $c_{D'}$, then $T$ is larger than the time of the start, and boundaries of detection are determined by the corresponding times. So $(O,T)$ is a timed outcome in the sense of \cref{sec:B-experiment}.

The indicator $X$ should have a $Q$-probability which is neither small nor close to one, where $Q$ is the law on the remaining free rows just before the start. No protected row is in $I_c$. The probability in \eqref{eq:ordinary} is therefore computed with Lebesgue measure on the remaining free rows. By \cref{lem:B-fixed}(i) the density of $Q$ is at most $2$, and every outcome $w\ne*$ has $Q$-probability at most $1/2$. If $Q(O\ne*)\ge1/4$, collect outcomes $w\ne*$ in a fixed order until their total probability is at least $1/4$. This total is at most $3/4$. Let $X$ be the indicator of the outcomes collected. If $Q(O\ne*)<1/4$, let $X=0$.

An attempt is \emph{successful} if $O\ne*$ and, in the case of a requested comparison, $O'=O$. The task is due to start its first attempt at boundary $0$. After each of its first $k_a-1$ successful attempts it is due to start another one. This happens at the boundary of detection or, if a comparison was requested, at the later one of the boundaries of detection in the run and in the replay. An attempt which is due at a boundary $D$ is started if $D<\rho(t)$. After an unsuccessful attempt the task stops. This completes the description of the experiment. Let $E$ be the event that some task $a\le t$ makes $k_a$ successful attempts.

\smallskip
We verify the properties of $y\mapsto y_{\rm out}$ which are asserted before (a). All data are finite and computable from $\code,i,b,t$ and $v\restr t$, since the tables involved have stages at most $t$. The displacements of the rows and the experiment use finite numbers of fair bits, which can be bounded in advance. The choice of the map on a free row $h$ uses only rows preceding $h$. Indeed, consider a task which is due at boundary $D$ just before the row $h$ is produced. If the attempt is started, then $I_c$ has an active row which is not before $c_D$. The first such row is $h$, since all free rows before $c_D$ have been produced and $h$ is the next one. Hence $c_D\preceq h\prec c$. The only protected rows on which $d^l$ depends are those before $c_0\preceq h$. The probabilities used at the start depend on rows before $c_D$, and all other decisions depend on rows already produced. Thus the map on each row has the form asserted, by \eqref{eq:B-displacement} and \cref{lem:B-fixed}(ii). Its slopes are at least $e^{-4\eta-\zeta/8}\ge e^{-\zeta}$.

\subsection{Fixed drivers and fixed arrays}

\begin{proof}[Proof of \cref{prop:local}(a) and (b)]
(a) Fix the driver, irrational rows before $i$ and the protected cells, and let $\mu$ denote the fair measure under these prescriptions. For fixed values of the protected rows, \cref{prop:B-cost} applies to the map on the free rows. The displacement \eqref{eq:B-displacement} carries $\mu$ to a measure whose density $R_1$ satisfies $|\log R_1|\le\zeta/8$. By the change of variables formula, $R$ is the product of the density in \cref{prop:B-cost} at the output and of $R_1$ at the displaced array. Hence the integral in \eqref{eq:moment} is at most $2e^{1/8}<3$.

(b) First suppose that the source of the sign experiment is random, with independent uniform rows. The protected rows have arbitrary fixed values. Consider the start of an attempt of $a$, and condition on the past. If $X$ is the indicator of a set of outcomes with $QX\in[1/4,3/4]$, then by \cref{cor:B-two}(ii) the attempt is unsuccessful with probability at least
\[
 2\pi_a\delta_a\,QX(1-QX)\ge\tfrac38\pi_a\delta_a .
\]
In the other case $X=0$, so that $Q^\sigma=Q$, and $O=*$ has probability at least $3/4$ by \cref{prop:pair}(ii). In both cases success has probability at most $1-\pi_a\delta_a/4$. The successes of the earlier attempts of $a$ belong to the past. Hence $a$ makes $k_a$ successful attempts with probability at most
\[
 (1-\pi_a\delta_a/4)^{k_a}\le e^{-\pi_a\delta_ak_a/4}\le2^{-a-3}\zeta^3 .
\]
If the incoming array $y$ is random under the prescriptions in (b), the source of the experiment has density at most $e^{\zeta/8}$ for fixed displacement variables $\xi_h$ and protected rows. The probability of $E$, over $y$ and the driver, is therefore at most
\[
 e^{\zeta/8}\sum_{a\ge0}2^{-a-3}\zeta^3\le\zeta^3/2 .
\]

An array $y$ is \emph{exceptional} if it has a rational row, if the probability of $E$ over the driver exceeds $\zeta$, or if some active row $h$ satisfies
\begin{equation}\label{eq:B-boundary}
 \dist(y_h,\partial P_h)<2^{-b-h-3}\zeta^2 .
\end{equation}
All other arrays are ordinary. The first condition defines a null set. By Markov's inequality the second one holds on a set of measure at most $\zeta^2/2$. The condition \eqref{eq:B-boundary} has probability at most $2^b\cdot2\cdot2^{-b-h-3}\zeta^2=2^{-h-2}\zeta^2$ for a given $h$, and these numbers add up to at most $\zeta^2/2$. For each value of the driver the event $E$ is decided by finitely many rational interval tests on individual rows of $y$. The exceptional set therefore agrees on irrational arrays with a finite union of open boxes with rational vertices, which can be computed from $\code,i,b,t$ and $v\restr t$.
\end{proof}

\section{Choosing the tests before the cutoff}\label{sec:requests}

We prove part (c) of \cref{prop:local} by induction on the cut $j$. Fix $i$ and $b$. At the successor of a row the preliminary displacement suffices, and at a limit cut we use the tasks. All request procedures below use only $\code$ and the responses. Their results are always evaluated at an ordinary incoming array $y$, a cutoff $t$ and an admissible transcript which are fixed in advance. Only the driver is random. If a procedure runs another one as a subprocedure, it records a number at least as large as the number recorded there. Since sublists of chains are chains, the part of an admissible transcript which was received by a subprocedure is again admissible. All estimates for subprocedures therefore refer to the same random array $y_{\rm out}$, and we simply add the probabilities of failure.

\subsection{Passing one row}
The displacement of a single row of an ordinary array spreads its value over many dyadic intervals.

\begin{lemma}\label{lem:onerow}
For every row $h\succeq i$ there is a constant $C_h$, depending only on $i,b,h$ and computable from them, with the following property. Let $y$ be ordinary, $h$ active, and condition on all random choices except $\xi_h$. This determines the rows of $y_{\rm out}$ before $h$. If $B\subseteq[0,1]$ is a union of dyadic intervals of length $2^{-t}$ determined by these choices, then row $h$ of $y_{\rm out}$ belongs to $B$ with conditional probability at most $C_h\mu(B)$.
\end{lemma}

\begin{proof}
The maps on the rows through $h$ are chosen without using $\xi_h$. Row $h$ of $y_{\rm out}$ is thus $\psi(\tilde y_h)$ for a fixed homeomorphism $\psi$. It is the identity if $h$ is protected. Otherwise its slopes are at least $1/2$ by \cref{lem:B-fixed}(ii). By \eqref{eq:B-displacement}, $\tilde y_h$ is uniform on $2^t$ points with spacing $2^{1-t}\Delta$, where $\Delta=2^{-h-5}\zeta\dist(y_h,\partial P_h)\ge2^{-b-2h-8}\zeta^3$ because $y$ is ordinary. The preimage under $\psi$ of an interval of length $2^{-t}$ has length at most $2^{1-t}$ and contains at most $1+\Delta^{-1}$ of these points. So we can take $C_h=1+2^{b+2h+8}\zeta^{-3}$.
\end{proof}

\subsection{One channel at a limit cut}

Say that a channel $d^l$ is \emph{right} about a pair $(u,s)$ if $d^l_s(v,y_{\rm out})$ extends $u$. The next lemma is the point at which the sign experiment is used. It shows that a channel is unlikely to be right about all pairs of a transcript, provided that words of small conditional probability can be requested at all boundaries below the limit cut.

\begin{lemma}\label{lem:B-onechannel}
Let $c\succ i$ be a limit cut with the associated cuts $c_0\prec c_1\prec\cdots$, let $L\ge1$, $1\le l\le2^L$ and $\varepsilon=2^{-q}$ with $q\ge1$. Suppose that part~(c) of \cref{prop:local} holds for all cuts $j=c_D$, uniformly in $D$. Then we can compute, uniformly in all data, a request procedure such that for every $t\ge b$, every ordinary $y$ and every transcript admissible at $(i,y,t)$
\[
 \Pr\bigl(E^c\text{ and the channel }d^l\text{ is right about every pair of the transcript}\bigr)\le\varepsilon .
\]
\end{lemma}

\begin{proof}
Let $a$ be the number of the task $(c,L,l,\varepsilon)$, write $k=k_a$ and $\rho=\rho_c$. The procedure records $a$, so that the task takes part in the experiment for all cutoffs in question. It prepares pairs for all boundaries at which the attempts $n=0,\ldots,k-1$ can start. Put $M_0=0$. For $n=0,\ldots,k-1$ and for each $D\le M_n$ in increasing order, the procedure obtains a pair $(u_{n,D},s_{n,D})$ as the result of the subprocedure in \cref{prop:local}(c) for the cut $c_D$, precision $L+2$ and error $2^{-n-D-4}\varepsilon$. Then it puts
\[
 M_{n+1}=\max\{\rho(s_{n,D}):D\le M_n\}.
\]
This is a finite procedure for every sequence of responses. It does not use $t$, $y$ or $v$, and it allows for boundaries $D$ at which no attempt will start.

\smallskip
\noindent\emph{Predictions determine the attempts.} Fix $t,y$ and an admissible transcript. Let $\mathcal C$ be the event that $d^l$ is right about every pair of the transcript, and let $\mathcal H$ be the event that
\begin{equation}\label{eq:B-mass}
 p_{c_D}(u_{n,D},t;y_{\rm out})\le2^{-L-2}\qquad(n<k,\ D\le M_n).
\end{equation}
The choice of the errors gives $\Pr(E^c\setminus\mathcal H)\le\sum_{n,D\ge0}2^{-n-D-4}\varepsilon=\varepsilon/4$.

Suppose that attempt $n$ is due at a boundary $D\le M_n$ and that \eqref{eq:B-mass} holds for this pair $(n,D)$. Write $u=u_{n,D}$ and $s=s_{n,D}$. By \cref{lem:B-channels}(i) and Markov's inequality
\begin{equation}\label{eq:B-markov}
\begin{aligned}
 \mu\bigl\{m:d^l_t(v,m)\succeq u\mid y_{\rm out}^{<c_D}\bigr\}
 &\le\mu\bigl\{m:p_c(u,t;m)>2^{-L}\mid y_{\rm out}^{<c_D}\bigr\}\\
 &\le2^Lp_{c_D}(u,t;y_{\rm out})\le\tfrac14 .
\end{aligned}
\end{equation}
Hence $u$ is rare for an attempt starting at $D$. We require of a timed outcome that the outcome is the shortest rare prefix of $u$ and that it is detected at a boundary $D'\le\rho(s)$.

If $\mathcal C$ occurs, then the attempt is started and satisfies this requirement. Indeed, if $D\ge\rho(t)$, then $d^l_t$ is determined by the rows before $c_D$. It extends $u$ by $\mathcal C$, and the first probability in \eqref{eq:B-markov} would be one. So $D<\rho(t)$ and the attempt is started. Since $d^l_s$ extends $u$ at $y_{\rm out}$ and $s\le t$, the outcome is the shortest rare prefix of $u$, and it is detected at boundary $\rho(s)$ or earlier.

If a requested replay satisfies the requirement as well, or if no comparison is requested, then the attempt is successful. If $n+1<k$, the next one is due at a boundary $D'\le\rho(s_{n,D})\le M_{n+1}$. Start with attempt $0$ at boundary $0=M_0$. On $\mathcal C\cap\mathcal H\cap E^c$ the task does not reach $k$ successful attempts. Consequently there is a first attempt $n<k$ for which a comparison is requested and the replay violates the requirement.

\smallskip
\noindent\emph{The cost of the comparisons.} Say that attempt $n$ is \emph{on schedule} if it starts at a boundary $D\le M_n$ for which \eqref{eq:B-mass} holds and if, in the case $n>0$, attempt $n-1$ was on schedule and satisfied its requirement in the run and, if a comparison was requested, in the replay. Let $\mathcal B_n$ be this event. We have shown that $\mathcal C\cap\mathcal H\cap E^c$ is contained in the union over $n$ of the events that $\mathcal B_n$ occurs, a comparison is requested at attempt $n$, and the run or the replay violates the requirement.

Fix the displacement variables. The source of the experiment is then fixed. Let $e$ be a sign slot of $a$. Whether $\mathcal B_n$ occurs with attempt $n$ starting at $e$ is determined by $U_{<e}$, since the earlier attempts are finished at this moment and the probability in \eqref{eq:B-mass} depends on the rows before $c_D$ only. The requirement for attempt $n$ is also determined by $U_{<e}$. We apply \cref{cor:B-two}(i) and sum over $e$ and $n$. The probability of the union is at most
\[
 2\pi_a\sum_{n<k}\Pr\bigl(\mathcal B_n\text{ and the run violates the requirement at attempt }n\bigr)\le2\pi_a ,
\]
because the events in the sum are disjoint. After such a violation no later attempt is on schedule. This holds for all values of the displacement variables. Since $2\pi_a\le\varepsilon/8$, the event $\mathcal C\cap E^c$ has probability at most $\varepsilon/4+\varepsilon/8<\varepsilon$.
\end{proof}

\subsection{Induction on the cut}

\begin{proof}[Proof of \cref{prop:local}(c)]
We construct request procedures for all cuts $j\succeq i$, precisions $L\ge1$ and rational errors $\varepsilon>0$ such that \eqref{eq:outgoing} holds for all ordinary $y$ and admissible transcripts. They are given by one recursive program, which for the cut $j$ calls itself only at smaller cuts. Since $\prec$ is a well-order, an induction on $j$ shows that the computation is finite for all responses. We verify \eqref{eq:outgoing} by induction on $j$.

\smallskip
\noindent\emph{The cut $j=i$.} Make one request of precision $L$. The transformation does not change the rows before $i$, so that $p_i(u_*,t;y_{\rm out})=p_i(u_*,t;y)\le2^{-L}$ for an admissible transcript.

\smallskip
\noindent\emph{The successor $j$ of a row $h\succeq i$.} Choose an integer $L'\ge1$ with $C_h2^{L-L'}\le\varepsilon/2$ for the constant of \cref{lem:onerow}. Run the procedure for the cut $h$, precision $L'$ and error $\varepsilon/2$, and record $h+1$, so that $h$ is active. Let $(u_*,s_*)$ be the result. The event $E^c$ together with $p_h(u_*,t;y_{\rm out})>2^{-L'}$ has probability at most $\varepsilon/2$. Suppose that $p_h(u_*,t;y_{\rm out})\le2^{-L'}$, which depends only on the rows before $h$. For given rows before $h$, let $B$ be the set of values of row $h$ for which $p_j(u_*,t;\,\cdot\,)>2^{-L}$. It is a union of dyadic intervals of length $2^{-t}$. The average of $p_j$ over row $h$ is $p_h$, so $\mu(B)\le2^{L-L'}$. By \cref{lem:onerow} row $h$ of $y_{\rm out}$ belongs to $B$ with probability at most $C_h2^{L-L'}\le\varepsilon/2$.

\smallskip
\noindent\emph{A limit cut $j$.} Let $d^1,\ldots,d^W$ with $W=2^L$ be the channels for $j$ and $L$, and let $\varepsilon'=2^{-q}\le\varepsilon/W^2$ with $q\ge1$. By the induction hypothesis \cref{lem:B-onechannel} is available for $c=j$. The procedure consists of $W$ successive batches. In each batch it runs the subprocedures of \cref{lem:B-onechannel} with error $\varepsilon'$ for the channels $l=1,\ldots,W$, one after the other. Finally it makes one more request, of precision $1$, which gives the result $(u_*,s_*)$.

Suppose that the transcript is admissible and that $p_j(u_*,t;y_{\rm out})>2^{-L}$. Let $(u,s)$ be a pair received in one of the batches. Since the transcript is a chain at $t$, we have $\cU(u_*,t)\subseteq\cU(u,s)$ and thus $p_j(u,s;y_{\rm out})>2^{-L}$. By \cref{lem:B-channels} there is a least channel which extends $u$ at stage $s$, and its number does not decrease along the transcript. It takes at most $W$ values, so there is a batch in which it is constant, say equal to $l$. In this batch channel $l$ is right about all pairs, in particular about those received by its own subprocedure. By \cref{lem:B-onechannel} this has probability at most $\varepsilon'$ together with $E^c$, for each batch and each $l$. The sum of these $W^2$ bounds is at most $\varepsilon$. This proves \eqref{eq:outgoing}.
\end{proof}

\section{Clocks and runs}\label{sec:clocks}

The transformations of \cref{prop:local} act at integer times. In this
section every row receives a clock, which decides when the rows from it
onwards are transformed and how many of their bits are protected. The clocks
read only bits that no later transformation changes. Hence, for a fixed
input $v$, the composition of the first $n$ transformations is a bijection, and
\cref{lem:C-measure} compares it with fair measure by a bound that does not
depend on $n$.

Fix the closed family $K$, the arrays $m(v)=\min K_v$ and the prediction
tables of \cref{prop:timed}. We write $v=x\oplus r$ throughout.

\subsection{The schedule}

For $v\in\Cantor$, $m\in\Arr$, $i\in I$ and $s>i$ let $\lambda_{i,s}(v,m)$ be
the lexicographically least word $w_i\restr s$, where $(v',w)$ ranges over the
members of $K$ with
\[
 v'\restr s=v\restr s\qquad\text{and}\qquad
 w_k\restr s=m_k\restr s\quad\text{for all rows }k\prec i\text{ with }k<s .
\]
It is undefined if there is no such pair. The table of these words is part
of $\code$, so $\lambda_{i,s}(v,m)$ is computed from $\code$, $v\restr s$ and
the first $s$ bits of the rows $k\prec i$ with $k<s$. For fixed $b$ the words
$\lambda_{i,s}(v,m)\restr b$, $s\ge b$, increase weakly in the lexicographic
order as long as they are defined. At $m=m(v)$ they are defined, they are at
most $m_i(v)\restr b$, and
\begin{equation}\label{eq:C-settle}
 \lambda_{i,s}(v,m(v))\restr b=m_i(v)\restr b
 \qquad\text{for all sufficiently large }s .
\end{equation}
Otherwise one word $u$ smaller than $m_i(v)\restr b$ would occur for all
large $s$, and compactness would give a member of $K_v$ that agrees with $m(v)$
before row $i$ and extends $u$ in row $i$.

Choose integers $0=p_0<p_1<\cdots$ such that $p_{t+1}-p_t$ bounds the length of
the driver in \cref{prop:local} for all $i$ and $b$ with $i+4\le b\le t$ and all
values of $v\restr t$. At time $t$ the block $r\restr[p_t,p_{t+1})$ serves as the
driver. Since $p_t\ge t$, the input $x$ and $r\restr p_t$ determine $v\restr t$.
The numbers $p_t$ are part of $\code$. Choose also a computable sequence
$(i_t)_{t\in\omega}$ in which every row occurs infinitely often.

We now define the \emph{schedule} of a pair $(v,m)$. At the beginning of time
$t$ finitely many rows are \emph{awake}, and an awake row $j$ has a
\emph{depth} $b_j(t)$. No row is awake at time $0$. For $i\in I$ put
\[
 \hat b_i(t)=\min\bigl(\{t+1\}\cup
      \{b_k(t):k\prec i\text{ is awake at time }t\}\bigr).
\]
At time $t$ only the state of the row $i=i_t$ may change, by the following
two rules.
\begin{enumerate}[label=(\roman*)]
\item If $i$ is not awake and $\hat b_i(t)\ge i+4$, then it wakes with depth
$b_i(t+1)=\hat b_i(t)$.
\item If $i$ is awake and $b=b_i(t)$, then it \emph{fires} provided that for
some $s$ with $b<s\le t$
\begin{equation}\label{eq:C-firing}
\begin{gathered}
 \text{every row }k\prec i\text{ with }k<s\text{ is awake and has }b_k(t)\ge s,\\
 \lambda_{i,s}(v,m)\text{ is defined and }\lambda_{i,s}(v,m)\restr b=m_i\restr b .
\end{gathered}
\end{equation}
In this case $b_i(t+1)=\hat b_i(t)$, and $\ell=(i,b)$ is the \emph{label} of
the firing.
\end{enumerate}
The new depth $\hat b_i(t)$ is the largest one, up to $t+1$, for which the depths
of the awake rows decrease weakly along $\prec$. This choice restricts the depths
at which later rows can fire after $i$ has fired, see \cref{lem:C-after}.
The first $b_j(t)$ bits of an awake row $j$ are its \emph{frozen bits} at
time $t$. Two schedules \emph{agree through time $t$} if they have the same
firings at the times up to $t$ and the same states at the times up to $t+1$.

\begin{lemma}\label{lem:C-schedule}
Every schedule has the following properties.
\begin{enumerate}[label=(\alph*)]
\item If $j$ is awake at time $t$, then $j+4\le b_j(t)\le t$, and
$b_j(t)\le b_k(t)$ for every awake row $k\prec j$. The depth of a row increases
strictly when it fires. In particular every label fires at most once.
\item If $m'$ agrees with $m$ on the bits that are frozen at time $t$ in the
schedule of $(v,m)$, then the schedules of $(v,m)$ and $(v,m')$ agree through
time $t$. The states and firings of the rows up to $i$ in the order $\prec$
depend only on $v$ and on these rows of $m$.
\item In the schedule of $(v,m(v))$ every row wakes, and its depth tends to
infinity.
\end{enumerate}
\end{lemma}

\begin{proof}
We prove (a) by induction on $t$. If $i$ fires at time $t$ with a witness $s$
in \eqref{eq:C-firing}, then $\hat b_i(t)\ge s>b_i(t)$. Indeed, an awake row
$k\prec i$ has depth at least $s$ by \eqref{eq:C-firing} if $k<s$, and depth at
least $k+4$ if $k\ge s$. Suppose that $i$ wakes or fires at time $t$. Its new
depth $\hat b_i(t)$ is at least $i+4$, at most $t+1$ and at most the depth of
every awake row before $i$. If a row $j\succ i$ is awake, then $b_j(t)\le t$ and
$b_j(t)\le b_k(t)$ for the awake rows $k\prec i$, so $b_j(t)\le\hat b_i(t)$.

In (b), depths never decrease, so bits that are frozen before time $t$ are still
frozen at time $t$. The first line of \eqref{eq:C-firing} concerns only the
states. If it holds, then the second line reads $v\restr s$ and frozen bits. The
other rules read only the states. This proves the first assertion by induction
on time, and the second is clear from the rules.

For (c) we use induction on $j$ in the order $\prec$. Let the assertion hold for
all $k\prec j$. Given $q$, an awake row $k\ge q$ has depth greater than $q$,
and each of the finitely many rows $k\prec j$ with $k<q$ eventually has depth at
least $q$. Hence $\hat b_j(t)\to\infty$, and $j$ wakes. Suppose that its depth
were eventually constant, with value $b$. Choose $s>b$ as in
\eqref{eq:C-settle} for the row $j$. From some time on, all rows $k\prec j$ with
$k<s$ are awake with depth at least $s$. The next time $t\ge s$ with $i_t=j$ is
then a firing of $j$, a contradiction.
\end{proof}

\subsection{The run from a source}

Let $\Arr^\circ$ be the conull set of arrays whose rows all have irrational
values under $\val$. We use the same letter for such an array and for its array
of values in $[0,1]$. For a fixed driver, a transformation of \cref{prop:local}
is triangular with piecewise rational affine homeomorphisms on the rows, so it
maps $\Arr^\circ$ bijectively onto itself.

For $v=x\oplus r$ and $t\in\omega$ we define $\sigma_t=\sigma_t^v\colon
\Arr^\circ\to\Arr^\circ$. If the label $(i,b)$ fires at time $t$ in the schedule
of $(v,y)$, then $\sigma_t(y)$ is the image of $y$ under the transformation of
\cref{prop:local} for $i,b,t$ with driver $r\restr[p_t,p_{t+1})$. If nothing
fires at time $t$, then $\sigma_t(y)=y$. The \emph{run} at $v$ from the
\emph{source} $z\in\Arr^\circ$ is the sequence of positions
\[
 T_0z=z,\qquad T_{t+1}z=\sigma_t(T_tz).
\]
We write $T_t^v$ if $v$ has to be specified. The run fires $\ell$ at time $t$ if
the schedule of $(v,T_tz)$ does, and then $T_tz$ and $T_{t+1}z$ are the
\emph{incoming} and the \emph{outgoing position} of this firing. For a label
$\ell$ let
\[
 \mathcal D_{\ell,t}=\{y\in\Arr^\circ:\text{the schedule of }(v,y)
      \text{ fires }\ell\text{ at time }t\}.
\]

\begin{lemma}\label{lem:C-step}
Fix $v$ and $t$.
\begin{enumerate}[label=(\alph*)]
\item The map $\sigma_t$ is a bijection of $\Arr^\circ$. The arrays $y$ and
$\sigma_t(y)$ have the same frozen bits at time $t$, and their schedules agree
through time $t$.
\item For a label $\ell=(i,b)$ the sets $\mathcal D_{\ell,s}$, $s\in\omega$, are
pairwise disjoint, and $\sigma_t[\mathcal D_{\ell,t}]=\mathcal D_{\ell,t}$.
Membership in $\mathcal D_{\ell,t}$ depends only on the rows before $i$ and on
the first $b$ bits of row $i$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $(i,b)$ fire at time $t$ in the schedule of $(v,y)$. The transformation
leaves the rows before $i$ unchanged. An awake row $j\succeq i$ satisfies
$j+4\le b_j(t)\le b$ by \cref{lem:C-schedule}, so its frozen bits are determined
by its protected cell. Hence the transformation and its inverse preserve the
frozen bits, and by \cref{lem:C-schedule}(b) they preserve the schedule through
time $t$. The set of arrays with a given schedule through time $t$ is therefore
mapped bijectively onto itself. This proves (a) and the invariance of
$\mathcal D_{\ell,t}$. The sets $\mathcal D_{\ell,s}$ are disjoint because a
label fires at most once. Until $(i,b)$ fires, the depth of $i$ is at most $b$,
and only the first $b$ bits of row $i$ are read. The last assertion follows from
\cref{lem:C-schedule}(b).
\end{proof}

Consequently every $T_n$ is a bijection of $\Arr^\circ$, and the schedules of
$(v,T_tz)$ and $(v,T_nz)$ agree through time $t$ whenever $n\ge t$. Both
positions of a firing of $\ell$ at time $t$ lie in $\mathcal D_{\ell,t}$. Each of
them therefore determines $t$, and then the source.

\subsection{The distortion of fair measure}

Fix $v$ and let $R_t$ be the density of $(\sigma_t)_*\mu$ with respect to $\mu$.
It equals $1$ where nothing fires. On $\mathcal D_{\ell,t}$ it is the density of
\cref{prop:local}(a), since $\mathcal D_{\ell,t}$ is defined in terms of the rows
and the protected cells that are prescribed there. For each $t$ only finitely
many piecewise affine maps are involved, so $R_t$ is bounded and bounded away
from zero. If $\nu=f\mu$, then $(T_n)_*\nu$ has the density
\begin{equation}\label{eq:C-density}
 f(z)\prod_{t<n}R_t(T_{t+1}z)\qquad\text{at the point }T_nz .
\end{equation}
Write $\zeta_\ell=\zeta_{i,b}$ for $\ell=(i,b)$. Then
\begin{equation}\label{eq:C-sum}
 \sum_\ell\zeta_\ell=\sum_{i\in I}\sum_{b\ge i+4}2^{-b-i-20}\le2^{-20}.
\end{equation}
The estimate \eqref{eq:moment} concerns one firing under fair measure, but the
law of the position at a firing is distorted by all earlier steps. We control
this by the relative entropy
\[
 \Ent\nu\mu=\int f\log f\,d\mu\qquad\text{of a probability measure }\nu=f\mu .
\]

\begin{lemma}\label{lem:C-distortion}
Let $\nu$ be a probability measure on $\Arr^\circ$ with a bounded density, and
put $\kappa=\Ent\nu\mu$. Then for every $n$
\[
 \int\sum_{t<n}\bigl|\log R_t(T_{t+1}z)\bigr|\,d\nu(z)\le\frac{\kappa+2}8 .
\]
\end{lemma}

\begin{proof}
Let $\Lambda$ be the left side, which is finite, and let $\nu=f\mu$. For a label
$\ell$ let $\Lambda_\ell$ be the contribution to $\Lambda$ of the firing of
$\ell$, so that $\Lambda=\sum_\ell\Lambda_\ell$. Fix $\ell$, and let $\mathcal E$ be
the set of sources whose run fires $\ell$ before time $n$. For $z\in\mathcal E$ let
$\psi(z)$ be the outgoing position of this firing, and let $\varpi(z)$ be the product
of the factors $R_s(T_{s+1}z)$ up to and including the firing. On
$\mathcal D_{\ell,t}$, $t<n$, put $Z=|\log R_t|/\zeta_\ell$. Then
$\Lambda_\ell=\zeta_\ell\int_{\mathcal E}f(z)\,Z(\psi(z))\,d\mu(z)$. The map $\psi$ is
injective. It maps the sources whose run fires $\ell$ at time $t$ onto $\mathcal D_{\ell,t}$, since
$T_t$ is bijective and $\sigma_t$ maps $\mathcal D_{\ell,t}$ onto itself. So \eqref{eq:C-density} for $f=1$, together with \eqref{eq:moment} and
\cref{lem:C-step}, gives
\begin{equation}\label{eq:C-image}
 \int_{\mathcal E}\frac{e^{Z(\psi(z))}}{\varpi(z)}\,d\mu(z)
 =\sum_{t<n}\int_{\mathcal D_{\ell,t}}e^{Z}\,d\mu\le3 .
\end{equation}
We apply the inequality $ac\le a\log a-a+e^c$, valid for real $c$ and $a\ge0$, to
$a=f(z)\varpi(z)$ and $c=Z(\psi(z))$, and divide by $\varpi(z)$. On $\mathcal E$ this gives
\[
 f(z)\,Z(\psi(z))\le f(z)\log f(z)+f(z)\log\varpi(z)+\frac{e^{Z(\psi(z))}}{\varpi(z)} .
\]
The integral of $f\log f$ over $\mathcal E$ is at most $\kappa+1$, because
$u\log u\ge-1$ for $u\ge0$. The integral of $f\log\varpi$ is at most $\Lambda$. With
\eqref{eq:C-image} we obtain $\Lambda_\ell\le\zeta_\ell(\kappa+\Lambda+4)$. We sum over
$\ell$ and use \eqref{eq:C-sum}. This yields
$\Lambda\le2^{-20}(\kappa+\Lambda+4)$, which implies the assertion since
$\kappa\ge0$.
\end{proof}

We draw two consequences. The first one compares a set of final positions with the
set of its sources, and the second one concerns the positions at the firings of one
label. The estimate in (a) has the form of~\cite[equation~(4.1)]{Srinivasan}, where it is
proved for a single transformation by the Cauchy--Schwarz inequality.

\begin{lemma}\label{lem:C-measure}
Let $B\subseteq\Arr^\circ$ be Borel.
\begin{enumerate}[label=(\alph*)]
\item For every $n$ we have $\mu(B)^2\le2\mu(T_n^{-1}[B])$.
\item For every label $\ell$, the set of sources whose run fires $\ell$ with
incoming position in $B$ has measure at most $\sqrt{2\mu(B)}$.
\end{enumerate}
\end{lemma}

\begin{proof}
A probability measure $\nu$ that is absolutely continuous with respect to $\mu$
and is concentrated on a set $E$ satisfies $\Ent\nu\mu\ge\log(1/\mu(E))$, with
equality for the normalized restriction of $\mu$ to $E$. By \eqref{eq:C-density}
and \cref{lem:C-distortion}, passing from $\nu$ to its image under $T_n$ changes
the relative entropy $\kappa=\Ent\nu\mu$ by at most $(\kappa+2)/8$. The same holds
for the map from the source to the incoming position at $\ell$, if $\nu$ is
concentrated on sources whose run fires $\ell$ before time $n$.

(a) Let $\mu(B)>0$ and put $E=T_n^{-1}[B]$. Let $\nu$ be the measure
concentrated on $E$ whose image under $T_n$ is the normalized restriction of
$\mu$ to $B$. Its density is bounded. Then
$\log(1/\mu(B))\ge\kappa-(\kappa+2)/8$ and $\kappa\ge\log(1/\mu(E))$, so
\[
 \mu(E)\ge e^{-2/7}\mu(B)^{8/7}\ge\tfrac12\mu(B)^2 .
\]

(b) Let $E$ be the set of sources whose run fires $\ell$ before time $n$ with
incoming position in $B$, and let $\mu(E)>0$. For the normalized restriction
$\nu$ of $\mu$ to $E$ we have $\kappa=\log(1/\mu(E))$ and
$\log(1/\mu(B))\le\kappa+(\kappa+2)/8$, so
\[
 \mu(B)\ge e^{-1/4}\mu(E)^{9/8}\ge\tfrac12\mu(E)^2 .
\]
Let $n\to\infty$.
\end{proof}

Hence exceptional incoming positions, at which \cref{prop:local} gives no estimate,
occur only finitely often if the source is random.

\begin{lemma}\label{lem:C-ordinary}
Let $v$ compute $\code$ and let $z\in\Arr$ be random relative to $v$. Then
$z\in\Arr^\circ$, and all but finitely many firings of the run at $v$ from $z$
have an ordinary incoming position in the sense of \cref{prop:local}(b).
\end{lemma}

\begin{proof}
A row with a rational value is computable, so $z\in\Arr^\circ$. For a label
$\ell$ let $B_\ell$ consist of the arrays that belong to $\mathcal D_{\ell,t}$
and are not ordinary at cutoff $t$, for some $t$. By \cref{prop:local}(b) and
\cref{lem:C-step}(b) we have $\mu(B_\ell)\le\zeta_\ell^2$. By
\cref{lem:C-measure}(b) the set $V_\ell$ of sources whose run fires $\ell$ with
incoming position in $B_\ell$ has measure at most $2\zeta_\ell$. At an
irrational position every rational interval test is decided by a strict
inequality, hence by finitely many bits. Together with \cref{prop:local}(b) this
shows that $V_\ell$ agrees on $\Arr^\circ$ with a set that is effectively open
relative to $v$, uniformly in $\ell$. The measures of these sets have a finite
sum by \eqref{eq:C-sum}. By \cref{lem:randomness}(a) the source $z$ belongs to only
finitely many of them.
\end{proof}

\section{A common source for many seeds}\label{sec:fixed}

For fixed $x$ the marks $m(x\oplus r)$ vary with the \emph{seed} $r$. We show that
for a set of seeds of positive measure they are the limits of runs from one source.
The position before each block of $r$ is then known before the block is read. The
argument adapts~\cite[Lemmas~3.3 and~4.2]{Srinivasan} and the comparison of two outputs
row by row in~\cite[\S4.4]{Srinivasan}.

\begin{proposition}\label{prop:C-source}
For every sufficiently high $x$ there are $z\in\Arr^\circ$ and a Borel set
$G_0\subseteq\Cantor$ with $\mu(G_0)>0$ such that for every $r\in G_0$, with
$v=x\oplus r$, the array $z$ is random relative to $v$ and, for every $t$, the
position $T_t^vz$ agrees with $m(v)$ on the bits that are frozen at time $t$ in
the schedule of $(v,m(v))$.
\end{proposition}

By \cref{lem:C-schedule}, for $r\in G_0$ the run from $z$ then has the same
firings as the schedule of $(v,m(v))$, and $T_t^vz\to m(v)$. To apply
\cref{lem:fixing}, we describe the possible sources by a closed relation.

For $v\in\Cantor$, $m\in\Arr$ and $n\in\omega$ let
\[
 \mathcal S_n(v,m)=\{z\in\Arr^\circ:T_n^vz\text{ agrees with }m
 \text{ on the frozen bits at time }n\},
\]
where the frozen bits are those in the schedule of $(v,m)$.
If $z\in\mathcal S_n(v,m)$, then the schedules of $(v,T_n^vz)$ and $(v,m)$
agree through time $n$ by \cref{lem:C-schedule}(b), and
$\mathcal S_{n+1}(v,m)\subseteq\mathcal S_n(v,m)$ by \cref{lem:C-step}(a). We
call $z\in\Arr$ a \emph{partner} of $m$ at $v$ if
\[
 z\in\bigcap_{n\in\omega}\overline{\mathcal S_n(v,m)} .
\]
The closure accounts for sources with rational rows, where the transformations
of \cref{prop:local} are not defined as maps of binary sequences. The set
$\mathcal S_n(v,m)$ depends only on finitely many bits of $v$ and $m$. Hence the
relation $\mathcal R$ of all triples $(v,m,z)$ such that $z$ is a partner of $m$
at $v$ is closed, and we include a code of it in $\code$.

The map $T_n^v$ is continuous on $\Arr^\circ$, because all its tests are strict
inequalities there. Therefore a source $z\in\Arr^\circ$ is a partner of $m$ at
$v$ if and only if $z\in\mathcal S_n(v,m)$ for all $n$.

\begin{lemma}\label{lem:C-partner-measure}
Let $v\in\Cantor$ and let $U\subseteq\Arr$ be open. The set of all $m$ whose
partners at $v$ all lie in $U$ has measure at most $\sqrt{2\mu(U)}$.
\end{lemma}

\begin{proof}
By compactness this set is the increasing union of the clopen sets
$O_n=\{m:\overline{\mathcal S_n(v,m)}\subseteq U\}$. Every $z\in\Arr^\circ$
belongs to $\mathcal S_n(v,T_n^vz)$, so $T_n^vz\in O_n$ implies $z\in U$. By
\cref{lem:C-measure}(a) we have $\mu(O_n)^2\le2\mu(U)$.
\end{proof}

The next lemma identifies the partner of the least array. Its proof compares two
runs row by row. As long as the earlier rows of the sources are equal and
irrational and the firings at the rows considered agree, both runs act on the next row by the
same homeomorphism.

\begin{lemma}\label{lem:C-least-partner}
For every sufficiently high $v$ the array $m(v)$ has exactly one partner $z^*$ at
$v$. This partner is random relative to $v$, and every partner at $v$ of any
other member of $K_v$ is larger than $z^*$ in the lexicographic order of arrays.
\end{lemma}

\begin{proof}
Recall that $(U^v_l)_l$ is a universal test relative to $v$ with
$\mu(U^v_l)\le2^{-l}$. The set of all $m$ that have a partner outside
$U^v_{2l+1}$ is a $\Pi^0_1(v)$ class, uniformly in $l$, by compact projection of
the closed relation $\mathcal R$. Its complement has measure at most $2^{-l}$ by
\cref{lem:C-partner-measure}. Since $m(v)$ is random relative to $v$, it belongs
to one of these classes. Hence $m(v)$ has a partner $z^*$ that is random relative
to $v$. In particular $z^*\in\Arr^\circ$.

Now let $m\in K_v$ have a partner $z$, and suppose that
$(m,z)\ne(m(v),z^*)$. Let $j$ be the first row in the order $\prec$ with
$m_j\ne m_j(v)$ or $z_j\ne z_j^*$. We compare the runs on row $j$. For a word $u$
let $\val[u]$ be the closed dyadic interval that corresponds to its cylinder. Let
$n$ be a time at which $j$ is awake in the schedule of $(v,m(v))$, with depth $d$,
and suppose that the clocks of the rows up to $j$ read only bits on which $m$ and
$m(v)$ agree before time $n$. These rows then have the same states up to time $n$
in the schedule of $(v,m)$. Choose $z^q\in\mathcal S_n(v,m)$, $q\in\omega$, with
$z^q\to z$. The runs from $z^q$ and from $z^*$ have the same firings at the rows up
to $j$ before time $n$, and firings at later rows do not change these rows. The rows
of $z^q$ before $j$ converge to those of $z^*$, which are irrational. Hence for
all large $q$ the interval tests on the rows before $j$ have the same results in
both runs up to time $n$, and both runs apply the same increasing homeomorphism
$h$ of $[0,1]$ to row $j$. Its slopes are at least
$\exp(-\sum_\ell\zeta_\ell)\ge1/2$, since every label fires at most once. Since
$z^q\in\mathcal S_n(v,m)$ and $z^*\in\mathcal S_n(v,m(v))$, we obtain, as
$q\to\infty$,
\begin{equation}\label{eq:C-homeo}
 h(\val z_j)\in\val[m_j\restr d],\qquad
 h(\val z_j^*)\in\val[m_j(v)\restr d],
\end{equation}
and $h(\val z_j^*)$ is irrational.

Suppose that $m_j=m_j(v)$. Then \eqref{eq:C-homeo} applies at all times $n$ at
which $j$ is awake, and $d\to\infty$ by \cref{lem:C-schedule}(c). It gives
$|\val z_j-\val z_j^*|\le2\cdot2^{-d}$, so $\val z_j=\val z_j^*$. This value is
irrational, so $z_j=z_j^*$, a contradiction.

Therefore $m_j\ne m_j(v)$, and $m_j(v)$ is lexicographically smaller than $m_j$
because $m(v)=\min K_v$. Apply \eqref{eq:C-homeo} at the first time $n$ with
$m_j\restr d\ne m_j(v)\restr d$. The interval $\val[m_j(v)\restr d]$ lies to the
left of $\val[m_j\restr d]$ and contains $h(\val z_j^*)$ in its interior. It
follows that $\val z_j^*<\val z_j$, and hence $z^*$ is smaller than $z$. In
particular $m\ne m(v)$, so $z^*$ is the only partner of $m(v)$.
\end{proof}

\begin{proof}[Proof of \cref{prop:C-source}]
The set
\[
 \mathcal L=\{(x,r,z):\text{some }m\in K_{x\oplus r}
                 \text{ has the partner }z\text{ at }x\oplus r\}
\]
is closed by compactness, and we include a code of it in $\code$. Let $x$ be
sufficiently high. By \cref{lem:C-least-partner} every section
$\mathcal L_{x,r}$ is nonempty, and its least member is the partner of
$m(x\oplus r)$ and is random relative to $x\oplus r$. By \cref{lem:fixing} there
is $z$ such that $G_0=\{r:z=\min\mathcal L_{x,r}\}$ has positive measure. This
set is Borel, and $z\in\mathcal S_t(x\oplus r,m(x\oplus r))$ for all $r\in G_0$
and all $t$.
\end{proof}

\section{Late firings and recovery}\label{sec:late}

The words $\lambda_{i,s}(v,m(v))\restr b$ converge to $m_i(v)\restr b$, and they
are computed from the rows before $i$. To recover $m(v)$ from $H(v)$ we need a
deadline for this convergence that is computable from $H(x)\oplus r$ and the rows before $i$ and
that is correct for all but finitely many of the labels $(i,b)$ that fire, over the entire order
at once. If the label $(i,b)$ fires
after the deadline, then tests that were prepared earlier have to succeed on a
fresh block of $r$, and \cref{prop:local} makes this unlikely.

\subsection{The preparation for a label}

Fix a sufficiently high $x$ and take $z$ and $G_0$ from \cref{prop:C-source}. By
\cref{prop:timed,lem:joins} we have
$A(v)\eqT H(v)\eqT H(x)\oplus r$ for almost every $r\in G_0$. By
\cref{lem:C-ordinary} and countable additivity there are a Borel set
$G\subseteq G_0$ of positive measure, one program, and a time $t_0$ such that for
every $r\in G$, with $v=x\oplus r$,
\begin{itemize}
\item $H(v)\eqT H(x)\oplus r$, and the program computes $A(v)$ from
$H(x)\oplus r$;
\item the run at $v$ from $z$ has an ordinary incoming position at every firing
at a time $t\ge t_0$.
\end{itemize}
The objects coded in $\code$ were fixed before $x$, whereas $z$, $G$, $t_0$ and
the program depend on $x$. The computations below use $\code$ and this program, but
not $z$, $G$ or $t_0$.

Let $r\in G$ and $v=x\oplus r$. For a label $(i,b)$ we describe a computation
with the oracle
\begin{equation}\label{eq:C-oracle}
 H(x)\oplus r\oplus m(v)^{<i},
\end{equation}
which computes $v$, $\code$ and $A(v)$. The program of \cref{prop:timed} at the
cut $i$ can therefore be run with this oracle. We call its answers
\emph{original pairs}. An original pair $(u,s)$ of precision $L$ satisfies
\begin{equation}\label{eq:C-original}
 m(v)\in\cU(u,s),\qquad p_i(u,\infty;m(v))\le2^{-L},
\end{equation}
and the original pairs obtained successively form a chain at $\infty$. Recall
that every sublist whose stages are at most $t$ is then a chain at $t$.

When $(i,b)$ fires, rows after $i$ may be awake. By \cref{lem:C-schedule} their
depths are at most $b$, and they may fire at any later time. The preparation for
$(i,b)$ therefore has to provide for all sequences of further firings at such
depths. A \emph{list} for $(i,b)$ is a finite sequence of labels
$\ell_0=(i_0,b_0),\ldots,\ell_h=(i_h,b_h)$, $h\ge0$, such that
\[
 \ell_0=(i,b),\qquad i_0\prec i_1\prec\cdots\prec i_h,\qquad
 i_l+4\le b_l\le b\quad(1\le l\le h).
\]
There are finitely many lists. Put $i_{h+1}=\top$.

For a given list we define \emph{calls} of levels $0,\ldots,h+1$. A call has a
\emph{precision} $L\ge1$ and obtains a finite nonempty sequence of successive
original pairs, the last of which is its \emph{result}. A call of level $0$
requests one original pair of precision $L$. For $0\le l\le h$, a call of level
$l+1$ runs the request procedure of \cref{prop:local}(c) for the label $\ell_l$,
the later cut $j=i_{l+1}$, the precision $L$ and a rational $\varepsilon>0$
specified below. We say that it \emph{belongs} to $\ell_l$. It responds to every request of precision $L'$ with the pairs
obtained in a call of level $l$ and precision $L'$, followed by one further
original pair of precision $1$. By induction on the level every call terminates.
Its transcript consists of successive original pairs.

The \emph{preparation} for $(i,b)$ makes, for each list in turn, one call of
level $h+1$ and precision $1$, together with all calls that this requires. The
$n$th call of positive level that is started, $n\ge1$, receives
$\varepsilon=2^{-n-2}$. Finally, let $M=M(i,b)$ be the least integer $M\ge b$
that exceeds
\begin{itemize}
\item the numbers $S$ recorded by the request procedures, and hence all stages
and word lengths obtained,
\item the position of every bit of $r$ that is read, and the label $k$ and the
position of every bit of a row $m_k(v)$ that is read.
\end{itemize}
Bits read in computing $v$ and $A(v)$ are included. Thus $M$ is computed from the
oracle \eqref{eq:C-oracle} and the label, without reference to the time at which
$(i,b)$ fires.

\subsection{The deadline}

Let $r\in G$, and let $(i,b)$ be a label that fires in the schedule of
$(v,m(v))$, equivalently in the run at $v$ from $z$. Let $N\ge M$ be the least
time at which every row $k\prec i$ with $k<M$ is awake and has depth at least
$M$. It exists by \cref{lem:C-schedule}(c), and it is computed from
\eqref{eq:C-oracle}, since the clocks of the rows before $i$ depend only on $v$
and on these rows. The label $(i,b)$ is \emph{late} if it fires at a time
$c\ge N$. If it is not late, then
\begin{equation}\label{eq:C-ontime}
 m_i(v)\restr b=\lambda_{i,N}(v,m(v))\restr b .
\end{equation}
Indeed, a witness $s$ in \eqref{eq:C-firing} then satisfies $s\le c<N$, and
the words $\lambda_{i,s'}(v,m(v))\restr b$ increase weakly with $s'$ and are at
most $m_i(v)\restr b$.

Two arrays \emph{agree to precision $M$} on a set of rows if they have the same
first $M$ bits in each row $k<M$ of the set. By \cref{def:tables} the value
$p_j(u,s;y)$, for $s\le M$, depends only on the rows of $y$ before $j$ to
precision $M$. A firing with label $(k,d)$ leaves the rows before $k$ unchanged
and, by the protected cells, leaves all rows unchanged to precision $d$.

\begin{lemma}\label{lem:C-after}
Suppose that $r\in G$ and that $(i,b)$ is late and fires at time $c$.
\begin{enumerate}[label=(\alph*)]
\item At time $c$ every row $k\prec i$ with $k<M$ is awake and has depth at least
$M$. The incoming position agrees with $m(v)$ to precision $M$ on the rows
before $i$.
\item Every label $(k,d)$ that fires after time $c$ satisfies either $d\ge M$,
or $i\prec k$ and $d\le b$.
\end{enumerate}
\end{lemma}

\begin{proof}
Part (a) follows from $c\ge N$ and \cref{prop:C-source}. For (b) we show that at
all times after $c$ every awake row $k\preceq i$ has depth at least $M$, and
every awake row $k\succ i$ has depth at most $b$ or at least $M$. A row
$k\prec i$ that is awake at a time $t\ge c$ has depth at least $M$, by (a) if
$k<M$ and because its depth is at least $k+4$ if $k\ge M$. Hence
$\hat b_i(t)\ge M$ for $t\ge c$, and the depth of $i$ after time $c$ is at least
$M$. The rows $k\succ i$ awake at time $c$ have depth at most $b_i(c)=b$. A new
depth $\hat b_k(t)$ of a row $k\succ i$ at a time $t>c$ is $t+1>M$ or the depth
of an awake row before $k$. The claim follows by induction on $t$.
\end{proof}

\subsection{A failed test}

Consider a call of level $l+1$ in the preparation, which belongs to $\ell_l$. Let
the run fire $\ell_l$ at time $t$ with incoming position $y$ and outgoing position
$y_{\rm out}$. We say that the call \emph{fails} in this run if its transcript is
admissible at $(i_l,y,t)$, but $p_{i_{l+1}}(u,t;y_{\rm out})>2^{-L}$ for its result
$(u,s)$ and its precision $L$. The next lemma shows that some call fails whenever
the firings of a list happen without other relevant changes. Its proof uses the
further original pair in every response. A bound at a stage below $M$ is not
affected by changes beyond precision $M$, and by the chain condition the next
original pair carries it to every later cutoff.

\begin{lemma}\label{lem:C-fail}
Let $r\in G$, and suppose that the labels of a list $\ell_0,\ldots,\ell_h$ for
$(i,b)$ fire at times $\tau_0<\cdots<\tau_h$ in the run at $v$ from $z$, where
$\tau_0\ge M$. Let $y_l$ and $w_{l+1}$ be the incoming and the outgoing position
at $\tau_l$ for $0\le l\le h$, and put $w_0=y_{h+1}=m(v)$:
\[
 m(v)=w_0\approx y_0\xrightarrow{\ \ell_0\ }w_1\approx y_1
 \xrightarrow{\ \ell_1\ }\ \cdots\ \xrightarrow{\ \ell_h\ }
 w_{h+1}\approx y_{h+1}=m(v).
\]
If $w_l$ and $y_l$ agree to precision $M$ on the rows before $i_l$ for all
$0\le l\le h+1$, then one of the calls made for this list fails.
\end{lemma}

\begin{proof}
Suppose that no call fails. We show by induction on $l$ that the result $(u,s)$
of every call of level $l$ and precision $L$ satisfies
\begin{equation}\label{eq:C-result}
 p_{i_l}(u,s;w_l)\le2^{-L}.
\end{equation}
For $l=0$ this follows from \eqref{eq:C-original}. Assume it for $l\le h$, and
consider a call of level $l+1$ and precision $L$. Its transcript is a chain at
$\tau_l$, since all its stages are at most $M\le\tau_l$. Let $(u_0,s_0),(u',s')$ be
the last two pairs of the response to a request of precision $L'$. Then
$(u_0,s_0)$ is the result of a call of level $l$ and precision $L'$. From
$\cU(u',\tau_l)\subseteq\cU(u_0,s_0)$, the hypothesis on $w_l$ and $y_l$, and
$s_0\le M$ we obtain
\[
 p_{i_l}(u',\tau_l;y_l)\le p_{i_l}(u_0,s_0;y_l)=p_{i_l}(u_0,s_0;w_l)
 \le2^{-L'} .
\]
Hence the transcript is admissible at $(i_l,y_l,\tau_l)$. Since the call does
not fail, its result $(u,s)$ satisfies
\[
 p_{i_{l+1}}(u,s;w_{l+1})\le p_{i_{l+1}}(u,\tau_l;w_{l+1})\le2^{-L},
\]
which is \eqref{eq:C-result} for $l+1$.

For the call of level $h+1$ and precision $1$ this gives
$p_\top(u,s;w_{h+1})\le1/2$, so $w_{h+1}\notin\cU(u,s)$. The arrays $w_{h+1}$
and $m(v)$ agree to precision $M\ge s$. Therefore $m(v)\notin\cU(u,s)$, contrary
to \eqref{eq:C-original}.
\end{proof}

For a late label there is always a list to which the lemma applies.

\begin{lemma}\label{lem:C-occurs}
Suppose that $r\in G$ and that $(i,b)$ is late. Then the preparation for $(i,b)$
contains a call that fails in the run at $v$ from $z$ and belongs to a label that
fires no earlier than $(i,b)$.
\end{lemma}

\begin{proof}
Let $(i,b)$ fire at time $c$. By \cref{lem:C-after} only finitely many labels
$(k,d)$ with $d<M$ fire after time $c$, and they satisfy $i\prec k$ and
$d\le b$. We call these firings \emph{shallow}. Put $\ell_0=(i,b)$ and
$\tau_0=c$. Given $\tau_l$, if there are shallow firings after $\tau_l$, let
$i_{l+1}$ be the $\prec$-least row among them and let $\tau_{l+1}$ be the last
time at which $i_{l+1}$ has a shallow firing, with label $\ell_{l+1}$. After
$\tau_{l+1}$ all shallow firings are at rows beyond $i_{l+1}$. The procedure
ends with a list $\ell_0,\ldots,\ell_h$ for $(i,b)$, and $h=0$ if there are no
shallow firings.

We verify the hypotheses of \cref{lem:C-fail}. For $l=0$ the agreement is
\cref{lem:C-after}(a). Let $1\le l\le h$. Between $\tau_{l-1}$ and $\tau_l$ the
firings that are not shallow preserve precision $M$ on all rows, and the shallow
ones are at rows $k\succeq i_l$, so they do not change the rows before $i_l$.
After $\tau_h$ all firings preserve precision $M$ on all rows, and the positions
converge to $m(v)$ by \cref{prop:C-source}. This is the agreement for $l=h+1$.
\end{proof}

\subsection{Late labels are finite in number}

The list and the failing call in \cref{lem:C-occurs} may depend on the entire
seed. We therefore bound the measure of the failures of all calls in the
preparation, each against the block of $r$ that drives the corresponding firing.

\begin{lemma}\label{lem:C-late}
Suppose that $r\in G$ and that $(i,b)$ is late and fires at a time $c\ge t_0$.
Then
\[
 \mu(G\cap[r\restr p_c])<\tfrac12\,\mu([r\restr p_c]).
\]
Consequently, if $r$ is a density point of $G$, then only finitely many labels
are late.
\end{lemma}

\begin{proof}
Put $B=[r\restr p_c]$ and let $r'\in G\cap B$, $v'=x\oplus r'$. The runs from $z$
at $v$ and at $v'$ have the same positions and states up to the beginning of time
$c$ and the same decision at time $c$, because these are determined by $x$, $z$
and $r\restr p_c$. Hence $(i,b)$ fires at time $c$ also for $r'$. By
\cref{lem:C-after}(a) and the equality of the states, for both seeds the first $M$
bits of the rows $k\prec i$ with $k<M$ are frozen at time $c$. By \cref{prop:C-source} these bits of $m(v)$ and of
$m(v')$ are those of the common incoming position. Moreover $r$ and $r'$ agree up to
$p_c\ge c\ge M$. By the choice of $M$ the preparation for $(i,b)$ is the same
computation for $r$ and $r'$, with the same calls, the same transcripts and the same
$M$. Since $N\le c$ is determined by $M$ and the states up to time $c$, it is also the same, and
$(i,b)$ is late for $r'$. By \cref{lem:C-occurs},
one of these calls fails in the run at $v'$ from $z$.

Fix a label $\ell=(k,d)$ that occurs in a list for $(i,b)$. For each
$r'\in G\cap B$ whose run fires $\ell$ at a time $t\ge c$ consider the cylinder
$B'=[r'\restr p_t]\subseteq B$. Any two such cylinders are equal or disjoint. If
one were properly contained in another, $[r''\restr p_{t''}]\subsetneq
[r'\restr p_t]$ with $t<t''$, then the run at $x\oplus r''$ would fire $\ell$
at both times $t$ and $t''$.

The calls and transcripts of the preparation are the same for all seeds in $G\cap B$. We keep
them fixed and consider the tests that belong to them for every seed $\hat r\in B'$, with the input
$\hat v=x\oplus\hat r$ and the block of $\hat r$ in $[p_t,p_{t+1})$. The preparation is
not carried out for $\hat r\notin G$. For $\hat r\in G\cap B'$ these are the tests of the
actual calls, so it suffices to bound the measure of the failures on the full cylinder $B'$.

On $B'$ the position $y$ at the beginning of time $t$ and the word $\hat v\restr t$ are
constant, and all runs fire $\ell$ at time $t$. The position $y$ is ordinary
since $r'\in G$ and $t\ge t_0$. The bits of the seed in $[p_t,p_{t+1})$
are uniformly distributed on the full cylinder $B'$. For a call in the preparation that belongs
to $\ell$, the transcript is fixed, and its admissibility at $(k,y,t)$ is
determined by $y$ and $\hat v\restr t$. If it is admissible, then
\cref{prop:local}(c) shows that the seeds in $B'$ for which the call fails outside
the event $E$ have measure at most $\varepsilon\mu(B')$, where $\varepsilon$ is
the number received by the call. The transformation and the numbers
$p_j(u,t;\,\cdot\,)$ depend on $\hat v$ only through $\hat v\restr t$, so we can use the same
event $E$ for all seeds in $B'$. It is common to all calls that belong to $\ell$, and
it contributes at most $\zeta_\ell\mu(B')$.

We sum over the disjoint cylinders $B'$, over the calls and over the labels
$\ell$. Every seed in $G\cap B$ is counted, so
\[
 \mu(G\cap B)\le\Bigl(\sum_\ell\zeta_\ell+\sum_{n\ge1}2^{-n-2}\Bigr)\mu(B)
 <\tfrac12\,\mu(B).
\]
At most one label fires at any time. If infinitely many labels were late for $r$,
the inequality would hold for arbitrarily large $c$, and $r$ would not be a
density point of $G$.
\end{proof}

\subsection{Recovery of the mark}

\begin{proposition}\label{prop:recovery}
For every sufficiently high $x$ there is $r$ such that
$m(x\oplus r)\T H(x\oplus r)$.
\end{proposition}

\begin{proof}
Let $x$ and $G$ be as above, let $r$ be a density point of $G$ that belongs to
$G$, and put $v=x\oplus r$. Since $H(v)\eqT H(x)\oplus r$, it suffices to compute
$m(v)$ from $H(x)\oplus r$. By \cref{lem:C-late} there are finitely many late
labels $(i,b)$, and the program may contain a finite table of these
labels with the words $m_i(v)\restr b$.

First let the oracle be $H(x)\oplus r\oplus m(v)^{<i}$. To compute row $i$, follow
the schedule of $(v,m(v))$ on the rows up to $i$. The rows before $i$ are given
by the oracle, and they determine when $i$ wakes and with which depth. Whenever
$i$ has a known depth $b$, compute $M$ and $N$ for the label $(i,b)$. The word
$m_i(v)\restr b$ is found in the table if $(i,b)$ is late, and otherwise it is
$\lambda_{i,N}(v,m(v))\restr b$ by \eqref{eq:C-ontime}. This word suffices to
decide \eqref{eq:C-firing} until $(i,b)$ fires, and the firing determines the next
depth of $i$. By \cref{lem:C-schedule}(c) the depth of $i$ exceeds any given
number after finitely many firings, so every bit of $m_i(v)$ is computed.

This procedure is uniform in $i$. By the recursion theorem there is a program
with oracle $H(x)\oplus r$ that, given $i$ and the position of a bit, carries it
out and answers each question about a row $k\prec i$ by a recursive call. By
induction on $i$ along the well-order $\prec$, all recursive calls terminate
with the correct answers. Thus $m(v)\T H(x)\oplus r$.
\end{proof}

\begin{proof}[Proof of \cref{thm:main}]
Recall that $H(x)=x\oplus F(x)$, so $H\equiv_MF$, and that $\alpha$ is the least
countable ordinal with $H\le_MJ^\alpha$. If $\alpha=0$, then $F\equiv_M\id$. Let
$\alpha>0$ be presented by $I$. For every sufficiently high $x$ there is
$v=x\oplus r$ as in \cref{prop:recovery}. The array $m(v)$ is a mark at $v$, so
\cref{lem:marks} at the endpoint $\top$ gives
\[
 J^\alpha(v)\eqT v\oplus m(v)\T H(v).
\]
Thus the set of all $v$ with $J^\alpha(v)\T H(v)$ is cofinal. It is Borel and
Turing invariant, so it contains a cone by \cref{lem:cones}. Hence
$J^\alpha\le_MH$, and $F\equiv_MJ^\alpha$. The ordinal $\alpha$ is unique, since
the classes of the iterates $J^\beta$, $\beta<\omega_1$, are strictly increasing by
\cref{lem:hierarchy}.
\end{proof}

\appendix

\section{A common parameter for random inputs}\label{sec:transfer}

This appendix proves the statement on Borel maps with almost everywhere invariant
degrees that is used in \cref{sec:reports}. An oracle \emph{computes} a point
$q\in\Cube$ if, given $j$ and $k$, it computes a rational number within $2^{-k}$ of
$q_j$. This is equivalent to computing a name of $q$ in the sense of
Miller~\cite[\S\S2--3]{Miller}.

\begin{proposition}\label{prop:transfer}
Let $f\colon\Cantor\to\Cantor$ be Borel with $x\T f(x)$ for almost every $x$, and
suppose that for every computable permutation $\pi$ of $\omega$ we have
$f(x\circ\pi)\eqT f(x)$ for almost every $x$. Then there is $q\in\Cube$ such that
for almost every $x$ the degree of $f(x)$ is the least Turing degree computing both
$x$ and $q$.
\end{proposition}

If $F$ is a Turing-invariant Borel function and $b\in\Cantor$, then either the degree of
$F(b\oplus r)$ is the same for almost every $r$, or $F(b\oplus r)$ computes $b\oplus r$
for almost every $r$. This dichotomy is due to Kjos-Hanssen~\cite{KjosHanssen}, see
also Liu~\cite[Lemma~1.6]{Liu}. Srinivasan~\cite[Theorem~2.1]{Srinivasan} proves a
corresponding dichotomy on cones. The proposition describes the degree of
$F(b\oplus r)$ in the second case.

In the proof two commuting
actions of a free group give one procedure that computes $f(y)$ from $f(x)$ and $y$
for all $x,y$ in a large compact set. A class of closed sets that resemble the graph
of $f$ on this set then determines $q$.

Replacing $f(x)$ by $x\oplus f(x)$ does not change its degree for almost every $x$,
so it affects neither the hypotheses nor the conclusion. We may therefore assume that
the even bits of $f(x)$ form $x$, for every $x$. For
$d\in\Cantor$ let $e(d)$ be the sequence of its even bits, so $e(f(x))=x$.

\subsection{Averages over a free group}

Let $\mathbf F$ be the free group with free generators $a_1,a_2$, and index the bits
of $x\in\Cantor$ by $\mathbf F\times\mathbf F$ through a computable bijection. For
$g\in\mathbf F$ define the \emph{row move} and the \emph{column move} by
\[
 (gx)(p,p')=x(g^{-1}p,p'),\qquad (g\cdot x)(p,p')=x(p,g^{-1}p').
\]
Both are actions by computable permutations of the bits, and they commute. In
particular $f(gx)\eqT f(x)\eqT f(g\cdot x)$ for all $g\in\mathbf F$ and almost every
$x$. Let $W_n$ be the list of the $4^n$ products of $n$ factors from
$\{a_1,a_1^{-1},a_2,a_2^{-1}\}$, with repetitions.

The next lemma is a standard consequence of Kesten's theorem. The argument with the Walsh
functions is also that of Liu for~\cite[Claim~2.13]{Liu}.
Srinivasan~\cite[\S2.3]{Srinivasan} obtains a spectral gap for another finite family of
transformations, and Steifer~\cite[Lemma~3.2]{Steifer} proves a related estimate by
bounding a variance.

\begin{lemma}\label{lem:C-average}
Put $\vartheta=\sqrt3/2$. For every $u\in L^2(\mu)$ and every $n$
\[
 \Bigl\|4^{-n}\sum_{g\in W_n}u(gx)-\int u\,d\mu\Bigr\|_2\le\vartheta^n\|u\|_2,
\]
and the same holds for the column moves. In particular both actions are ergodic.
\end{lemma}

\begin{proof}
The Walsh functions $\chi_E(x)=\prod_{p\in E}(-1)^{x(p)}$, for finite nonempty
$E\subseteq\mathbf F\times\mathbf F$, form an orthonormal basis of the functions with
mean zero. The row moves permute them, as $\chi_E(gx)=\chi_{g^{-1}E}(x)$. The
stabilizer of $E$ acts freely on the finite set $E$, so it is finite, and it is
trivial because $\mathbf F$ is torsion-free. Hence the representation of $\mathbf F$ on
the functions with mean zero is a direct sum of copies of the regular
representation. Let $\mathsf M$ be the average of the operators of
$a_1,a_1^{-1},a_2,a_2^{-1}$ on $\ell^2(\mathbf F)$. Its $n$th power is the average over
$W_n$, so it suffices to show that $\|\mathsf M\|\le\vartheta$. This is the upper bound in
Kesten's theorem~\cite[Theorem~3]{Kesten}, and it follows from Schur's test with the
weight $w(g)=3^{-|g|/2}$, where $|g|$ is the length of the reduced word $g$. If
$|g|\ge1$, then one of the four elements $a_1^{\pm1}g,a_2^{\pm1}g$ is shorter than $g$
by one letter and three are longer by one letter, so
\[
 (\mathsf Mw)(g)=\tfrac14\bigl(3^{1/2}+3\cdot3^{-1/2}\bigr)w(g)=\vartheta\,w(g),
\]
and $(\mathsf Mw)(1)=3^{-1/2}\le\vartheta\,w(1)$.
\end{proof}

By Chebyshev's inequality, for a Borel set $E$ and $\delta>0$ we have
\begin{equation}\label{eq:C-chebyshev}
 \mu\bigl\{x:\bigl|4^{-n}\,|\{g\in W_n:gx\in E\}|-\mu(E)\bigr|>\delta\bigr\}
 \le\vartheta^{2n}\mu(E)\,\delta^{-2}.
\end{equation}

\subsection{One procedure on a large set}

The next lemma adapts the majority argument for commuting transformations of
Srinivasan~\cite[Lemma~2.3]{Srinivasan}, including the recursion on the length of the word
and the construction of the exceptional set. Related majority arguments are used by
Steifer~\cite[\S3.2]{Steifer} and Liu~\cite[\S2]{Liu}. In~\cite[Lemma~2.3]{Srinivasan} the procedure
also receives a finite piece of information on the starting point. Here $f(x)$ computes $x$, and
this is not needed. In \cref{lem:C-square} we pass from words to all pairs of points of a
large compact set. The column moves supply many routes for
a computation along a row word, and a majority of the routes is correct.

\begin{lemma}\label{lem:C-words}
For every $\varepsilon>0$ there are a Borel set $X_0$ with $\mu(X_0)>1-\varepsilon$ and
one oracle procedure $\Psi_0$ such that for every $n$ and every $g\in W_n$
\[
 x,gx\in X_0\quad\Longrightarrow\quad\Psi_0(f(x),g)=f(gx).
\]
\end{lemma}

\begin{proof}
We may assume that $\varepsilon\le1/16$. Let $\mathcal A=\{1,a_1,a_1^{-1},a_2,a_2^{-1}\}$,
and let $c_1,\ldots,c_N$ be the list $W_n$ for some $n$, acting by column moves. If $n$
is large enough, then \eqref{eq:C-chebyshev} shows that for every Borel $B$ with
$\mu(B)\le1/16$ and every $a\in\mathcal A$ the set
\[
 B^a=\{x:c_s\cdot ax\in B\text{ for more than }N/8\text{ indices }s\}
\]
has measure at most $\mu(B)/10$. Fix such an $n$. For almost every $x$ the oracle
$f(x)$ computes the finitely many reals $f(c_s\cdot ax)$ and $f(c_s^{-1}\cdot x)$,
where $s\le N$ and $a\in\mathcal A$. Since $f(x)$ reveals $x$, countable additivity and
the approximation of Borel sets by clopen sets give one program that computes all of
them from $f(x)$ for all $x$ outside a Borel set $B_0$ of measure less than
$\varepsilon/2$. Put
\[
 B_{k+1}=B_0\cup\bigcup_{a\in\mathcal A}B_k^a,\qquad
 X_0=\Cantor\setminus\bigcup_{k\in\omega}B_k .
\]
The sets $B_k$ increase, and $\mu(B_k)\le2\mu(B_0)<\varepsilon$ by induction. For $x\in X_0$
and $a\in\mathcal A$ at least $7N/8$ of the points $c_s\cdot ax$ belong to $X_0$.

The procedure $\Psi_0$ is defined by recursion on the length of the word. For the empty
word it copies the oracle. Let $g=g'a$, where $a\in\mathcal A$ is the factor that acts
first. For each $s\le N$ compute successively
\[
 f(x)\ \mapsto\ f(c_s\cdot ax)\ \mapsto\ f(g'(c_s\cdot ax))=f(c_s\cdot gx)
 \ \mapsto\ f(gx),
\]
where the first and the last step use the fixed program and the middle step uses
$\Psi_0$ for the word $g'$. Each bit is decided by the first value that more than $N/2$
of these computations return. If $x$ and $gx$ belong to $X_0$, then for at least
$3N/4$ indices $s$ both $c_s\cdot ax$ and $c_s\cdot gx$ belong to $X_0$. By induction
the computation is correct for these $s$, and they form a majority.
\end{proof}

The next step replaces the word $g$ by a target $y$. We count the words that move $x$
into a prefix cylinder of $y$ and wait until almost all of them agree on a bit.

\begin{lemma}\label{lem:C-square}
There are a compact set $X\subseteq\Cantor$ with $\mu(X)\ge9/10$, on which $f$ is
continuous, and one oracle procedure $\Psi$ such that $\Psi(f(x),y)=f(y)$ for all
$x,y\in X$.
\end{lemma}

\begin{proof}
Let $\varepsilon=1/100$ and take $X_0,\Psi_0$ from \cref{lem:C-words}. For $k\in\omega$ put
$\varepsilon_k=2^{-k}\varepsilon/12$, and for $i<2$ let
$Y_{k,i}=\{y\in X_0:f(y)(k)=i\}$. By \eqref{eq:C-chebyshev} there is a computable
function $n(k,l)$ such that, for all $x$ outside a set of measure at most $\varepsilon$, the
following holds for all $k,l$, all words $\sigma$ of length $l$ and $i<2$. If $E$ is one
of the sets $[\sigma]\cap Y_{k,i}$ and $[\sigma]\setminus Y_{k,i}$, then the proportion of
the words $g\in W_{n(k,l)}$ with $gx\in E$ differs from $\mu(E)$ by at most
$\varepsilon_k2^{-l}$. For given $k,l$ there are $4\cdot2^l$ such sets $E$, and the exceptional set
for one of them has measure at most $\vartheta^{2n}2^l\varepsilon_k^{-2}$ with $n=n(k,l)$, since
$\mu(E)\le2^{-l}$. It suffices that this number is at most $\varepsilon2^{-k-2l-4}$. Let $X_1$
be the set of all such $x\in X_0$.

Let $X_2$ be the set of those $y\in X_0$ such that for every $k$ and $i=f(y)(k)$ the point
$y$ is a density point of $Y_{k,i}$ and
\begin{equation}\label{eq:C-thick}
 \mu(Y_{k,i}\cap[y\restr l])>3\varepsilon_k2^{-l}\qquad\text{for all }l .
\end{equation}
For given $k,i$ the points of $Y_{k,i}$ that violate \eqref{eq:C-thick} are covered by
disjoint cylinders in which $Y_{k,i}$ has relative measure at most $3\varepsilon_k$. Hence
$\mu(X_0\setminus X_2)\le6\sum_k\varepsilon_k=\varepsilon$.

To compute $\Psi(f(x),y)(k)$, consider all $l$ in parallel. Find the words
$g\in W_{n(k,l)}$ with $gx\in[y\restr l]$ and run $\Psi_0(f(x),g)(k)$ for them. Return $i$
as soon as, for some $l$, fewer than $2\varepsilon_k2^{-l}4^{n(k,l)}$ of these words have not
yet returned $i$.

Let $x\in X_1$, $y\in X_2$ and $i=f(y)(k)$. By \eqref{eq:C-thick} and the choice of
$X_1$, more than $2\varepsilon_k2^{-l}4^{n(k,l)}$ words $g$ satisfy
$gx\in Y_{k,i}\cap[y\restr l]$. For these $\Psi_0(f(x),g)(k)=i$, so the value $1-i$ is never
returned. If $l$ is so large that $\mu([y\restr l]\setminus Y_{k,i})<\varepsilon_k2^{-l}$, then
fewer than $2\varepsilon_k2^{-l}4^{n(k,l)}$ words lead into this set. All other words with
$gx\in[y\restr l]$ return $i$, so the value $i$ is returned.

The set $X_1\cap X_2$ has measure greater than $1-3\varepsilon$. By Lusin's theorem it contains
a compact set $X$ as required.
\end{proof}

\subsection{Closed sets that resemble the graph}

Take $X$ and $\Psi$ from \cref{lem:C-square}. Let $\Gamma=f[X]$, a compact set that $e$ maps
homeomorphically onto $X$. We look for a set $C\subseteq\omega$ that every member of
$\Gamma$ enumerates and that allows one to compute $f(y)$ from $y\in X$. The set $X$ itself
is not available to these computations.

Say that $w\in\Cantor$ is \emph{compatible} with $d\in\Cantor$ if every bit that
$\Psi(d,e(w))$ computes is the corresponding bit of $w$. Incompatibility is witnessed by
finite prefixes of $d$ and $w$. Any two members of $\Gamma$ are compatible, and
\begin{equation}\label{eq:C-catch}
 d\in\Gamma,\ e(w)\in X,\ w\text{ compatible with }d
 \quad\Longrightarrow\quad w\in\Gamma,
\end{equation}
because then $\Psi(d,e(w))=f(e(w))$.

For a closed set $Z\subseteq\Cantor$ put $|Z|=\mu(e[Z])$. If $Z$ is the set of branches of a
tree $S$, possibly with dead ends, then $|Z|<\rho$ if and only if for some $l$ fewer than
$\rho2^l$ words are the even parts of nodes of $S$ of length $2l$, by compactness. Thus
$|Z|<\rho$ is an effectively open condition on $S$ for rational $\rho$. We code a nonempty
closed set by the tree of the finite prefixes of its members, which has no dead ends. A
condition of compatibility on the members defines a subtree that may have dead ends, and the
criterion applies to it. The codes form a
$\Pi^0_1$ class. So do the codes of the members of
\[
 \mathcal M=\{Z\subseteq\Cantor\text{ closed}:|Z|\ge9/10\text{ and any two members of }Z
 \text{ are compatible}\},
\]
where compatibility is required in both directions. Clearly $\Gamma\in\mathcal M$.

\begin{lemma}\label{lem:C-class}
Let $\mathcal P=\{Z\in\mathcal M:Z\cap\Gamma\ne\varnothing\}$.
\begin{enumerate}[label=(\alph*)]
\item If $Z\in\mathcal P$, then $\mu(e[Z\setminus\Gamma])\le1/10$ and
$|Z\cap\Gamma|\ge8/10$.
\item For every $d\in\Gamma$ the class $\mathcal P$ consists of all $Z\in\mathcal M$
such that
\[
 \bigl|\{w\in Z:w\text{ is compatible with }d\}\bigr|\ge\tfrac12 .
\]
\end{enumerate}
\end{lemma}

\begin{proof}
Let $Z\in\mathcal P$ and choose $d'\in Z\cap\Gamma$. All members of $Z$ are compatible with
$d'$. By \eqref{eq:C-catch} the set $e[Z\setminus\Gamma]$ is disjoint from $X$, which
proves (a). All points of $Z\cap\Gamma$ are compatible with $d$, so $Z$ satisfies the
condition in (b). Conversely, if $Z\in\mathcal M$ satisfies it, then some $w\in Z$ is
compatible with $d$ and has $e(w)\in X$. By \eqref{eq:C-catch} we have $w\in\Gamma$.
\end{proof}

\begin{proof}[Proof of \cref{prop:transfer}]
Let $C$ be the set of cylinders, numbered effectively, that contain no code of a member of
$\mathcal P$. The description in \cref{lem:C-class}(b) is a $\Pi^0_1(d)$ class, uniformly in
$d$. By compactness one program enumerates $C$ from every $d\in\Gamma$.

Next let $y\in X$ and $k\in\omega$. For $Z\in\mathcal P$ and $i<2$ consider the closed set of all
$w\in Z$ for which $\Psi(w,y)(k)$ is not computed to be $i$. If $i=f(y)(k)$, this set is
disjoint from $\Gamma$. If $i\ne f(y)(k)$, it contains $Z\cap\Gamma$. By
\cref{lem:C-class}(a) the value $i=f(y)(k)$ is the only one for which
\begin{equation}\label{eq:C-vote}
 \bigl|\{w\in Z:\Psi(w,y)(k)\text{ is not computed to be }i\}\bigr|<\tfrac12 .
\end{equation}
This condition is effectively open in the code of $Z$, relative to $y$. We draw two
conclusions.

First, any enumeration of $C$ together with $y\in X$ computes $f(y)$. Given $k$, search for
$i$ such that the cylinders in $C$ and the cylinders on which \eqref{eq:C-vote} is certified
cover the space of codes. By compactness the search succeeds for $i=f(y)(k)$, and it cannot
succeed for the other value.

Second, one program enumerates $C$ from the code of any $Z\in\mathcal P$. Indeed, $Z$ and
$y\in X$ compute $f(y)$ by \eqref{eq:C-vote}, and $f(y)\in\Gamma$ enumerates $C$. For
arbitrary $y$ this composition may enumerate other numbers. The set of $y$ for which it enumerates
a given number is effectively open relative to the code of $Z$. The program enumerates a number
once the set of $y$ for which the composition enumerates it is seen to have measure greater
than $1/2$. For members of $C$ this set contains $X$, and for all other numbers it is disjoint
from $X$.

Thus the complement of the nonempty class of codes of $\mathcal P$ is the union of the
cylinders in $C$, and $C$ is enumerated from every member of the class by one program. In the
terminology of Andrews, Igusa, Miller and Soskova the set $C$ is uniformly
codable~\cite[Definition~4.2]{AIMS}. By their theorem~\cite[Theorem~1.3]{AIMS} its enumeration
degree is continuous. This means that there is $q\in\Cube$ such that $C$ has the same
enumeration degree as the set of rational cuts of the coordinates of
$q$~\cite[Definition~2.6]{AIMS}. An oracle enumerates these cuts if and only if it computes
$q$. Therefore an oracle computes $q$ if and only if it enumerates $C$.

Let $x\in X$. The oracle $f(x)$ computes $x$ and enumerates $C$, so it computes $q$. Every
oracle that computes $x$ and $q$ enumerates $C$ and hence computes $f(x)$. This proves the
proposition for $x\in X$. Finally, let $Y$ be the set of all $x$ such that $f(gx)\eqT f(x)$
for every row move $g$. It is conull and invariant under the row moves. For $x\in Y\cap X$ and a
row move $g$ the conclusion holds at $gx$, because $gx\eqT x$ and $f(gx)\eqT f(x)$. The
images of $Y\cap X$ under the row moves cover almost all of $\Cantor$ by ergodicity.
\end{proof}

\bibliographystyle{amsplain}
\bibliography{references}
\end{document}